\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Circle patterns on surfaces with complex projective structures and the Kojima-Mizushima-Tan conjecture}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\CP}{\mathbb{CP}^1}
\newcommand{\tS}{\widetilde S}
\newcommand{\tE}{\widetilde E}
\newcommand{\Ga}{\Gamma}
\newcommand{\ga}{\gamma}
\newcommand{\si}{\sigma}
\newcommand{\la}{\lambda}
\newcommand{\La}{\Lambda}
\newcommand{\Om}{\Omega}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\hE}{\mathbf{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dev}{\operatorname{dev}}
\newcommand{\hol}{\operatorname{hol}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\sm}{\smallsetminus}
\newcommand{\bd}{\partial}
\newcommand{\dbar}{\partial_{\bar z}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Circle patterns and complex projective structures]{Circle patterns on surfaces with complex projective structures and the Kojima--Mizushima--Tan conjecture}

\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
Let $S$ be a closed oriented surface of genus at least $2$. We consider circle patterns of Delaunay type on complex projective structures on $S$, with prescribed combinatorics and intersection angles in $(0,\pi)$. The angles must have sum $2\pi$ around each vertex, and a larger sum along every other contractible closed path of circles without backtracking. We prove that every conformal structure on $S$ then underlies exactly one projective structure with such a pattern, and that the pattern is unique. For circle packings this is a conjecture of Kojima, Mizushima and Tan. For triangulated nerves a proof was proposed by Li and Xiang, whose Hermitian form we extend to arbitrary angles. The result can be stated for ideal polyhedral surfaces in hyperbolic ends, with prescribed dihedral angles and conformal structure at infinity. We also prescribe the induced metric in place of the angles. A solution always exists if the surface may touch the pleated boundary of the end. A solution that does not touch it is unique, and such solutions exist for an open dense set of data of full measure.
\end{abstract}

\maketitle

\section{Introduction}

Let $S$ be a closed oriented surface of genus $g\ge2$, with Teichm\"uller space $\operatorname{Teich}(S)$. A complex projective structure $\si$ on $S$ is an atlas with values in $\CP$ and M\"obius transition maps. Round disks make sense on such a surface, and so do circle packings and circle patterns. The space of marked projective structures has real dimension $12g-12$, and each of them has an underlying conformal structure in $\operatorname{Teich}(S)$, which has dimension $6g-6$.

By the Koebe--Andreev--Thurston theorem a triangulation of $S$ whose lift to the universal cover is a simplicial complex is the nerve of exactly one circle packing on a hyperbolic surface, so the conformal structure cannot be chosen. On projective surfaces the same nerve is realized by a whole family. Kojima, Mizushima and Tan \cite{KMT03,KMTprop} conjectured that this family is parametrized by $\operatorname{Teich}(S)$: for each conformal structure there is exactly one packing. For triangulations with one vertex they proved that the family is homeomorphic to $\R^{6g-6}$ \cite{KMT03} and that its map to $\operatorname{Teich}(S)$ is proper \cite{KMTprop}. Schlenker and Yarmola \cite{SY18} extended the problem to Delaunay circle patterns and proved properness in general. For packings with triangulated nerve, Li and Xiang \cite{LX} recently proposed a proof of the conjecture. In this paper we prove it for circle patterns with arbitrary angles, and for packings with polygonal nerves. We extend their local method, and we use a global argument that compares all patterns with the same number of vertices; see Section~\ref{sec:credit}.

\subsection{Circle patterns with prescribed angles}
Let $V\subset S$ be a finite nonempty set. A round disk in the universal cover $\tS$ is empty if it contains no lift of a point of $V$. We call $V$ \emph{Delaunay} for $\si$ if every empty round disk is relatively compact in $\tS$. The maximal empty disks then define a decomposition $\mathcal G$ of $S$ into polygons with vertex set $V$, and each edge $e$ has an exterior intersection angle $\theta_e\in(0,\pi)$. The angles have sum $2\pi$ at each vertex, and sum greater than $2\pi$ along every other closed path of the dual graph that is homotopically trivial and has no backtracking. A pair $(\mathcal G,\theta)$ with these two properties is called \emph{admissible}. The precise conventions are in Section~\ref{g:sec:statement}. Let $\mathcal P(\mathcal G,\theta)$ be the space of marked pairs $(\si,V)$ whose decomposition and angles are $(\mathcal G,\theta)$.

\begin{theorem}\label{i:thm:A}
Let $(\mathcal G,\theta)$ be admissible on a closed oriented surface $S$ of genus $g\ge2$. The map $\mathcal P(\mathcal G,\theta)\to\operatorname{Teich}(S)$, which sends $(\si,V)$ to the conformal structure of $\si$, is a diffeomorphism.
\end{theorem}

So every conformal structure on $S$ carries exactly one Delaunay circle pattern with the combinatorics $\mathcal G$ and the angles $\theta$. This is Conjecture~1.5 of \cite{Sch}, with round disks in the universal cover as in \cite{SY18}, and it gives a positive answer to \cite[Question 1.13]{SY18}. In Theorem~\ref{g:thm:all} we let the angles vary and allow the combinatorics to change.

The case of circle packings is obtained with angles $\pi/2$. A packing and its dual packing form a pattern whose vertices are the points of contact.

\begin{corollary}\label{i:cor:pack}
Let $\tau$ be a triangulation of $S$ whose lift to $\tS$ is a simplicial complex. For every conformal structure $c$ on $S$ there is exactly one pair of a marked projective structure with underlying conformal structure $c$ and a circle packing on it with nerve isotopic to $\tau$.
\end{corollary}

This is the conjecture of \cite{KMT03,KMTprop}. Section~\ref{g:sec:packdef} contains the version for nerves with polygonal faces, which is Conjecture~1.1 of \cite{SY18} with a condition on closed paths of length at most four. This condition is necessary. Corollary~\ref{i:cor:pack} is Theorem~\ref{g:thm:pack} together with the second part of Proposition~\ref{g:prop:nerve}. The degrees of $\tau$ are at least $3$, because the lift is a simplicial complex.

The second formulation is in hyperbolic geometry. A projective structure $\si$ is the boundary at infinity of a hyperbolic end $E(\si)$. The other boundary $\bd_0E$ of the end is a locally convex pleated surface. If $V$ is Delaunay, the convex hull of $V$ in $E(\si)$ is bounded by an ideal polyhedral surface that is disjoint from $\bd_0E$, and the angles $\theta_e$ are its exterior dihedral angles.

\begin{corollary}\label{i:cor:end}
Let $(\mathcal G,\theta)$ be admissible. For every $c\in\operatorname{Teich}(S)$ there are a unique hyperbolic end with conformal structure $c$ at infinity and a unique ideal polyhedral surface in it, bounding a proper convex hull, with combinatorics $\mathcal G$ and exterior dihedral angles $\theta$.
\end{corollary}

Corollary~\ref{i:cor:end} gives a positive answer to Question~1.10 of \cite{Sch26}. There Schlenker proves smooth counterparts of the two problems of this paper. For a metric $h$ of curvature $K\in(-1,0]$ on $S$ and a conformal structure $c$ there is exactly one hyperbolic end with conformal structure $c$ at infinity that contains a locally convex surface with induced metric $h$, and the same holds for the third fundamental form if its curvature is negative. Ideal polyhedral surfaces with given dihedral angles are a limit case of the second problem \cite[Section 1.6]{Sch26}, but this limit case needs third fundamental forms of curvature less than $1$ and is not covered by his theorem.

\subsection{Prescribed induced metric}
The induced metric of an ideal polyhedral surface is a complete hyperbolic metric of finite area on $S\sm V$. One can prescribe this metric in place of the angles. Fix a set $V_0\subset S$ with $n\ge1$ points and let $\operatorname{Teich}(S,V_0)$ be the Teichm\"uller space of hyperbolic metrics with cusps at $V_0$. Let $\mathcal X$ be the space of pairs $(\si,V)$ with $|V|=n$, with a marking relative to $V_0$. For \emph{every} pair in $\mathcal X$ the convex hull of $V$ and $\bd_0E(\si)$ is bounded by a pleated surface $\Sigma(\si,V)$, with an induced metric $h(\si,V)\in\operatorname{Teich}(S,V_0)$. The set $V$ is Delaunay if and only if $\Sigma(\si,V)$ is disjoint from $\bd_0E(\si)$. We call $\Sigma(\si,V)$ \emph{proper} in this case and \emph{degenerate} otherwise.

\begin{theorem}\label{i:thm:B}
Let $g\ge2$ and $n\ge1$. For $c\in\operatorname{Teich}(S)$ and $h\in\operatorname{Teich}(S,V_0)$ consider the pairs $(\si,V)\in\mathcal X$ such that $\si$ has the conformal structure $c$ and $\Sigma(\si,V)$ has the induced metric $h$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $c$ and $h$ there is at least one such pair, with $\Sigma(\si,V)$ possibly degenerate.
\item If there is such a pair with $\Sigma(\si,V)$ proper, then there is no other pair in $\mathcal X$ with the data $(c,h)$.
\item The data $(c,h)$ of the proper surfaces form an open dense subset $\mathcal D$ of $\operatorname{Teich}(S)\times\operatorname{Teich}(S,V_0)$, and its complement has measure zero. The map $(\si,V)\mapsto(c,h)$ is a $C^1$ diffeomorphism from the space of pairs with proper $\Sigma(\si,V)$ onto $\mathcal D$.
\item The complement of $\mathcal D$ is not empty.
\end{enumerate}
\end{theorem}

Together with Theorem~\ref{i:thm:A} this implies that the space of pairs with proper $\Sigma(\si,V)$ and the set $\mathcal D$ are homeomorphic to $\R^{12g-12+2n}$, so they are connected (Corollary~\ref{m:cor:cell}). By (iv) the degenerate surfaces cannot be omitted in (i). We do not know whether the pair in (i) is unique when $(c,h)$ is in the complement of $\mathcal D$; the set of such pairs is compact and connected (Section~\ref{m:sec:end}). Lam and Lutz \cite{LL} solved this problem for tori, also by a combination of properness, local injectivity and degree theory, and asked for the case of higher genus \cite[Problems 1 and 2]{LL}. In higher genus Schlenker \cite[Theorem 1.15]{Sch} proved that the space $P(h)$ of proper surfaces with a fixed metric $h$ is a manifold of dimension $6g-6$ which is immersed in the space of projective structures. Theorem~\ref{i:thm:B} shows that $P(h)$ embeds in this space and in $\operatorname{Teich}(S)$. For almost every $h$ its image in $\operatorname{Teich}(S)$ is dense. It remains open whether $P(h)$ is homeomorphic to $\R^{6g-6}$, and whether every degenerate surface is a limit of proper surfaces with the same metric $h$; see Remark~\ref{m:rem:open}.

\subsection{The local theorem}
Theorem~\ref{i:thm:A} and parts (ii) and (iii) of Theorem~\ref{i:thm:B} rest on an infinitesimal statement. Fix $(\si,V)$ with $V$ Delaunay, and let $K_c$ be the canonical bundle of the underlying Riemann surface. The infinitesimal deformations of $(\si,V)$ that fix the conformal structure form the complex vector space $H^0(S,K_c^2)\oplus\bigoplus_{p\in V}T_pS$. For such a deformation $u$ let $\dot\theta_e(u)$ and $\dot l_e(u)$ be the derivatives of the angles and of the edge lengths between horospheres. We add diagonals to the faces of $\mathcal G$ to obtain a triangulation $T$, and put $\theta_e=0$ on the diagonals. The quadratic form
\[
 H(u,u)=\tfrac12\sum_{e\in T}\dot l_e(u)\,\dot\theta_e(u)
\]
is Hermitian. We prove in Theorem~\ref{thm:main} that it is positive definite on $H^0(S,K_c^2)$ and negative definite on $\bigoplus_pT_pS$. If $\dot\theta_e(u)=0$ for all edges $e$ of $T$, or if $\dot l_e(u)=0$ for all edges of $T$, it follows that $u=0$. The diagonals are needed here; for paths of patterns with fixed angles on $\mathcal G$ the angles on suitable diagonals are fixed automatically (Theorem~\ref{thm:break}). Schlenker \cite{Sch} pointed out that this statement was missing for a proof of the conjecture.

\subsection{Outline of the global arguments}
The strategy to combine local injectivity, properness and connectedness was proposed by Schlenker and Yarmola \cite[Section 1.1]{SY18}. For Theorem~\ref{i:thm:A} we consider all pairs $(\si,V)$ with $V$ Delaunay and $|V|=n$ at once. The local theorem shows that the map to the conformal structure and the angle data is a local homeomorphism, also at pairs where the combinatorics changes. We prove that it is proper. It is therefore a covering, and its number of sheets depends only on $S$ and $n$. For a one-vertex triangulation the space of packings is connected by the theorem of Kojima, Mizushima and Tan. This gives one sheet for $n=6g-3$, and by insertion of further circles for $n=6g-3+3k$. An insertion of vertices, combined with a covering of degree $3$ for $n\le2$, then shows that there is one sheet for every $n$.

For Theorem~\ref{i:thm:B} we show that the map $(\si,V)\mapsto(c,h)$ is proper on all of $\mathcal X$, and we compute its degree by moving the vertices from infinity to the pleated boundary. The local theorem shows that all proper surfaces contribute to the degree with the same sign.

\subsection{Relation to other work}\label{i:sec:rel}
For tori, Lam \cite{Lam21,Lam24b} proved the analogue of Theorem~\ref{i:thm:A}. In higher genus, Schlenker \cite[p.~2]{Sch} reports a proof by Bonsante and Wolf for packings whose nerve has all vertex degrees congruent to $2$ modulo $4$, citing a personal communication. The rigidity theorems of Bonsante and Wolf and of Schlenker for a fixed projective structure, and the relation of this paper to the work of Li and Xiang, are described in Section~\ref{sec:credit}. The global arguments use the theorems of Bobenko and Springborn \cite{BS04}, Kojima, Mizushima and Tan \cite{KMT03}, Thurston \cite{KT92}, Scannell and Wolf \cite{SW02}, and Dumas and Wolf \cite{DW}.

\subsection{Organization}
Part~\ref{p:one} contains the proof of Theorem~\ref{i:thm:A}: the local theorem in Sections~\ref{l:sec:local} to~\ref{l:sec:last}, and the global argument and the corollaries in Sections~\ref{g:sec:statement} to~\ref{g:sec:end}. Part~\ref{p:two} contains the proof of Theorem~\ref{i:thm:B}. It uses from Part~\ref{p:one} the local theorem, Lemmas~\ref{g:lem:side} and~\ref{g:lem:roof} and the gluing argument in the proof of Lemma~\ref{g:lem:inter}, but not Theorem~\ref{i:thm:A}.

\part{Prescribed angles}\label{p:one}

\section{The local theorem}\label{l:sec:local}

\subsection{Statement}
Let $\Ga=\pi_1(S)$. Let $\si$ be a complex projective structure on $S$, with developing map $\dev\colon\tS\to\CP$ and holonomy $\hol$. It is the boundary at infinity of a unique hyperbolic end $E=E(\si)$. Let $V\subset S$ be a finite set with $n\ge1$ points and let $X\subset\tS$ be its full preimage.

A \emph{round disk} in $\tS$ is an open set $D$ which $\dev$ maps bijectively onto an open round disk of $\CP$. It is \emph{empty} if $D\cap X=\emptyset$.

\begin{definition}\label{def:delaunay}
The set $V$ is \emph{Delaunay} for $\si$ if every empty round disk in $\tS$ is relatively compact in $\tS$.
\end{definition}

By Proposition~\ref{prop:hull} below this holds if and only if the convex hull of $V$ in $E$ is proper, that is, contains a neighbourhood of the pleated boundary $\bd_0E$. The boundary $\Sigma$ of the hull is then an ideal polyhedral surface. Its faces give a decomposition of $S$ into polygons with vertex set $V$, and the disks of the faces form a Delaunay circle pattern (Section~\ref{sec:decomp}). The exterior dihedral angle $\theta_e$ at an edge $e$ lies in $(0,\pi)$. Let $T$ be a triangulation of $S$ obtained by adding diagonals to the faces. We put $\theta_e=0$ on the diagonals. Loops and multiple edges are allowed in $T$, and the faces may have any number of sides.

Let $c$ be the conformal structure of $\si$, and put
\[
 \cU=H^0(S,K_c^2)\oplus\bigoplus_{p\in V}T_pS .
\]
This is a complex vector space of dimension $3g-3+n$. It is the space of infinitesimal deformations of $(\si,V)$, up to isotopy, that fix $c$ to first order (Section~\ref{sec:form}). For $u\in\cU$ let $\dot\theta_e(u)$ be the derivative of the angle at the edge $e$ of $T$, and let $\dot l_e(u)$ be the derivative of the length of $e$ between horospheres. We shall define a Hermitian form $H$ on $\cU$ with
\begin{equation}\label{eq:Hintro}
 H(u,u)=\tfrac12\sum_{e\in T}\dot l_e(u)\,\dot\theta_e(u).
\end{equation}

\begin{theorem}\label{thm:main}
Let $V$ be Delaunay for $\si$ and let $T$ be as above.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The form $H$ is positive definite on $H^0(S,K_c^2)$, where $V$ is fixed, and negative definite on $\bigoplus_pT_pS$, where $\si$ is fixed. In particular it is nondegenerate with signature $(3g-3,n)$.
\item If $u\in\cU$ and $\dot\theta_e(u)=0$ for every edge $e$ of $T$, then $u=0$.
\end{enumerate}
\end{theorem}

In (ii) the angles of the diagonals are included. Theorem~\ref{thm:break} shows that this is no restriction for actual deformations. If $(\si_t,V_t)$ is a path and only the angles at the edges of $\Sigma$ are fixed to first order, while faces may break along diagonals, then the angles of the diagonals are also fixed to first order. We also obtain a dual statement for the shears of the edges (Corollary~\ref{cor:length}).

\subsection{Origin of the ideas}\label{sec:credit}
Bonsante and Wolf \cite{BW} proved that a circle packing with triangulated nerve cannot be deformed when the projective structure is fixed. Schlenker \cite{Sch} extended this to Delaunay circle patterns with fixed angles, to ideal polyhedral surfaces with a fixed induced metric, and to further classes of polyhedral surfaces in hyperbolic ends. The proof below gives another proof of the case of ideal polyhedral surfaces with fixed angles.

Li and Xiang \cite{LX} studied circle packings with triangulated nerve and a fixed conformal structure. The following ideas are theirs, for the pattern attached to the contacts of a packing: the Hermitian form $H$ and the use of its two diagonal blocks, the integral formula for the projective block, the row formula for the vertex block, the deletion of single lifted points, the extension of the matrices to arbitrary subsets and their decomposition into jumps, the use of random deletion times and mass transport to pass to the quotient, the proof of strict definiteness by M\"obius fields that agree at three points, and the use of the signature to compare local degrees. In this paper the angles are arbitrary in $(0,\pi)$ and the faces may have any number of sides, and all statements of the local theorem are proved in full. For this we compute the effect of a deletion directly from the change of the Delaunay decomposition (Section~\ref{sec:delete}), and we define the matrices for arbitrary subsets by an explicit formula, from which their continuity can be read off (Section~\ref{sec:jumps}). Lemma~\ref{lem:finite}, on relatively compact disks, has a new proof that uses only cocompactness, and the proof of strict definiteness needs a further step when all faces at an edge have at least four sides (Section~\ref{sec:strict}). The global argument has two steps in common with \cite{LX}: Li and Xiang also start from a one-vertex triangulation, where connectedness is known by \cite{KMT03}, and they also insert disks into triangular interstices \cite[Section 1.2 and Lemma 9.2]{LX}. They pass between triangulations by diagonal flips and a comparison of degrees. We use instead one covering for all patterns with $n$ vertices, the insertion of points, and finite coverings of $S$.

\begin{remark}\label{rem:amenable}
By Section~\ref{sec:delete} the vertex block of $-H$ is nonnegative on vectors with finite support in $X$. The sign on $S$ does not follow directly, as Li and Xiang point out for packings: the lift of a motion of $V$ is $\Ga$-periodic, and since $\Ga$ is not amenable, a cut-off produces boundary terms that are not small. This is the reason for the argument in Section~\ref{sec:mtp}. In genus $0$ the set $X$ is finite and one step of Section~\ref{sec:delete} suffices.
\end{remark}

\subsection{Conventions}
Hyperbolic metrics have curvature $-1$. The density of a hyperbolic metric $\rho|dz|$ on a round disk $D$ is denoted by $\rho_D$, so $\rho_{\DD}(0)=2$, and the density of the upper half-plane is $1/\Im z$. The surface $\tS$ is conformally a disk. Its hyperbolic metric $\rho_{\tS}$ is $\Ga$-invariant and complete. If $D\subset D'$ then $\rho_{D'}\le\rho_D$ on $D$, and the same holds for $D\subset\tS$. A \emph{M\"obius field} is a vector field on $\CP$ of the form $(az^2+bz+c)\partial_z$ with $a,b,c\in\C$. Two M\"obius fields that agree at three distinct points are equal. A closed round disk in $\CP$ is the closure of an open one.

\section{Round disks and Delaunay sets}

\subsection{Preliminaries}
Let $D\subset\tS$ be a round disk and let $f\colon\dev(D)\to D$ be the inverse of $\dev|_D$. We say that $f$ \emph{extends at} $\xi\in\bd\dev(D)$ if there are a neighbourhood $N$ of $\xi$ and an inverse branch of $\dev$ on $N$ which agrees with $f$ on $N\cap\dev(D)$.

Two open round disks in $\CP$ have a connected intersection. Hence, if $D,D'$ are round disks in $\tS$ and $D\cap D'\ne\emptyset$, the two inverse branches agree on $\dev(D)\cap\dev(D')$. We use this fact throughout.

\begin{lemma}\label{lem:closure}
Let $D\subset\tS$ be a round disk with inverse branch $f$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $z_k\in\dev(D)$, $z_k\to\xi\in\bd\dev(D)$, and $f(z_k)$ has a limit point in $\tS$, then $f$ extends at $\xi$.
\item $D$ is relatively compact if and only if $f$ extends at every point of $\bd\dev(D)$. In this case $f$ extends to an inverse branch on a neighbourhood of the closed disk $\overline{\dev(D)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $x$ be a limit point. Then $\dev(x)=\xi$. Let $N$ be a neighbourhood of $x$ which $\dev$ maps bijectively onto a small round disk. Then $N$ is a round disk and meets $D$, so the inverse branches agree on $\dev(N)\cap\dev(D)$.

(b) If $D$ is relatively compact, (a) applies at every $\xi$. Conversely, if $f$ extends at every boundary point, it extends continuously to the compact set $\overline{\dev(D)}$; the extensions on small round neighbourhoods of two boundary points agree on the overlap, which is connected and, if it is not empty, meets $\dev(D)$ after shrinking the neighbourhoods. The extension is a section of $\dev$, so its image is compact and contains $D$. In this case $\dev$ is a local homeomorphism which is injective on the compact set $\overline D$. It is then injective on a neighbourhood of $\overline D$.
\end{proof}

\subsection{Convergent structures}
Let $\si_k$, $k\ge1$, and $\si$ be projective structures on $S$. We write $\si_k\to\si$ if they have developing maps $\dev_k,\dev\colon\tS\to\CP$ such that $\dev_k\to\dev$ uniformly on compact subsets of $\tS$. The holonomies then converge as well. Let $\rho_k$ be the hyperbolic metric of $\tS$ for the conformal structure of $\si_k$, and $\rho_{\tS}$ that of $\si$. Near a point $x\in\tS$ we fix an affine coordinate of $\CP$ at $\dev(x)$, and densities for $\si_k$ and $\si$ at points near $x$ are taken in this coordinate, through $\dev_k$ and $\dev$. The constant sequence $\si_k=\si$ is allowed.

\begin{lemma}\label{l:lem:branch}
Let $\si_k\to\si$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $f$ be an inverse branch of $\dev$ on an open set $W\subset\CP$, and let $K\subset W$ be compact. For large $k$ there are inverse branches $f_k$ of $\dev_k$ on neighbourhoods of $K$ with $f_k\to f$ uniformly on $K$. If $p_k\to p\in f(K)$ and $\dev_k(p_k)\in K$, then $p_k=f_k(\dev_k(p_k))$ for large $k$.
\item If $x_k\to x\in\tS$, then the densities $\rho_k(x_k)$ are bounded from above and from below by positive constants.
\item There are $C$ and $k_0$ such that for $k\ge k_0$ every $x\in\tS$ lies in a round disk $D$ for $\si_k$ with $\rho_D(x)\le C\rho_k(x)$.
\item Let $\phi_k\colon\DD\to\tS$ be holomorphic for $\si_k$, with $\phi_k(0)\to x\in\tS$. A subsequence converges, uniformly on compact subsets of $\DD$, to a map $\phi\colon\DD\to\tS$ that is holomorphic for $\si$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $W_0\subset W$ be a compact neighbourhood of $K$. If the distance between $\dev_k$ and $\dev$ on $f(W_0)$ is smaller than the distance from $K$ to $\bd W_0$, then $\dev_k$ has degree $1$ over the points of $K$ and over the points near $K$, as a map on the interior of $f(W_0)$. It is an orientation preserving local homeomorphism, so each of these points has exactly one preimage in $f(W_0)$. This defines $f_k$, which is continuous. If $w_k\to w$ in $K$ and $f_k(w_k)\to p$, then $\dev(p)=w$ and $p\in f(W_0)$, so $p=f(w)$. This is the uniform convergence. The last statement holds because $p_k\in f(W_0)$ for large $k$.

(b) and (c) Cover a compact fundamental set for $\Ga$ by finitely many sets $f^i(\frac12B_i)$, where $B_i$ is a round disk and $f^i$ is an inverse branch of $\dev$ on a neighbourhood of $\overline{B_i}$, and $\frac12B_i$ is the concentric disk of half the radius. By (a) there are inverse branches $f^i_k$ of $\dev_k$ on $\overline{B_i}$ for large $k$, and the sets $f_k^i(\frac23B_i)$ still cover the fundamental set. The sets $f_k^i(B_i)$ are round disks for $\si_k$, so the density of $\rho_k$ in the coordinate of $B_i$ is at most a constant on $\frac23B_i$. Suppose that the lower bound fails. For a subsequence there are an index $i$ and points of $\frac23B_i$ at which $u_k=\log\rho_k$ tends to $-\infty$. We have $\Delta u_k=\rho_k^2$, which is bounded on slightly larger disks, and $u_k$ is bounded from above there. By Harnack's inequality $u_k\to-\infty$ uniformly on $\frac23B_i$. The surface $S$ is connected and is covered by the images of the finitely many sets $f^i_k(\frac23B_i)$. Hence $u_k\to-\infty$ uniformly on all of them, and the area of $S$ for $\rho_k$ tends to $0$. By the Gauss--Bonnet theorem this area is $4\pi(g-1)$, a contradiction. This proves (b), since a neighbourhood of $x$ is covered by finitely many translates of the sets above. In (c) we take $D=f^i_k(B_i)$ for $x\in f_k^i(\frac23B_i)$ and use the invariance under $\Ga$.

(d) By the lower bound in the proof of (b), with $\frac23B_i$ replaced by $\frac34B_i$, there are $c,\eta_0>0$ such that for large $k$, $\eta\le\eta_0$ and $p\in f_k^i(\frac23B_i)$ the ball of radius $\eta$ about $p$ for $\rho_k$ lies in $f_k^i(B(\dev_k(p),\eta/c))$. The branches $f_k^i$ converge uniformly. So with respect to a fixed $\Ga$-invariant metric on $\tS$ the diameters of these balls tend to $0$ as $\eta\to0$, uniformly in $p\in\tS$ and in large $k$. By the Schwarz--Pick lemma the maps $\phi_k$ are $1$-Lipschitz from the hyperbolic metric of $\DD$ to $\rho_k$. Hence they are equicontinuous, and on compact subsets of $\DD$ they stay in a compact set. Let $\phi$ be the limit of a subsequence. Then $\dev_k\circ\phi_k\to\dev\circ\phi$ locally uniformly. Hence $\dev\circ\phi$ is holomorphic, and so is $\phi$.
\end{proof}

\begin{lemma}\label{lem:limits}
Let $\si_k\to\si$, let $D_k\subset\tS$ be round disks for $\si_k$, and let $x_k\in D_k$ with $x_k\to x\in\tS$. Suppose that $\rho_{D_k}(x_k)\le C\rho_k(x_k)$ with a constant $C$, or, equivalently, that the densities $\rho_{D_k}(x_k)$ are bounded. After passing to a subsequence there is a round disk $D_\infty\ni x$ for $\si$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every compact subset of $D_\infty$ lies in $D_k$ for all large $k$;
\item if $D_\infty$ is relatively compact in $\tS$, then so is $D_k$ for all large $k$, and $D_k$ is contained in any given neighbourhood of $\overline{D_\infty}$ for all large $k$;
\item $\rho_{D_k}(x_k)\to\rho_{D_\infty}(x)$, and the closed disks $\overline{\dev_k(D_k)}$ converge to $\overline{\dev(D_\infty)}$ in $\CP$.
\end{enumerate}
\end{lemma}
\begin{proof}
The two hypotheses are equivalent by Lemma~\ref{l:lem:branch}(b). Let $\phi_k\colon\DD\to D_k$ be conformal bijections for $\si_k$ with $\phi_k(0)=x_k$. Then $m_k=\dev_k\circ\phi_k$ is the restriction of a M\"obius map. By Lemma~\ref{l:lem:branch}(d) a subsequence of $\phi_k$ converges locally uniformly to a holomorphic map $\phi\colon\DD\to\tS$ with $\phi(0)=x$, and $m_k\to\dev\circ\phi$ locally uniformly on $\DD$. In the fixed coordinate $|m_k'(0)|=2/\rho_{D_k}(x_k)$ is bounded from below, so $\dev\circ\phi$ is not constant. Hence the maps $m_k$ converge in $\mathrm{PSL}_2(\C)$ to a M\"obius map $m$ with $\dev\circ\phi=m$ on $\DD$. So $\phi$ is injective and $D_\infty=\phi(\DD)$ is a round disk for $\si$. This gives (c), since $\rho_{D_\infty}(x)=2/|m'(0)|$. For (a) let $K\subset D_\infty$ be compact, and $r<1$ with $K\subset\phi(\{|\omega|<r\})$. Since $\phi_k\to\phi$ uniformly on $\{|\omega|\le r\}$ and $\phi$ is a homeomorphism onto its image, $\phi_k$ has degree $1$ over the points of $K$ for large $k$. Hence $K\subset\phi_k(\DD)=D_k$.

For (b), let $f$ be the inverse branch on a neighbourhood $N$ of $m(\overline\DD)$ given by Lemma~\ref{lem:closure}. We may choose $N$ connected and such that $f(N)$ is relatively compact and contained in the given neighbourhood of $\overline{D_\infty}$. Let $N_0\subset N$ be a compact connected neighbourhood of $m(\overline\DD)$. By Lemma~\ref{l:lem:branch}(a) there are inverse branches $f_k$ of $\dev_k$ on $N_0$ with $f_k\to f$ uniformly, and $f_k(N_0)\subset f(N)$ for large $k$ after shrinking $N_0$. For large $k$ we have $m_k(\overline\DD)\subset N_0$ and $f_k(m_k(0))=x_k=\phi_k(0)$. Then $\phi_k$ and $f_k\circ m_k$ are lifts of $m_k$ through $\dev_k$ which agree at $0$. Hence $\phi_k=f_k\circ m_k$ on $\DD$, and $D_k\subset f_k(N_0)$.
\end{proof}

\subsection{Disks with finitely many points of \texorpdfstring{$X$}{X}}
The next lemma supplies the compactness that is used in the proof of the local theorem. For the pattern of a circle packing the corresponding statement is \cite[Lemma 5.1]{LX}, with a combinatorial proof.

\begin{lemma}\label{lem:finite}
Let $V$ be Delaunay. If $D\subset\tS$ is a round disk and $D\cap X$ is finite, then $D$ is relatively compact in $\tS$.
\end{lemma}
\begin{proof}
Every point $x\in\tS$ lies in some round disk. Since $\Ga$ acts cocompactly and preserves round disks, there is a constant $C\ge1$ such that each $x\in\tS$ lies in a round disk $D_x$ with
\begin{equation}\label{eq:Dx}
 \rho_{D_x}(x)\le C\rho_{\tS}(x).
\end{equation}
Suppose that $D$ is not relatively compact. By Lemma~\ref{lem:closure} there is a point $\xi\in\bd\dev(D)$ at which $f$ does not extend. Choose the coordinate of $\CP$ such that $\dev(D)=\{\Im z>0\}$ and $\xi=0$. Put $x_h=f(ih)$ for $h>0$. By Lemma~\ref{lem:closure}(a), $x_h$ leaves every compact subset of $\tS$ as $h\to0$. Densities are taken with respect to $|dz|$, so $\rho_D(x_h)=1/h$.

\emph{Claim. We have $\rho_{\tS}(x_h)>1/(2Ch)$ for arbitrarily small $h$.} Suppose that $\rho_{\tS}(x_h)\le1/(2Ch)$ for all $h<h_0$, where $h_0<1$. Let $D'=D_{x_h}$ be as in \eqref{eq:Dx}. Then $\rho_{D'}(x_h)\le1/(2h)$. The inverse branches on $D$ and $D'$ agree on the overlap, so $0\notin\dev(D')$, since $f$ does not extend at $0$.

If $\infty\notin\dev(D')$, then $\dev(D')$ is a Euclidean disk or a half-plane. It is contained in the half-plane bounded by the tangent line at a boundary point nearest to $ih$. The distance of this point from $ih$ is at most $h$, since $0\notin\dev(D')$. Hence $\rho_{D'}(x_h)\ge1/h$, a contradiction.

If $\infty\in\dev(D')$, then the complement of $\dev(D')$ is a closed Euclidean disk with centre $a$ and radius $r>0$. It contains $0$, so $|a|\le r$ and $|ih-a|\le h+r$. Therefore
\[
 \frac1{2h}\ge\rho_{D'}(x_h)=\frac{2r}{|ih-a|^2-r^2}\ge\frac{2r}{h^2+2hr},
\]
which gives $2r\le h$. So the complement of $\dev(D')$ lies in $\{|z|\le h\}$, and $\{|z|>h\}\cup\{\infty\}\subset\dev(D')$. The point $i$ lies in this set and in $\dev(D)$. Hence $f(i)\in D'$ and
\[
 \rho_{\tS}(f(i))\le\rho_{D'}(f(i))\le\frac{2h}{1-h^2}.
\]
Letting $h\to0$ we get $\rho_{\tS}(f(i))=0$, which is impossible. This proves the claim.

Take $h_k\to0$ as in the claim and $\ga_k\in\Ga$ such that, after passing to a subsequence, $\ga_kx_{h_k}\to x\in\tS$. Since $x_{h_k}$ leaves every compact set, each element of $\Ga$ occurs only finitely often in the sequence, and we may assume that the $\ga_k$ are distinct. The disks $\ga_kD$ and the points $\ga_kx_{h_k}$ satisfy the hypothesis of Lemma~\ref{lem:limits}, for the constant sequence $\si$ and with the constant $2C$. Let $D_\infty$ be a limit disk. If $D_\infty$ contained a point $y\in X$, then $y\in\ga_kD$ for all large $k$, that is, $\ga_k^{-1}y\in D\cap X$. The action of $\Ga$ on $\tS$ is free, so these points are distinct, and $D\cap X$ would be infinite. Hence $D_\infty$ is empty. Since $V$ is Delaunay, $D_\infty$ is relatively compact. By Lemma~\ref{lem:limits}(b), $\ga_kD$ is relatively compact for large $k$, and so is $D$. This is a contradiction.
\end{proof}

\subsection{Relation with convex hulls}
We use the following standard facts on the end $E$ of $\si$; see \cite{KP,Dumas,Sch}. The universal cover $\tE$ of the interior of $E$ is a union of open half-spaces $H_D$, one for each round disk $D\subset\tS$, and $\dev$ extends to a local isometry $\tE\to\HH^3$ which is injective on each $H_D$. We write $P_D$ for the plane bounding $\dev(H_D)$. The space $\tE\cup\bd_0\tE$ is complete, and $\Ga$ acts cocompactly on $\bd_0\tE$. The surface $\bd_0\tE$ is locally concave as seen from $\tE$, and a support plane at a point of $\bd_0\tE$ bounds a half-space $H_D\subset\tE$. The convex hull $\mathcal K$ of $X$ is the complement in $\tE\cup\bd_0\tE$ of the union of the $H_D$ with $D$ empty. It is \emph{proper} if it contains a neighbourhood of $\bd_0\tE$. Since $\mathcal K$ is $\Ga$-invariant and $\Ga$ acts cocompactly on $\bd_0\tE$, it then contains the $\delta$-neighbourhood of $\bd_0\tE$ for some $\delta>0$.

We also use the following. If $D\subset D'$, then $H_D\subset H_{D'}$. If $H_D\cap H_{D'}\neq\emptyset$, then $D\cap D'\ne\emptyset$: a geodesic ray from a common point to a point of $\dev(D)\cap\dev(D')$ stays in both half-spaces by convexity, and its two lifts agree. This also holds if the common point lies in the open half-space $H_{D'}$ and on the plane $P_D$, provided that $P_D$ lifts to $\tE$ as the frontier of $H_D$. Finally, $\dev$ is an isometry on $H_{D''}$, so if $D''\supset\overline{D'''}$, then every limit in $\tE\cup\bd_0\tE$ of a sequence of points of $H_{D'''}$ whose images converge in $\HH^3$ lies in $H_{D''}$.

\begin{proposition}\label{prop:hull}
$V$ is Delaunay for $\si$ if and only if the convex hull of $V$ in $E$ is proper.
\end{proposition}
\begin{proof}
Suppose that $V$ is Delaunay and the hull is not proper. By cocompactness there are empty disks $D_k$ and points $y_k\in H_{D_k}$ with $y_k\to y\in\bd_0\tE$. Let $w_k\in H_{D_k}$ be the point at distance $1$ from $y_k$ on the geodesic ray from $y_k$ orthogonal to $P_{D_k}$ and pointing away from it. The ball of radius $1$ around $w_k$ lies in $H_{D_k}\subset\tE$. The points $w_k$ stay in a bounded subset of the complete space $\tE\cup\bd_0\tE$, so after passing to a subsequence they converge to a point $w$ at distance at least $1$ from $\bd_0\tE$, and $w\in H_{D_k}$ for large $k$. So any two of the disks $D_k$ with large $k$ intersect, and their inverse branches agree on the overlap. The planes $P_{D_k}$ have bounded distance from $\dev(w)$, and we may assume that the disks $\dev(D_k)$ converge to an open round disk. Let $x_k\in D_k$ be the endpoint of the ray from $y_k$. Then $\dev(x_k)$ converges to an interior point of the limit disk. For a fixed large $l$ we have $x_k=(\dev|_{D_l})^{-1}(\dev(x_k))$ for all large $k$, so $x_k$ converges in $\tS$, and $\rho_{D_k}(x_k)/\rho_{\tS}(x_k)$ is bounded. Let $D_\infty$ be the limit disk of Lemma~\ref{lem:limits}. It is empty, hence relatively compact. By Lemma~\ref{lem:closure} there are round disks $D''\supset\overline{D'''}$, $D'''\supset\overline{D_\infty}$ in $\tS$, and $D_k\subset D'''$ for large $k$ by Lemma~\ref{lem:limits}(b). Thus $y_k\in H_{D'''}$, and $y$ lies in the closure of $H_{D'''}$, which is contained in $H_{D''}\subset\tE$. This is a contradiction.

Conversely, suppose that $\mathcal K$ contains the $\delta$-neighbourhood of $\bd_0\tE$, with $\delta>0$, and let $D$ be an empty disk which is not relatively compact. Then $H_D\cap\mathcal K=\emptyset$, and all points of the closure of $H_D$ have distance at least $\delta$ from $\bd_0\tE$. In particular $P_D$ lifts to $\tE$. Choose coordinates as in the proof of Lemma~\ref{lem:finite}: $\dev(D)=\{\Im z>0\}$, and $f$ does not extend at $0$. In the upper half-space model let $y(s)\in P_D$ be the point over $0$ at height $h=e^{-s}$. Let $d(s)$ be its distance from $\bd_0\tE$ and $\psi=\sinh d\ge\sinh\delta$. Fix $s_0$, and let $b\in\bd_0\tE$ be a point nearest to $y(s_0)$. The ball of radius $d(s_0)$ around $y(s_0)$ touches $\bd_0\tE$ at $b$, so its tangent plane at $b$ is a support plane and bounds a half-space $H_{D'}\subset\tE$. For $s$ near $s_0$ we have $d(s)\ge\dist(y(s),P_{D'})$, with equality at $s_0$. Along a geodesic the function $F(s)=\sinh\dist(y(s),P_{D'})$ satisfies $F''=F$. So near every $s_0$ the function $\psi$ is bounded below by a smooth function that agrees with it at $s_0$ and whose second derivative at $s_0$ is at least $\sinh\delta$. A continuous function with this property for the bound $0$ in place of $\sinh\delta$ is convex, by the maximum principle applied after adding $\eta(s-c)^2$ with small $\eta>0$. Hence $\psi(s)-\frac12s^2\sinh\delta$ is convex, and $d(s)\to\infty$ as $s\to\infty$.

Now take $s$ large, $h=e^{-s}$ and $D'$ as above for $s_0=s$. The point $y(s)$ lies in $H_{D'}$ and in the closure of $H_D$, so $D\cap D'\ne\emptyset$ and $0\notin\dev(D')$. If $\infty\notin\dev(D')$, then $\dev(D')$ lies in a half-plane that does not contain $0$, and $y(s)$, which lies over $0$, is not in $\dev(H_{D'})$. So the complement of $\dev(D')$ is a closed Euclidean disk with centre $a$ and radius $r\ge|a|$. The distance formula gives
\[
 \sinh d(s)=\frac{|a|^2+h^2-r^2}{2rh}\le\frac h{2r}.
\]
For large $s$ this gives $2r\le h$. As in the proof of Lemma~\ref{lem:finite} it follows that $\rho_{\tS}(f(i))\le2h/(1-h^2)$, a contradiction as $h\to0$.
\end{proof}

From now on $V$ is Delaunay.

\section{The Delaunay decomposition}\label{sec:decomp}

A subset $U\subset X$ is \emph{cofinite} if $X\sm U$ is finite. In this section $U$ is cofinite. A round disk $D$ with $D\cap U=\emptyset$ is called $U$-empty. By Lemma~\ref{lem:finite} it is relatively compact, and by Lemma~\ref{lem:closure} its inverse branch extends to a neighbourhood of the closed disk. We write $\overline D$ for the closure in $\tS$; it is an embedded closed disk. The set $P_U(D)=\overline D\cap U$ is a finite subset of $\bd D$. Let $\conv_D(P)$ be the hyperbolic convex hull in $D$ of a finite set $P\subset\bd D$ of ideal points.

\subsection{Faces and strips}

\begin{lemma}\label{lem:thurston}
For each $x\in\tS\sm U$ there is exactly one $U$-empty round disk $D\ni x$ with $x\in\conv_D(P_U(D))$.
\end{lemma}
\begin{proof}
\emph{Existence.} There is a $U$-empty round disk containing $x$, because $U$ is discrete. By Lemma~\ref{lem:limits}, applied to the constant sequence $\si$, the minimum of $\rho_D(x)$ over the $U$-empty round disks $D\ni x$ is attained: the hypothesis holds for a minimizing sequence, a limit disk is $U$-empty by (a), and the densities converge by (c). Let $D$ be a minimizer. Take a coordinate with $\dev(D)=\DD$ and $\dev(x)=0$. The set $\conv_D(P_U(D))$ contains $x$ if and only if $0$ is in the Euclidean convex hull of $P=\dev(P_U(D))\subset\bd\DD$. Otherwise there are $u\in\C$, $|u|=1$, and $m>0$ with $\Re(\bar uz)\le-m$ for all $z\in P$. For small $s>0$ let $D_s$ be the Euclidean disk with centre $su$ and radius $R_s$, $R_s^2=1+sm$. For $z\in P$ we have $|z-su|^2\ge1+2sm+s^2>R_s^2$. Since $f$ extends to a neighbourhood of $\overline\DD$, for small $s$ the disk $D_s$ lifts to a $U$-empty disk containing $x$. Its density at $x$ is $2R_s/(R_s^2-s^2)=2-sm+O(s^2)<2$, a contradiction.

\emph{Uniqueness.} Let $D$ be a disk as in the statement, with the coordinate above, and let $D'\ne D$ be another $U$-empty disk containing $x$. We show that $\rho_{D'}(x)>2=\rho_D(x)$. By symmetry this proves uniqueness. The inverse branches on $D$ and $D'$ agree, also on $\bd D$ inside $\dev(D')$, so $\dev(D')\cap P=\emptyset$. Suppose that $\rho_{D'}(x)\le2$. For each $u\ne0$ the set $P$ contains a point $z$ with $\Re(\bar uz)\ge0$, since $0\in\conv(P)$. If $\dev(D')$ is a Euclidean disk with centre $a$ and radius $r$, then $2r/(r^2-|a|^2)\le2$, so $|a|^2\le r^2-r$. Choose $z\in P$ with $\Re(\bar az)\ge0$. As $z\notin\dev(D')$ we get $r^2\le|z-a|^2\le1+|a|^2\le1+r^2-r$, so $r\le1$. Then $|a|^2\le r^2-r\le0$, so $a=0$, $r=1$ and $D'=D$. If $\dev(D')$ is a half-plane $\Re(\bar uz)>-d$ with $|u|=1$ and $d>0$, it contains a point of $P$. If $\dev(D')=\{|z-a|>r\}\cup\{\infty\}$, choose $z\in P$ with $\Re(\bar az)\le0$. Then $|z-a|^2\ge1+|a|^2>r^2$, and $z\in\dev(D')$. Both cases are impossible.
\end{proof}

If $|P_U(D)|\ge3$, we call $F_D=\conv_D(P_U(D))$ a \emph{face} and $D$ a \emph{face disk} of $U$. The face is an ideal polygon with finitely many vertices. If $|P_U(D)|=2$, then $\conv_D(P_U(D))$ is a geodesic of $D$. By Lemma~\ref{lem:thurston} the set $\tS\sm U$ is the disjoint union of the faces and of these geodesics. We now group the geodesics into strips.

Let $p,q\in P_U(D)$ be distinct, and take a coordinate $Z$ on $\overline D$ with $Z(p)=0$, $Z(q)=\infty$. Put
\begin{equation}\label{eq:logcoord}
 s=x+iy=\log Z .
\end{equation}
The round disks with $0,\infty$ on their boundary are the sectors $D^\alpha=\{|y-\alpha|<\pi/2\}$, and the geodesic of $D^\alpha$ from $0$ to $\infty$ is the line $y=\alpha$. Let $D=D^\alpha$ and let $[\alpha_-,\alpha_+]\ni\alpha$ be the maximal interval such that the inverse branch extends along the disks $D^{\beta}$, $\beta\in[\alpha_-,\alpha_+]$, and all of them are $U$-empty. It is closed, since a limit of $U$-empty disks through a common point is $U$-empty by Lemma~\ref{lem:limits}(a), and the limit disk meets the approximating disks, so the inverse branch extends along it.

We have $\alpha_+-\alpha_-<\pi$. Otherwise the inverse branches on the closures of $D^\beta$, $\beta\in[\alpha_-,\alpha_-+\pi]$, cover $\CP$. They all agree near $0$ with the local inverse at $p$, so they agree along the ray where $\overline{D^{\alpha_-}}$ and $\overline{D^{\alpha_-+\pi}}$ meet again. They define a section of $\dev$ over $\CP$, and $\tS$ would contain a sphere.

Since $\overline{D^{\alpha_+}}$ has an embedded neighbourhood with finitely many points of $U$, maximality implies that there is a point of $U$ on the ray $y=\alpha_++\pi/2$. In the same way there is a point of $U$ on the ray $y=\alpha_--\pi/2$. So $D^{\alpha_\pm}$ are face disks. If $\alpha_-<\alpha_+$, then $D^{\alpha_+}$ has no point of $U$ on the ray $y=\alpha_+-\pi/2$, because this open ray lies in $D^{\beta}$ for $\beta<\alpha_+$ close to $\alpha_+$. Thus the line $y=\alpha_+$ is a side of the face $F_{D^{\alpha_+}}$, which lies in $y\ge\alpha_+$, and $y=\alpha_-$ is a side of $F_{D^{\alpha_-}}$, which lies in $y\le\alpha_-$. We call
\[
 L_e=\{\alpha_-\le y\le\alpha_+\}
\]
the \emph{strip} of the edge $e=pq$, the lines $y=\alpha_\pm$ its \emph{seams}, and $\theta_e=\alpha_+-\alpha_-\in(0,\pi)$ its angle. If $\alpha_-=\alpha_+$, then $D^\alpha$ is a face disk and the line $y=\alpha$ is a diagonal of $F_D$. Conversely, every side of a face is a seam of exactly one strip: rotate the face disk away from the face.

We have shown that $\tS\sm U$ is tiled by the faces and the strips, which have disjoint interiors, and that each side of a face is glued to a side of another face through a strip. In $\HH^3$ the plane bounded by $\bd D^\alpha$ rotates about the geodesic $pq$, so $\theta_e$ is the exterior dihedral angle of the hull at $pq$.

\subsection{The view from a vertex}\label{sec:view}
Fix $p\in X$. Let $z_p\colon\tS\to\CP$ be a developing map with $z_p(p)=\infty$. It is unique up to $z\mapsto az+b$. We choose these maps such that $z_{\ga p}\circ\ga=z_p$ for $\ga\in\Ga$. This is possible since $\Ga$ acts freely on $X$. The inverse germ of $z_p$ at $\infty$ with value $p$ is denoted by $f_p$. The definitions and the elementary properties in the next paragraph are from \cite[Section 5.1]{LX}, and part (a) of Lemma~\ref{lem:polygon} corresponds to \cite[Lemma 5.2]{LX}.

An open half-plane $W\subset\C$ is \emph{admissible} if $f_p$ extends to an inverse branch of $z_p$ on $W$, agreeing with the germ near $\infty$. Two admissible half-planes that meet have a connected unbounded intersection, so their branches agree on it. Let $O_p$ be the union of $\{\infty\}$ and all admissible half-planes. It is a neighbourhood of $\infty$, and there is an inverse branch $f_p\colon O_p\to\tS$. The set $B_p=\CP\sm O_p$ is an intersection of closed half-planes. It is convex and compact in $\C$, and nonempty since $\tS$ contains no sphere. A point $q\in X\sm\{p\}$ is \emph{visible} from $p$ if $z_p(q)\in O_p$ and $f_p(z_p(q))=q$. The images $z_p(q)$ of different visible points are different. They are bounded, since $p$ is isolated in $X$, and can accumulate only on $B_p$, since $f_p$ is continuous on $O_p$ and $X$ is discrete. For \emph{any} subset $U\subset X$ put
\begin{equation}\label{eq:DpU}
 D_p(U)=\conv\bigl(B_p\cup\{z_p(q):q\in U\text{ visible from }p\}\bigr),
\end{equation}
a nonempty compact convex set. The set $O_p$, the branch $f_p$ and the notion of visibility depend only on $p$ and the developing map, not on $U$. So a point that is visible from $p$ stays visible when other points are deleted, and
\begin{equation}\label{eq:mono}
 D_p(U')\subset D_p(U)\quad\text{for }U'\subset U .
\end{equation}
For an open half-plane $W$ we have
\begin{equation}\label{eq:halfplane}
 W\cap D_p(U)=\emptyset\iff W\subset O_p\ \text{ and }\ f_p(W)\cap U=\emptyset .
\end{equation}

\begin{lemma}\label{lem:polygon}
Let $U$ be cofinite and $p\in U$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $D_p(U)$ is a convex polygon with nonempty interior, $B_p\subset\operatorname{int}D_p(U)$, and its corners are images of visible points of $U$.
\item The faces of $U$ with vertex $p$ correspond to the sides of $D_p(U)$. If $W$ is the open half-plane exterior to a side, then $f_p(W)$ is the face disk, and the vertices of the face other than $p$ are the points of $U$ on the side.
\item The edges of $U$ at $p$ correspond to the corners of $D_p(U)$, and $\theta_{pq}$ is the exterior angle of $D_p(U)$ at the corner $z_p(q)$. In particular $p$ has at least three edges.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\ell$ be a support line of $D_p(U)$ and let $W$ be an open half-plane bounded by $\ell$ that misses $D_p(U)$. By \eqref{eq:halfplane}, $f_p(W)$ is a $U$-empty round disk. By Lemmas~\ref{lem:finite} and \ref{lem:closure}, $f_p$ extends to a neighbourhood of $\overline W\cup\{\infty\}$ in $\CP$. This contains a half-plane larger than $W$, so $\ell\subset O_p$ and $\ell\cap B_p=\emptyset$. Hence no support line of $D_p(U)$ meets $B_p$. If $D_p(U)$ were contained in a line, that line would be a support line that contains $B_p\ne\emptyset$. So the interior is nonempty and contains $B_p$. The extreme points of $D_p(U)$ are therefore images of visible points of $U$. They can accumulate only on $B_p$, so their number is finite.

(b) If $W$ is exterior to a side, then $f_p(W)$ is $U$-empty, $p$ lies on its boundary, and by (a) the two endpoints of the side are visible and lie on its boundary. So it is a face disk. A point of $U$ on the boundary has its image in $\ell\subset O_p$ and is visible, hence lies in $\ell\cap D_p(U)$. Conversely let $D$ be a face disk with $p\in\bd D$. Then $W=z_p(D)$ is a half-plane, and the branch on $D$ agrees near $\infty$ with the germ $f_p$. Therefore $W$ is admissible and misses $D_p(U)$. Its boundary contains at least two visible points of $U$, so it contains a side.

(c) Let $z_p(q)$ be a corner. In the coordinate $Z=1/(z_p-z_p(q))$, or its inverse, the disks $D^\alpha$ above are the half-planes bounded by lines through $z_p(q)$. By \eqref{eq:halfplane} the $U$-empty ones are the exterior half-planes of the support lines at this corner. Their normals fill an interval whose length is the exterior angle. The converse is clear from (b).
\end{proof}

\subsection{Triangulations}\label{sec:tri}
Let $\cT(U)$ be a triangulation obtained by cutting each face of $U$ into ideal triangles by diagonals. We realize the triangles in the face disks. They are oriented by $\tS$. The three vertices of a triangle have distinct images in any developing coordinate. A diagonal is regarded as a strip of width $\theta_e=0$ whose two seams coincide. By Lemma~\ref{lem:polygon} each vertex $p\in U$ lies on finitely many triangles. In the chart $z_p$ the neighbours of $p$ are points $z_1,\dots,z_m$ on the boundary of $D_p(U)$, which we number cyclically in the counterclockwise order. They include all corners. For the edge from $p$ to $z_j$ the third vertex of the triangle on the left is $z_{j-1}$, and on the right it is $z_{j+1}$.

For $U=X$ everything is $\Ga$-invariant. A face of $X$ has trivial stabilizer, since $\Ga$ is torsion free and acts freely on $X$. So a triangulation $T$ of $S$ as in the introduction lifts to a triangulation $\cT(X)$. By Lemma~\ref{lem:polygon} and since $V$ is finite, there are finitely many faces and strips modulo $\Ga$. The closures of the tiles are compact, so the tiling is locally finite. The graph formed by $X$ and the edges of $X$ is connected. Indeed the vertices of a tile are connected in the graph, and two tiles that meet have a common vertex. Hence the unions of the closed tiles belonging to different components are disjoint, closed and open in $\tS$.

\section{Edge invariants, angles and the Hermitian form}\label{sec:form}

\subsection{Deformations with fixed conformal structure}
The pairs $(\si,V)$ up to isotopy form a complex manifold which fibres over the Teichm\"uller space. The tangent space of the fibre over $c$ is $\cU$. Indeed the projective structures with conformal structure $c$ form an affine space over $H^0(S,K_c^2)$ by the Schwarzian derivative, and there are no nonzero holomorphic vector fields on $(S,c)$. An infinitesimal deformation of $(\si,V)$ that fixes $c$ to first order is an element $u=(q,a)$ of $\cU$. It is trivial if $u=0$.

Let $u=(q,a)$, and let $\dev_t$ and $x_i(t)$ describe a corresponding variation, where $x_i(t)$ are the lifted points. In a developing coordinate $z$ we put $v=\dot{\dev}$. This is a holomorphic vector field on $\tS$, and
\begin{equation}\label{eq:schwarz}
 v'''=q_z,\qquad q=q_z\,dz^2 .
\end{equation}
It is determined by $q$ up to adding a M\"obius field, and $\ga^*v-v$ is a M\"obius field for $\ga\in\Ga$. The velocity of the developed point $z_i=\dev(x_i)$ is $\dot z_i=v(x_i)+a_i$.

\subsection{Edge invariants}
Choose a nonzero tangent vector at each point of $V$ and vary it smoothly with $u$. Let $\phi_i$ be its coefficient at $z_i$ in the coordinate $z$. For an edge $ij$ of $T$, lifted to $\tS$, put
\begin{equation}\label{eq:lambda}
 \la_{ij}=\frac{d}{dt}\,\frac12\log\frac{(z_i-z_j)^2}{\phi_i\phi_j}
 =\frac{\dot z_i-\dot z_j}{z_i-z_j}-\frac12\Bigl(\frac{\dot\phi_i}{\phi_i}+\frac{\dot\phi_j}{\phi_j}\Bigr).
\end{equation}
The function $(z_i-z_j)^2/(\phi_i\phi_j)$ is invariant under M\"obius maps. So $\la_{ij}$ does not depend on the coordinate or on the lift, and it does not change when a M\"obius field is added to $v$. A tangent vector at an ideal point determines a horosphere, whose Euclidean diameter in the upper half-space is a constant times $|\phi_i|$. The length $l_{ij}$ of the edge between the horospheres is $\log|(z_i-z_j)^2/(\phi_i\phi_j)|$ up to a constant. Hence $\Re\la_{ij}=\frac12\dot l_{ij}$. The imaginary part is a twist. A different choice of the frames replaces $\la_{ij}$ by $\la_{ij}+\tau_i+\tau_j$.

Let $J$ be the set of edges of $T$. For a triangle $A$ with positively ordered vertices $i,j,k$ and for lists $\la,\mu\in\C^J$ put
\begin{equation}\label{eq:omegaA}
 \omega_A(\la,\mu)=\la_{ij}(\mu_{ki}-\mu_{jk})+\la_{jk}(\mu_{ij}-\mu_{ki})+\la_{ki}(\mu_{jk}-\mu_{ij}),
 \qquad \Om=\sum_{A}\omega_A ,
\end{equation}
where the sum is over the triangles of $T$. Each $\omega_A$ is skew. Collecting the terms of an edge we get
\begin{equation}\label{eq:B}
 \Om(\la,\mu)=\sum_{e\in J}\la_e(B\mu)_e,\qquad (B\mu)_{ij}=\mu_{ik}-\mu_{il}+\mu_{jl}-\mu_{jk},
\end{equation}
where $ijk$ is the triangle on the left and $jil$ the triangle on the right of the lifted oriented edge $ij$. The matrix $B$ is real and skew. This is the skew form of Penner's length coordinates; compare \cite{Lam,LX}. All sums are over edges and triangles of $S$, each taken with one lift, so loops, multiple edges and triangles glued to themselves cause no difficulty.

\begin{lemma}\label{lem:kerB}
If $\la_{ij}=\tau_i+\tau_j$ for a function $\tau$ on $V$, then $B\la=0$. For every $\mu$ and every $p\in V$ the sum of $(B\mu)_e$ over the edges at $p$, with loops counted twice, is zero.
\end{lemma}
\begin{proof}
The first statement follows by substitution. The second follows from the first with $\tau$ the indicator function of $p$, because $B$ is skew.
\end{proof}

\subsection{Shears and angles}
Let $\la=\la(u)$ and $x=x(u)=B\la(u)$. By \eqref{eq:lambda} the frames cancel in $x$ and
\begin{equation}\label{eq:cr}
 x_{ij}=\frac d{dt}\log\frac{(z_i-z_k)(z_j-z_l)}{(z_i-z_l)(z_j-z_k)}.
\end{equation}
Use a moving coordinate $Z$ in which $z_i,z_j$ stay at $0,\infty$. Then
\begin{equation}\label{eq:x0inf}
 x_{ij}=\frac{\dot Z_k}{Z_k}-\frac{\dot Z_l}{Z_l}.
\end{equation}
With $s=x+iy=\log Z$ as in \eqref{eq:logcoord}, the triangle on the left has its vertex $Z_k$ on the ray $y=\alpha_++\pi/2$, and the triangle on the right has $Z_l$ on the ray $y=\alpha_--\pi/2$. So $\arg Z_k-\arg Z_l=\theta_{ij}+\pi$.

\begin{definition}\label{def:angle}
For a nearby pair $(\si_t,V_t)$ and an edge $ij$ of $T$, the angle $\theta_{ij}(t)$ is defined by $\arg Z_k-\arg Z_l=\theta_{ij}(t)+\pi$, continuously in $t$. It is the signed angle between the circumdisks of the two triangles at $ij$. For a diagonal of a face $\theta_{ij}(0)=0$, and $\theta_{ij}(t)$ may have either sign. The derivative of the angle is $\dot\theta_e(u)=\Im x_e(u)$. We say that $u$ \emph{fixes the angles of $T$} if $\dot\theta_e(u)=0$ for all $e\in J$, diagonals included.
\end{definition}

The real part of $x_e$ is the derivative of the shear along $e$. So $x_e$ is the variation of the complex shear.

\subsection{The Hermitian form}
Choose the frames constant in fixed local holomorphic coordinates of $S$ near $V$. Then $\la(u)$ is complex linear in $u$. For another choice $\la(u)$ changes by a list $\tau_i+\tau_j$, which lies in the kernel of $B$. Hence
\begin{equation}\label{eq:H}
 H(u,u')=\frac1{2i}\,\Om\bigl(\overline{\la(u)},\la(u')\bigr)
\end{equation}
is well defined. It is conjugate linear in $u$ and linear in $u'$. Since $B$ is real and skew, $H$ is Hermitian. Writing $\la(u)=r+iw$ with real $r,w$ we get $H(u,u)=r^{\mathsf T}Bw$, that is,
\begin{equation}\label{eq:Huu}
 H(u,u)=\sum_{e\in J}\Re\la_e(u)\,\Im x_e(u)=\frac12\sum_{e\in J}\dot l_e(u)\,\dot\theta_e(u).
\end{equation}
This form was introduced in \cite[Section 4]{LX} for the pattern of the contacts of a circle packing.

\section{Isotropy}\label{sec:iso}

\begin{proposition}\label{prop:iso}
$\Om(\la(u),\la(u'))=0$ for all $u,u'\in\cU$.
\end{proposition}

The argument is that of \cite[Lemma 3.3]{LX}, for general angles and faces. By bilinearity and skewness it suffices to treat the two cases $u=(0,a)$ with $u'$ arbitrary, and $u=(q,0)$, $u'=(q',0)$.

\subsection{Motions of the points}\label{sec:isopoints}
Let $u=(0,a)$. For $p\in X$ let $a_p\in\C$ be the velocity of $p$ in the coordinate $1/z_p$. By the choice of the charts, $a_{\ga p}=a_p$. Take at $p$ a frame that is constant in the coordinate $1/z_p$. If $j$ is a neighbour of $p$ and $z_j=z_p(j)$, the motion of $p$ contributes $-a_pz_j$ to $\la_{pj}$. This follows from \eqref{eq:lambda} in the coordinate $1/z_p$ if $z_j\ne0$. If we replace $z_p$ by $z_p+b$, the contributions change by a constant that does not depend on $j$, which is a change of the frame at $p$. So the formula is valid, up to a list $\tau_i+\tau_j$, also when some $z_j$ is zero. Thus we may take
\begin{equation}\label{eq:lambdaa}
 \la_{pj}(0,a)=-a_p\,z_p(j)-a_j\,z_j(p),
\end{equation}
where in the last term $z_j(p)$ is the value at $p$ of the chart $z_j$ belonging to the vertex $j$. For any list $\mu$ with $x=B\mu$ we get
\begin{equation}\label{eq:endpoints}
 \Om(\la(0,a),\mu)=-\sum_{p}a_p\sum_{j}z_p(j)\,x_{pj}.
\end{equation}
The outer sum is over representatives $p$ of $V$ in $X$ and the inner sum over the edges of the lifted star of $p$. A loop at $p$ occurs twice in this star, once for each end, as it should.

Let $\mu=\la(u')$. Choose a moving coordinate that keeps $p$ at $\infty$ and equals $z_p$ at $t=0$. Let $z_j$, $\dot z_j$ be the positions and velocities of the neighbours in this coordinate, in counterclockwise order. By Section~\ref{sec:tri} and \eqref{eq:cr},
\begin{equation}\label{eq:sj}
 x_{pj}=s_j-s_{j-1},\qquad s_j=\frac{\dot z_{j+1}-\dot z_j}{z_{j+1}-z_j}.
\end{equation}
Therefore $\sum_jz_jx_{pj}=-\sum_j(z_{j+1}-z_j)s_j=-\sum_j(\dot z_{j+1}-\dot z_j)=0$. This proves the first case.

\subsection{Normalized fields}\label{sec:norm}
Let $u=(q,0)$, with field $v$. For a triangle $A$ of $\cT(X)$ let $v_A$ be the field $v$ minus the M\"obius field that agrees with $v$ at the three vertices of $A$. It vanishes at these vertices and is uniquely determined by $q$ and $A$. Hence $\ga^*v_{\ga A}=v_A$.

Let $ij$ be an oriented edge with $A$ on the left and $A'$ on the right. Let $Z$ be a coordinate with $i=0$, $j=\infty$, and $s=\log Z$. Put $w_A=v_A(Z)/Z$, the coefficient of $v_A$ in the coordinate $s$, and $q=Q\,ds^2$. A computation gives
\begin{equation}\label{eq:Q}
 Q=w_A'''-w_A',\qquad Q=O(e^{-2|x|}),\qquad w_A',w_A''=O(e^{-|x|})\quad(|x|\to\infty),
\end{equation}
uniformly for bounded $y$. The estimates hold because $q$ and $v_A$ are holomorphic at $i$ and $j$ and $v_A$ vanishes there.

The difference $v_A-v_{A'}$ is a M\"obius field which vanishes at $0$ and $\infty$, so $w_A-w_{A'}$ is constant. We compute it with a representative $v$ that vanishes at $i$ and $j$. Then $v_A=v-Z\,v(Z_k)/Z_k$ and $v_{A'}=v-Z\,v(Z_l)/Z_l$. By \eqref{eq:x0inf},
\begin{equation}\label{eq:jump}
 w_A-w_{A'}=-x_{ij}(u).
\end{equation}
Next, $w_A\to v_A'(i)$ as $x\to-\infty$ and $w_A\to-v_A'(j)$ as $x\to\infty$. Here $v_A'(i)$ is the derivative of the field at its zero, which does not depend on the coordinate. The frames are constant on $S$ and the points do not move, so $\dot\phi_i/\phi_i=v_A'(i)$ in \eqref{eq:lambda}. Hence, along any line $y=\mathrm{const}$ in the closed strip,
\begin{equation}\label{eq:trace}
 \int_{i}^{j}Q\,ds=\bigl[w_A''-w_A\bigr]_{-\infty}^{+\infty}=v_A'(i)+v_A'(j)=-2\la_{ij}(u).
\end{equation}

\subsection{Variations of the projective structure}
Let $u=(q,0)$, $u'=(q',0)$, and let $\hat v_A$ be the normalized fields of $u'$, with coefficients $\hat w_A$ on the strips. On a triangle $A$ consider the holomorphic one-form $q\hat v_A$. On the strip of an edge $ij$ take $q\hat v_A$, where $A$ is the triangle on the left of $ij$ for a chosen orientation. By equivariance these forms are defined on the tiles modulo $\Ga$, and there are finitely many tiles. Integrate each form over the positively oriented boundary of its tile. All fields are holomorphic at the vertices, so the integral over a small arc of radius $\eps$ around a vertex is $O(\eps)$, and the sum of the boundary integrals is $0$. On the left seam of the strip the two forms agree and their integrals cancel. On the right seam, oriented from $i$ to $j$, the strip lies on the left and the triangle $A'$ on the right. For a diagonal this is the only seam. By \eqref{eq:jump} and \eqref{eq:trace} the contribution is
\[
 \int_i^jQ\,(\hat w_A-\hat w_{A'})\,ds=-x_{ij}(u')\cdot(-2\la_{ij}(u)).
\]
Summing over the edges gives $0=2\sum_e\la_e(u)x_e(u')=2\Om(\la(u),\la(u'))$. This proves Proposition~\ref{prop:iso}.\qed

\begin{corollary}\label{cor:ker}
If $u\in\cU$ and $\Im x_e(u)=0$ for all $e\in J$, then $H(u,u')=0$ for all $u'\in\cU$. The same holds if $\Re x_e(u)=0$ for all $e\in J$.
\end{corollary}
\begin{proof}
Let $x=B\la(u)$. Since $B$ is real and skew, $H(u,u')=-\frac1{2i}\sum_e\overline{x_e}\,\la_e(u')$. In the first case $\bar x=x$, in the second $\bar x=-x$. So $H(u,u')=\pm\frac1{2i}\Om(\la(u),\la(u'))=0$ by Proposition~\ref{prop:iso}.
\end{proof}

\section{The projective block}\label{sec:q}

The following formula and its proof extend \cite[Proposition 4.4]{LX}, where the strips have angle $\pi/2$. On a face disk with an upper half-plane coordinate $z=\xi+i\eta$ and $q=q_z\,dz^2$, the measure $\eta^2|q_z|^2d\xi\,d\eta$ does not depend on the coordinate. On a strip let $Q,w$ be as in Section~\ref{sec:norm}. The function $w'$ does not depend on the normalization of $v$ by \eqref{eq:jump}.

\begin{proposition}\label{prop:q}
For $q\in H^0(S,K_c^2)$ and $u=(q,0)$,
\begin{equation}\label{eq:qblock}
 H(u,u)=\sum_{F}\int_F\eta^2|q_z|^2\,d\xi\,d\eta+\frac12\sum_e\int_{L_e}\bigl(|Q|^2+|w''|^2+|w'''|^2\bigr)dx\,dy ,
\end{equation}
where the sums are over the faces and the strips of $S$. In particular $H$ is positive definite on $H^0(S,K_c^2)$.
\end{proposition}
\begin{proof}
\emph{The fields.} Let $D$ be a round disk, $x_0\in D$, and let $v$ be a holomorphic field near $x_0$. Let $m$ be the M\"obius field with the same two-jet as $v$ at $x_0$, and let $m^*$ be its image under the reflection in $\bd D$. Put
\[
 \Psi_D[v](x_0)=\tfrac12\bigl(v(x_0)-m^*(x_0)\bigr).
\]
This definition is natural under M\"obius maps.

If $D$ is the upper half-plane, then $m(\zeta)=v+(\zeta-z)v'+\frac12(\zeta-z)^2v''$ at $z=x_0$, and $m^*(\zeta)=\overline{m(\bar\zeta)}$. So
\begin{equation}\label{eq:Psiz}
 \Psi_D[v]=\tfrac12\Bigl(v-\overline{v-(z-\bar z)v'+\tfrac12(z-\bar z)^2v''}\Bigr),\qquad
 \dbar\Psi_D[v]=-\tfrac14\overline{(z-\bar z)^2v'''}=\eta^2\,\overline{q_z}.
\end{equation}

Now let $x_0$ be a point of the strip of an edge $ij$, with $s$-coordinate $s_0=x+iy$, and let $D=D^y$ be the round disk whose geodesic from $i$ to $j$ passes through $x_0$. In the coordinate $s-iy$ the reflection in $\bd D^y$ is $s\mapsto\bar s+i\pi$ modulo $2\pi i$. The osculating M\"obius field has in the coordinate $s$ the form $a\,e^{s-s_0}+b+c\,e^{-(s-s_0)}$ with $a+c=w''(s_0)$ and $b=w(s_0)-w''(s_0)$. The reflected field has at $s_0$ the coefficient $\overline{-a+b-c}=\overline{w-2w''}$. So the coefficient of $\Psi_{D^y}[v]$ in the coordinate $s$ is
\begin{equation}\label{eq:Psis}
 \Psi_s=\tfrac12w-\tfrac12\overline w+\overline{w''},\qquad
 \partial_{\bar s}\Psi_s=\overline{w'''-\tfrac12w'}=\tfrac12\,\overline{(Q+w''')} ,
\end{equation}
because $Q=w'''-w'$.

On a triangle $A$ with face disk $D$ we use $\Psi_A=\Psi_D[v_A]$. On the strip of an oriented edge $ij$ we use the field $\Psi_L$ with coefficient \eqref{eq:Psis} for $w=w_A$, where $A$ is on the left of $ij$. On the left seam the disk $D^{\alpha_+}$ is the face disk of $A$, so $\Psi_L=\Psi_A$ there. On the right seam the disk $D^{\alpha_-}$ is the face disk of $A'$. By \eqref{eq:Psis}, adding a constant $\kappa$ to $w$ adds $i\Im\kappa$ to $\Psi_s$. By \eqref{eq:jump}, on the right seam
\begin{equation}\label{eq:Psijump}
 \Psi_L-\Psi_{A'}=-i\,\Im x_{ij}\quad\text{in the coordinate }s .
\end{equation}

\emph{Boundary terms.} Integrate the one-forms $q\Psi$ over the boundaries of the tiles of $S$, with arcs of radius $\eps$ cut off at the vertices. In the triangles $\Psi_A$ is bounded near a vertex, by \eqref{eq:Psiz} in a half-plane coordinate in which the vertex is finite. In a strip the coefficient in the coordinate $Z$ is $Z\Psi_s$, which tends to $0$ at $Z=0$ because $w$ and $w''$ are bounded; the other end is similar. So the arcs contribute $O(\eps)$. By \eqref{eq:Psijump} and \eqref{eq:trace} the sum of the boundary integrals is
\[
 \sum_{e}(-i\,\Im x_e)(-2\la_e)=2i\sum_e\la_e\,\Im x_e .
\]
Dividing by $2i$ and taking the real part we get $H(u,u)$, by \eqref{eq:Huu}.

\emph{Interior terms.} By Stokes' theorem the same quantity is the real part of $\frac1{2i}\sum\int d(q\Psi)$. On a triangle $d(q_z\Psi dz)=q_z\,\dbar\Psi\,d\bar z\wedge dz=2i\,\eta^2|q_z|^2d\xi\,d\eta$. On a strip we get in the same way the integral over $L_e$ of
\[
 \tfrac12\Re\bigl(Q\,\overline{(Q+w''')}\bigr)dx\,dy .
\]
Here $Q\overline{w'''}=|w'''|^2-w'\,\overline{w'''}$. The derivatives of holomorphic functions are derivatives in $x$. By \eqref{eq:Q} we may integrate by parts on each line $y=\mathrm{const}$ and obtain $-\int_\R w'\,\overline{w'''}\,dx=\int_\R|w''|^2dx$. This gives \eqref{eq:qblock}. The integrals converge by \eqref{eq:Q} and since $\Psi$ and $q$ are bounded in the triangles.

If $H(u,u)=0$, then $q$ vanishes on each face, so $q=0$.
\end{proof}

\section{The vertex block on the universal cover}\label{sec:vertex}

We put $K=-H$ on $\bigoplus_pT_pS$, that is,
\begin{equation}\label{eq:K}
 K(b,a)=-\frac1{2i}\,\Om\bigl(\overline{\la(0,b)},\la(0,a)\bigr).
\end{equation}
The lift of a motion of $V$ is given by a $\Ga$-invariant list $(a_p)_{p\in X}$, where $a_p$ is the velocity in the coordinate $1/z_p$. For distinct $p,q\in X$ let $\kappa_{pq}$ be the derivative at $q$ of $z_p$ with respect to $1/z_q$. If $q$ has velocity $a_q$, its velocity in the chart $z_p$ is $\kappa_{pq}a_q$. We use this only when $z_p(q)\neq\infty$.

\subsection{The row formula}
Let $U$ be cofinite. For finitely supported lists $a,b$ on $X$ we define $K(U)(b,a)$ by \eqref{eq:K}, where only the entries of $a,b$ in $U$ are used and $\Om$ is replaced by the sum of $\omega_A$ over the triangles $A$ of $\cT(U)$. In the frames of \eqref{eq:lambdaa} only finitely many terms are nonzero. We regard $K(U)$ as a matrix indexed by $X$, with $K(U)(b,a)=\sum\bar b_pK(U)_{pr}a_r$. It is Hermitian. The rows and columns outside $U$ are zero.

The next lemma extends \cite[Proposition 4.5]{LX}.

\begin{lemma}\label{lem:row}
Let $U$ be cofinite and $p\in U$. Let $z_1,\dots,z_m$ be the corners of $D_p(U)$ in counterclockwise order, $z_j=z_p(q_j)$, and let $\varphi_j=\arg(z_{j+1}-z_j)$. Then
\begin{equation}\label{eq:row}
 (K(U)a)_p=2\area(D_p(U))\,a_p-\frac1{2i}\sum_{j}\bigl(e^{-2i\varphi_{j-1}}-e^{-2i\varphi_j}\bigr)\,\kappa_{pq_j}a_{q_j}.
\end{equation}
In particular $K(U)$ does not depend on the choice of the diagonals.
\end{lemma}
\begin{proof}
Let $z_j$ first run over all neighbours of $p$ in $\cT(U)$. As in \eqref{eq:endpoints}, with $\la(0,b)$ given by \eqref{eq:lambdaa},
\[
 (K(U)a)_p=\frac1{2i}\sum_j\bar z_j\,x_{pj}(a).
\]
Let $\dot z_j$ be the velocity of the neighbour in the chart $z_p$. The M\"obius field $-a_pz^2\partial_z$ has the velocity $a_p$ at $\infty$ in the coordinate $1/z$. We subtract it to keep $p$ at $\infty$. The velocities become $\dot z_j+a_pz_j^2$, and \eqref{eq:sj} gives
\[
 x_{pj}=a_p(z_{j+1}-z_{j-1})+s_j-s_{j-1},\qquad s_j=\frac{\dot z_{j+1}-\dot z_j}{z_{j+1}-z_j}.
\]
We have $\sum_j\bar z_j(z_{j+1}-z_{j-1})=2i\sum_j\Im(\bar z_jz_{j+1})=4i\area(D_p(U))$. Also
\[
 \sum_j\bar z_j(s_j-s_{j-1})=-\sum_j\overline{(z_{j+1}-z_j)}\,s_j=-\sum_je^{-2i\varphi_j}(\dot z_{j+1}-\dot z_j)
 =-\sum_j\bigl(e^{-2i\varphi_{j-1}}-e^{-2i\varphi_j}\bigr)\dot z_j .
\]
A neighbour in the interior of a side has $\varphi_{j-1}=\varphi_j$ and does not contribute. This proves \eqref{eq:row}. The right hand side depends only on $D_p(U)$.
\end{proof}

For a corner $z_j$ the bracket in \eqref{eq:row} has modulus $2\sin\theta_{pq_j}$. For $U=X$ the row \eqref{eq:row} is finite, and for a $\Ga$-invariant list $a$ the list $K(X)a$ is the lift of the list $Ka$. So for every set $R\subset X$ of representatives of $V$,
\begin{equation}\label{eq:lift}
 K(a,a)=\sum_{i\in R}\sum_{j\in X}\bar a_i\,K(X)_{ij}\,a_j .
\end{equation}

\subsection{Deletion of a point}\label{sec:delete}
The idea to delete lifted points one at a time is due to Li and Xiang. They compare the polygons $D_q$ before and after the deletion \cite[Proposition 5.3]{LX}. We use the decompositions $\cT(U)$ instead. Geometrically, the hull changes by a convex ideal polyhedron with vertices $p$ and its neighbours, and the sign below is the sign of the second variation of volume in Rivin's theory \cite{Rivin}.

\begin{proposition}\label{prop:delete}
Let $U$ be cofinite, $p\in U$ and $U'=U\sm\{p\}$. Let $P=D_p(U)$ have the corners $z_j=z_p(q_j)$. There is a triangulation $\mathcal N$ of the polygon $P$ with vertices $z_1,\dots,z_m$, depending only on $P$, such that for all finitely supported lists $a$
\begin{equation}\label{eq:delete}
 K(U)(a,a)-K(U')(a,a)=\sum_{\Delta\in\mathcal N}4\sin\theta_1\sin\theta_2\sin\theta_3\,|\beta_\Delta|^2 .
\end{equation}
Here $\theta_1,\theta_2,\theta_3$ are the angles of $\Delta$, and $\beta_\Delta$ is the coefficient of $\bar z$ of the real affine function
$z\mapsto\alpha_\Delta z+\beta_\Delta\bar z+\gamma_\Delta$ with the value $v_j=\kappa_{pq_j}a_{q_j}+a_pz_j^2$ at each corner $z_j$ of $\Delta$.
\end{proposition}
\begin{proof}
\emph{The faces of $U'$.} Let $D$ be a face disk of $U'$.

If $p\notin\overline D$, then $D$ is a face disk of $U$ with the same vertices.

If $p\in\bd D$, then $D$ is $U$-empty, and it is a face disk of $U$ with one more vertex $p$. Conversely, let $D$ be a face disk of $U$ with the vertex $p$, and let $q,q'$ be the neighbours of $p$ in the polygon $F_D$. We choose $\cT(U)$ such that $F_D$ is cut into the triangle $pqq'$ and a triangulation of the polygon with the other vertices. If this polygon has at least three vertices, it is a face of $U'$, and we use the same triangulation in $\cT(U')$. By Lemma~\ref{lem:row} these choices do not change $K(U)$ and $K(U')$.

Let $p\in D$. Then $z_p(D)$ is the complement of a closed Euclidean disk $C$. The inverse branch on $D$ agrees with $f_p$ near $\infty$. Every open half-plane $W$ in $\C\sm C$ is therefore admissible, and $f_p(W)\subset D\sm\{p\}$ contains no point of $U$. By \eqref{eq:halfplane}, $W\cap P=\emptyset$. Hence $P\subset C$. Let $r\in U'$ be a vertex of the face, so $z_p(r)\in\bd C$. The open half-plane $W$ outside the tangent of $C$ at $z_p(r)$ is admissible, and $f_p(W)$ is $U$-empty. By Lemmas~\ref{lem:finite} and \ref{lem:closure}, $f_p$ extends across $\bd W$, so $r$ is visible from $p$ and $z_p(r)\in P\cap\bd C$. Since $P\subset C$, it is a corner of $P$.

Conversely, let $C$ be a closed Euclidean disk that contains $P$ and has at least three corners of $P$ on its boundary. The complement of $C$ is the union of $\{\infty\}$ and of open half-planes that miss $P$. By \eqref{eq:halfplane} it lies in $O_p$, and $D=f_p(\CP\sm C)$ is a round disk with $D\cap U=\{p\}$. So $D$ is $U'$-empty. The corners of $P$ on $\bd C$ are visible from $p$, since $B_p\subset\operatorname{int}P$, and so they lie on $\bd D$. Thus $D$ is a face disk of $U'$.

\emph{The triangulation $\mathcal N$.} Consider the points $(z_j,|z_j|^2)\in\C\times\R$. The upper faces of their convex hull project to a tiling of $P$ by polygons with vertices $z_j$. A polygon with these vertices is a tile if and only if its vertices are the corners of $P$ on $\bd C$, for a closed disk $C\supset P$ with at least three corners on its boundary: an upper support plane is an inequality $|z|^2\le\Re(\bar\mu z)+\nu$, valid at all corners, with equality on the face. We cut the tiles into triangles and obtain $\mathcal N$. We use the same diagonals in the corresponding faces of $U'$. Let $\Delta\in\mathcal N$ have the vertices $z_i,z_j,z_k$ in counterclockwise order. The corresponding triangle of $\cT(U')$ lies in the disk $\CP\sm C$ in the chart $z_p$. Its positive order is $i,k,j$, since the exterior of $C$ is on the left when $\bd C$ is run through clockwise.

\emph{The difference.} Let $\mathcal S$ be the set of triangles of $\cT(U)$ with vertex $p$. They have the vertices $\infty,z_j,z_{j-1}$, positively ordered. All other triangles of $\cT(U)$ also belong to $\cT(U')$, and the remaining triangles of $\cT(U')$ are those of $\mathcal N$ with the reversed order. All these triangles are lifted by the same branch $f_p$. Hence
\[
 K(U)(a,a)-K(U')(a,a)=-\frac1{2i}\Bigl(\sum_{A\in\mathcal S}+\sum_{\Delta\in\mathcal N}\Bigr)\omega(\bar\la,\la),
\]
where the triangles $\Delta$ now have the counterclockwise order. The triangles of $\mathcal S$ and $\mathcal N$ form a closed oriented triangulated sphere. By the first part of Lemma~\ref{lem:kerB}, which holds for any closed oriented triangulated surface, the sum does not change when a list $\tau_i+\tau_j$ is added to $\la$. By M\"obius invariance we may add the M\"obius field $a_pz^2\partial_z$ to the velocities. Then $p=\infty$ is fixed and $z_j$ has the velocity $v_j$. We take the frames at $z_j$ constant in $z$ and the frame at $\infty$ constant in $1/z$. Then $\la_{pj}=0$ for all $j$, since $\infty$ has velocity zero and in the coordinate $\zeta=1/z$ the frame at $\zeta_j$ is $-\phi z_j(t)^{-2}$ with constant $\phi$; so $\zeta_j^2/(\phi_p\phi_j)$ is constant. If $z_j=0$ we translate $z$ first. In a triangle of $\mathcal S$ only one edge has $\la\ne0$, so $\omega_A(\bar\la,\la)=0$.

In a triangle $\Delta=(i,j,k)$ of $\mathcal N$ we have, with $\alpha=\alpha_\Delta$, $\beta=\beta_\Delta$,
\[
 \la_{ij}=\frac{v_j-v_i}{z_j-z_i}=\alpha+\beta\,e^{-2i\psi_{ij}},\qquad\psi_{ij}=\arg(z_j-z_i).
\]
By \eqref{eq:omegaA},
\[
 -\frac1{2i}\,\omega_\Delta(\bar\la,\la)=\Im\bigl(\bar\la_{ij}\la_{jk}+\bar\la_{jk}\la_{ki}+\bar\la_{ki}\la_{ij}\bigr).
\]
The terms with $\alpha\bar\alpha$ are real. With $\Theta=e^{-2i\psi_{ij}}+e^{-2i\psi_{jk}}+e^{-2i\psi_{ki}}$ the mixed terms are $\Im(\bar\alpha\beta\Theta)+\Im(\alpha\bar\beta\overline\Theta)=0$. If $\theta_j$ is the angle of $\Delta$ at $z_j$, then $\psi_{jk}=\psi_{ij}+\pi-\theta_j$. So the terms with $|\beta|^2$ give
\[
 |\beta|^2\bigl(\sin2\theta_i+\sin2\theta_j+\sin2\theta_k\bigr)=4|\beta|^2\sin\theta_i\sin\theta_j\sin\theta_k ,
\]
since $\theta_i+\theta_j+\theta_k=\pi$. For this triangle formula compare \cite{DE} and \cite[Section 5.5]{LX}. Summing over $\mathcal N$ we obtain \eqref{eq:delete}. The tiles depend only on $P$, and we fix once and for all a rule for cutting them into triangles.
\end{proof}

Each $\beta_\Delta$ is a complex linear function of the four numbers $a_p,a_{q_i},a_{q_j},a_{q_k}$. So $M=K(U)-K(U')$ is a finite sum of matrices $(\overline{c_i}\,c_j)$, where at most four of the numbers $c_i$ are nonzero. Since $(\sum|c_i|)^2\le4\sum|c_i|^2$ for such a vector, we get for every finite $I\subset X$
\begin{equation}\label{eq:four}
 \sum_{i,j\in I}|M_{ij}|\le4\sum_{i\in I}M_{ii}.
\end{equation}
The constant $4$ does not depend on the degrees of the vertices.

\section{Arbitrary subsets and jumps}\label{sec:jumps}

Inequalities between Hermitian matrices indexed by $X$ mean inequalities for all finite principal submatrices. Subsets of $X$ are identified with points of $\{0,1\}^X$, which is compact for the product topology. Convergence $U_k\to U$ means that each point of $X$ is eventually in all or in none of the sets $U_k,U$ simultaneously. For subsets that are not cofinite, the sets $D_p(U)$ need not be polygons with $B_p$ in the interior, and the complement may contain disks that are not relatively compact. We therefore give a direct definition of the matrices.

\subsection{Definition and continuity}
Let $U\subset X$. For $p\in U$ put $K(U)_{pp}=2\area D_p(U)$. Let $q\in U$ be visible from $p$, and let $\zeta=z_p(q)$ and $C=D_p(U\sm\{q\})$. If $\zeta\notin C$, then $\zeta$ is a corner of $D_p(U)=\conv(C\cup\{\zeta\})$. The two sides at $\zeta$ lie on the support lines of $C$ through $\zeta$. Let $\varphi_-$ be the direction of the side arriving at $\zeta$ and $\varphi_+$ the direction of the side leaving $\zeta$, for the counterclockwise orientation, and put
\begin{equation}\label{eq:entry}
 K(U)_{pq}=-\frac1{2i}\bigl(e^{-2i\varphi_-}-e^{-2i\varphi_+}\bigr)\kappa_{pq}.
\end{equation}
If $\zeta\in C$, or if $q$ is not visible from $p$, or if $p\notin U$ or $q\notin U$, we put $K(U)_{pq}=0$ for $p\neq q$, and $K(U)_{pp}=0$ if $p\notin U$. For cofinite $U$ this agrees with \eqref{eq:row}. Clearly $K(\emptyset)=0$.

The next lemma corresponds to \cite[Lemma 6.2]{LX}, where the entries are defined by a limit.

\begin{lemma}\label{lem:cont}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each $p$ the map $U\mapsto D_p(U)$ is continuous for the Hausdorff distance, and each entry $K(U)_{pq}$ is a continuous function on $\{0,1\}^X$.
\item $K(U)$ is Hermitian for every $U$. If $p\in U$, then $K(U)-K(U\sm\{p\})\ge0$, and \eqref{eq:four} holds for this matrix. If $U'\subset U$, then $K(U')\le K(U)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\eps>0$. All but finitely many visible images $z_p(q)$ lie in the $\eps$-neighbourhood of $B_p$. So if $U_k\to U$, the sets of which we take the convex hull in \eqref{eq:DpU} have Hausdorff distance at most $\eps$ for large $k$. Taking convex hulls does not increase the Hausdorff distance. The area is continuous on compact convex sets, so the diagonal entries are continuous.

Let $q$ be visible from $p$, with $p,q\in U$ and $p,q\in U_k$. The sets $C_k=D_p(U_k\sm\{q\})$ converge to $C=D_p(U\sm\{q\})$. If $\zeta\notin C$, the support lines through $\zeta$ depend continuously on the compact convex set. Let $\zeta\in C$. The extreme points of $C$ lie in $B_p$ or are images of visible points other than $q$. Since $\zeta\notin B_p$ and visible points have different images, $\zeta$ is not an extreme point of $C$. So there is a segment $[y_1,y_2]\subset C$ with $\zeta$ in its interior. If $\zeta\notin C_k$, points of $C_k$ close to $y_1,y_2$ show that the angle at $\zeta$ subtended by $C_k$ tends to $\pi$. Then $e^{-2i\varphi_-}-e^{-2i\varphi_+}\to0$. Therefore the entries are continuous.

(b) If $U$ is cofinite, all statements hold by Section~\ref{sec:delete}; for $U'\subset U$ both cofinite, delete the points of $U\sm U'$ one after the other. For general $U$ let $G_k$ be finite sets increasing to $X$, and put $U_k=U\cup(X\sm G_k)$. These are cofinite sets, $U_k\to U$, and $U_k\sm\{p\}\to U\sm\{p\}$. The statements concern finitely many entries at a time and pass to the limit. For $U'\subset U$ use $U'\cup(X\sm G_k)\subset U_k$.
\end{proof}

\subsection{Decomposition into jumps}
Let $t=(t_p)_{p\in X}$ be a family of distinct numbers in $(0,1)$, the deletion times. For $p\in X$ put
\[
 U^p=\{q\in X:t_q>t_p\},\qquad M^p=K(U^p\cup\{p\})-K(U^p).
\]
By Lemma~\ref{lem:cont}, $M^p\ge0$. We must show that the jumps add up to $K(X)$. This is not automatic, since between two deletion times there may be infinitely many others. The lemma is \cite[Lemma 6.3]{LX} in our setting. The proof of the diagonal case follows theirs, with a compactness argument in place of the monotonicity in the time.

\begin{lemma}\label{lem:jumps}
For every family of distinct times and all $i,j\in X$,
\[
 K(X)_{ij}=\sum_{p\in X}M^p_{ij},\qquad \sum_{p\in X}|M^p_{ij}|\le\tfrac12\bigl(K(X)_{ii}+K(X)_{jj}\bigr).
\]
\end{lemma}
\begin{proof}
\emph{Diagonal entries.} Fix $i$. Let $\mathcal Z$ be the countable set of the images $z_i(q)$ of the points visible from $i$, and let $N$ be the union of $\bd B_i$, $\mathcal Z$, the lines through two points of $\mathcal Z$, and the support lines of $B_i$ through points of $\mathcal Z$. A point of $\mathcal Z$ is not in the convex set $B_i$, so there are at most two support lines through it. Hence $N$ has area zero.

We claim that $\bd D_i(U)\subset N$ for all $U\subset X$. Let $x\in\bd D_i(U)$ and let $\ell$ be a support line at $x$. The set $\ell\cap D_i(U)$ is a point or a segment, whose endpoints are extreme points of $D_i(U)$ and lie in $B_i\cup\mathcal Z$. If both endpoints are in $B_i$, then $x\in B_i\cap\bd D_i(U)\subset\bd B_i$. If one is in $B_i$ and the other in $\mathcal Z$, then $\ell$ is a support line of $B_i$ through a point of $\mathcal Z$. If both are in $\mathcal Z$, then $x\in\mathcal Z$ or $\ell$ is a line through two points of $\mathcal Z$.

Let $x\in\C\sm N$. If $U_k\to U$, then $D_i(U_k)\to D_i(U)$ and $x\notin\bd D_i(U)$. Hence $x\in D_i(U_k)$ if and only if $x\in D_i(U)$, for large $k$. So the function
\[
 b_x(U)=1\text{ if }i\in U\text{ and }x\in D_i(U),\qquad b_x(U)=0\text{ otherwise},
\]
is continuous on the compact space $\{0,1\}^X$ with values in $\{0,1\}$. It is therefore a function of $U\cap G$ for some finite set $G=G_x\subset X$. If $p\notin G$, then $b_x(U^p\cup\{p\})=b_x(U^p)$. Let $p_1,\dots,p_k$ be the points of $G$ in the order of increasing times. The sets $U^{p_\nu}$ and $U^{p_{\nu+1}}\cup\{p_{\nu+1}\}$ have the same intersection with $G$. Hence the following sum telescopes:
\[
 \sum_{p\in X}\bigl(b_x(U^p\cup\{p\})-b_x(U^p)\bigr)=b_x(X)-b_x(\emptyset)=b_x(X).
\]
All terms are nonnegative by \eqref{eq:mono}. Integrate over $x$ and multiply by $2$. By Tonelli's theorem we get $\sum_pM^p_{ii}=K(X)_{ii}$.

\emph{Other entries.} We have $2|M^p_{ij}|\le M^p_{ii}+M^p_{jj}$ since $M^p\ge0$. This gives the estimate. If $G$ is finite with elements $p_1,\dots,p_k$ in the order of increasing times, then $U^{p_\nu}\supset U^{p_{\nu+1}}\cup\{p_{\nu+1}\}$, and by monotonicity $\sum_{p\in G}M^p\le K(X)$. Therefore $K(X)-\sum_{p\in X}M^p\ge0$. A nonnegative Hermitian matrix with zero diagonal is zero.
\end{proof}

\section{Mass transport and definiteness of the vertex block}\label{sec:mtp}

\begin{theorem}\label{thm:K}
The form $K$ is positive definite on $\bigoplus_{p\in V}T_pS$.
\end{theorem}

The use of random deletion times and mass transport is due to Li and Xiang \cite[Section 6]{LX}.

\subsection{Nonnegativity}
Let the $t_p$, $p\in X$, be independent random variables with uniform distribution in $(0,1)$. They are almost surely distinct. By Lemma~\ref{lem:cont} the entries $M^p_{ij}$ are measurable functions of the times. The group $\Ga$ acts on $X$ and permutes the times, and this preserves their law. The charts $z_p$ are equivariant, so
\begin{equation}\label{eq:inv}
 \text{the family }(M^{\ga p}_{\ga i,\ga j})_{i,j,p}\text{ has the same law as }(M^p_{ij})_{i,j,p},\qquad\ga\in\Ga .
\end{equation}

Let $R\subset X$ be a set of representatives of the $\Ga$-orbits. It has $n$ elements. Let $b\colon X\times X\to[0,\infty]$ satisfy $b(\ga i,\ga p)=b(i,p)$ for $\ga\in\Ga$. Then
\begin{equation}\label{eq:mtp}
 \sum_{i\in R}\sum_{p\in X}b(i,p)=\sum_{p\in R}\sum_{i\in X}b(i,p).
\end{equation}
Indeed, since $\Ga$ acts freely on $X$, each $p\in X$ is $\ga r$ for exactly one pair $(\ga,r)\in\Ga\times R$. So the left side is the sum of $b(i,\ga r)=b(\ga^{-1}i,r)$ over $i,r\in R$ and $\ga\in\Ga$, and $\ga^{-1}i$ runs once through $X$. Only the freeness of the action is used. The identity also holds for complex valued $b$ if the sums converge absolutely.

By \eqref{eq:inv} the functions $\hE\,M^p_{ii}$ and $\hE\sum_j|M^p_{ij}|$ of $(i,p)$ are invariant. Using \eqref{eq:mtp}, then \eqref{eq:four} for finite sets $I$ increasing to $X$ and monotone convergence, then \eqref{eq:mtp} again and Lemma~\ref{lem:jumps}, we get
\begin{equation}\label{eq:sum}
\begin{aligned}
 \sum_{i\in R}\sum_{p,j\in X}\hE|M^p_{ij}|&=\sum_{p\in R}\sum_{i,j\in X}\hE|M^p_{ij}|\le4\sum_{p\in R}\sum_{i\in X}\hE M^p_{ii}\\
 &=4\sum_{i\in R}\sum_{p\in X}\hE M^p_{ii}=4\sum_{i\in R}K(X)_{ii}<\infty .
\end{aligned}
\end{equation}

Let $a$ be a motion of $V$, lifted to a $\Ga$-invariant list $(a_i)_{i\in X}$. This list takes finitely many values, so it is bounded. By \eqref{eq:lift} and Lemma~\ref{lem:jumps},
\[
 K(a,a)=\sum_{i\in R}\sum_{j\in X}\sum_{p\in X}\bar a_i\,M^p_{ij}\,a_j
\]
for almost all times. We take expectations. By \eqref{eq:sum} all sums and expectations may be interchanged. The function $b(i,p)=\hE\sum_j\bar a_iM^p_{ij}a_j$ is invariant and absolutely summable, and \eqref{eq:mtp} gives
\begin{equation}\label{eq:Kaa}
 K(a,a)=\sum_{p\in R}\hE\Bigl[\sum_{i,j\in X}\bar a_i\,M^p_{ij}\,a_j\Bigr].
\end{equation}
By \eqref{eq:sum}, for each $p\in R$ the series in the bracket converges absolutely almost surely. It is the limit of the sums over $I\times I$ for finite sets $I$ increasing to $X$. These sums are nonnegative because $M^p\ge0$. So $K(a,a)\ge0$, and each bracket is almost surely nonnegative.

\subsection{Strict definiteness}\label{sec:strict}
The argument extends the end of \cite[Section 6.3]{LX}.

Suppose that $K(a,a)=0$. Then the bracket in \eqref{eq:Kaa} vanishes almost surely for each $p\in R$. The set $R$ was arbitrary, so this holds for all $p\in X$.

For a finite set $G\subset X\sm\{p\}$ let $N_G(p)\subset X\sm G$ be the finite set of points whose images are the corners of the polygon $D_p(X\sm G)$. Put $N(p)=N_\emptyset(p)$, the set of neighbours of $p$ along the edges of $X$. A corner of a polygon is visible, so different points of $N_G(p)$ have different images in $\C$ under $z_p$.

\begin{lemma}\label{lem:W}
For every $p\in X$ and every finite $G\subset X\sm\{p\}$ there is a M\"obius field $W_{p,G}$, written in the coordinate $z_p$, which has the velocities given by $a$ at $p$ and at all points of $N_G(p)$.
\end{lemma}
\begin{proof}
Let $U\subset X\sm G$ with $p\in U$ and $N_G(p)\subset U$. Then
\[
 D_p(X\sm G)=\conv\{z_p(r):r\in N_G(p)\}\subset D_p(U)\subset D_p(X\sm G),
\]
so $D_p(U)=D_p(X\sm G)$. If $U$ is cofinite, the right side of \eqref{eq:delete} is the same for $U$ and for $X\sm G$. Hence
\begin{equation}\label{eq:same}
 K(U)-K(U\sm\{p\})=K(X\sm G)-K(X\sm(G\cup\{p\})).
\end{equation}
For general $U$ with these properties, \eqref{eq:same} follows from Lemma~\ref{lem:cont}, applied to the cofinite sets $U\cup(X\sm(G\cup G_k))$, where the $G_k$ are finite sets increasing to $X$.

Consider the event that $t_q<t_p$ for all $q\in G$ and $t_p<t_r$ for all $r\in N_G(p)$. The points in $G$, $\{p\}$ and $N_G(p)$ are distinct and finite in number, so the event has positive probability. On this event \eqref{eq:same} holds for $U=U^p\cup\{p\}$, so $M^p$ is the matrix on the right of \eqref{eq:same}. This is a fixed matrix with finitely many nonzero entries. On the event the bracket in \eqref{eq:Kaa} is therefore a constant, equal to the right side of \eqref{eq:delete} for $X\sm G$. The event has positive probability and the bracket is zero almost surely, so this constant is zero. Hence all $\beta_\Delta$ in \eqref{eq:delete} for $X\sm G$ vanish. The affine functions on the triangles of $\mathcal N$ are then complex affine. Two triangles with a common side have functions that agree at two distinct points, so they are equal. We get one function $\alpha z+\gamma$ with $\alpha z_j+\gamma=\dot z_j+a_pz_j^2$ at all corners, where $\dot z_j$ is the velocity given by $a$. The field $W_{p,G}=(\alpha z+\gamma-a_pz^2)\partial_z$ has the velocity $\dot z_j$ at $z_j$, and the velocity $a_p$ at $\infty$ in the coordinate $1/z_p$.
\end{proof}

Put $W_p=W_{p,\emptyset}$. We consider $W_p$ as a M\"obius field in the fixed developing coordinate $\dev$.

\begin{lemma}\label{lem:three}
If $pq$ is an edge of $X$, then $W_p=W_q$.
\end{lemma}
\begin{proof}
Let $F$ be a face with the side $pq$, and let $r\ne p$ be the other neighbour of $q$ in the polygon $F$. We claim that $W_p$ has at $r$ the velocity given by $a$. If $F$ is a triangle, then $r\in N(p)$ and the claim holds.

Let $F$ have at least four vertices. By Lemma~\ref{lem:polygon}(b), $F$ corresponds to a side of $D_p(X)$, on a line $\ell$. The points of $X$ on $\ell\cap D_p(X)$ are the vertices of $F$ other than $p$, in the cyclic order of $F$. One endpoint is $q$. Let $q'$ be the other endpoint. The next point after $q$ is $r$, and $r\neq q'$. Let $G=\{q\}$. We have $D_p(X\sm G)\subset D_p(X)$ by \eqref{eq:mono}, so $D_p(X\sm G)$ lies on one side of $\ell$, and $B_p\cap\ell=\emptyset$ by Lemma~\ref{lem:polygon}(a). So $\ell\cap D_p(X\sm G)$ is the convex hull of the images of the points of $X\sm\{q\}$ on $\ell\cap D_p(X)$, which is the segment from $z_p(r)$ to $z_p(q')$. Thus $r\in N_G(p)$. A corner of $D_p(X)$ other than $z_p(q)$ is the image of a visible point of $X\sm G$, so it is also a corner of the smaller polygon $D_p(X\sm G)$, so $N(p)\sm\{q\}\subset N_G(p)$. This set has at least two elements by Lemma~\ref{lem:polygon}(c). Hence $W_p$ and $W_{p,G}$ agree at $p$ and at two more points, whose images under $z_p$ are distinct. Hence $W_p=W_{p,G}$, which has the right velocity at $r$. This proves the claim.

The field $W_q$ has the right velocities at $q$, at $p\in N(q)$, and at $r\in N(q)$, since $qr$ is an edge of $X$. So $W_p$ and $W_q$ agree at the images of $p,q,r$. These are distinct, because the closure of the disk of $F$ is embedded by $\dev$. Hence $W_p=W_q$.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:K}]
The edges of $X$ form a connected graph (Section~\ref{sec:tri}). So all $W_p$ are equal to one M\"obius field $W$. The list $a$ and the charts are equivariant, so $W_{\ga p}=\hol(\ga)_*W_p$. Hence $\hol(\ga)_*W=W$ for all $\ga\in\Ga$. The pull-back of $W$ by $\dev$ is a $\Ga$-invariant holomorphic vector field on $\tS$. It descends to a holomorphic vector field on $S$, which is zero since $g\ge2$. Thus $W=0$, and $a=0$.
\end{proof}

\section{Proof of the local theorem}\label{l:sec:last}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:q} the form $H$ is positive definite on $H^0(S,K_c^2)$, which has dimension $3g-3$. By Theorem~\ref{thm:K} it is negative definite on $\bigoplus_pT_pS$, which has dimension $n$. The sum of these dimensions is $\dim\cU$. Hence the signature is $(3g-3,n)$ and $H$ is nondegenerate. If all $\dot\theta_e(u)=\Im x_e(u)$ vanish, then $u$ is in the kernel of $H$ by Corollary~\ref{cor:ker}. So $u=0$.
\end{proof}

\begin{corollary}\label{cor:length}
Let $u\in\cU$ and suppose that the shears of all edges of $T$ are fixed to first order, or that the lengths $\dot l_e(u)$ vanish for some choice of the variation of the horospheres. Then $u=0$.
\end{corollary}
\begin{proof}
If $\dot l_e(u)=2\Re\la_e(u)=0$ for all $e$, then $\Re x(u)=B\,\Re\la(u)=0$, so the shears are fixed. Now use the second part of Corollary~\ref{cor:ker} and Theorem~\ref{thm:main}(i).
\end{proof}

We now consider deformations in which faces may break. The first lemma is about sequences, and it is used again in the global parts. Let $(\si,V)$ be as before and let $T$ range over the finitely many triangulations of $S$ that refine the decomposition given by $V$ by diagonals. Let $\si_k\to\si$, and let $V_k$ be sets of $n$ points with $V_k\to V$. For large $k$ each point of $V$ is close to exactly one point of $V_k$, so the vertices of $T$ and of its lift can be moved to $V_k$ and to its preimage $X_k$ by a small isotopy that commutes with $\Ga$. We regard $T$ in this way as a triangulation with vertex set $V_k$.

\begin{lemma}\label{l:lem:persist}
Let $\si_k\to\si$ and $V_k\to V$, where $V$ is Delaunay for $\si$ and $|V_k|=|V|$. For all large $k$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set $V_k$ is Delaunay for $\si_k$.
\item There is a triangulation $T_k$ which refines the decomposition of $(\si,V)$ by diagonals and which, with the vertices moved to $V_k$, refines the decomposition of $(\si_k,V_k)$ by diagonals.
\item Let $\theta_e(k)$ be the angles of $T_k$ for $(\si_k,V_k)$ and $\theta_e$ those for $(\si,V)$, with the value $0$ on diagonals in both cases. Then $\theta_e(k)\ge0$, and $\max_e|\theta_e(k)-\theta_e|\to0$. The edges of the decomposition of $(\si,V)$ are edges of the decomposition of $(\si_k,V_k)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $X_k$ be the preimage of $V_k$. The action of $\Ga$ on $\tS$ is properly discontinuous. So only finitely many points of $X_k$ are near a given compact set, uniformly in $k$, and they converge to points of $X$.

(a) Suppose that, after passing to a subsequence, there are round disks $D_k$ for $\si_k$ that contain no point of $X_k$ and are not relatively compact. Let $C$ be the constant of Lemma~\ref{l:lem:branch}(c). The claim in the proof of Lemma~\ref{lem:finite} uses only \eqref{eq:Dx} and that the disk is not relatively compact. Applied to $\si_k$ it gives $x_k\in D_k$ with $\rho_{D_k}(x_k)\le2C\rho_k(x_k)$. After applying elements of $\Ga$ and passing to a subsequence we may assume that $x_k\to x\in\tS$. Let $D_\infty$ be the limit disk of Lemma~\ref{lem:limits}. If it contained a point $y\in X$, then points $y_k\in X_k$ with $y_k\to y$ would lie in $D_k$ for large $k$ by Lemma~\ref{lem:limits}(a). So $D_\infty$ is empty for $V$, hence relatively compact. By Lemma~\ref{lem:limits}(b), $D_k$ is relatively compact for large $k$, a contradiction.

(b) and (c) Let $F$ be a face of $X$ and $D$ its disk. The closed disk $\overline D$ is embedded, and $\overline D\cap X$ is the set of vertices of $F$. Choose a coordinate in which $\dev(D)$ is a bounded Euclidean disk. For large $k$ the points of $X_k$ near the vertices of $F$ have developed images under $\dev_k$ which are close to the circle $\bd\dev(D)$, and they are still the corners of a convex polygon. The Euclidean Delaunay decomposition of this finite set, cut into triangles by diagonals, is a triangulation of the polygon. The circumdisk of each of its triangles contains no corner of the polygon in its interior. It is close to $\dev(D)$, because the corners stay at a positive distance from each other. By Lemma~\ref{lem:closure} the inverse branch on $\dev(D)$ extends to a neighbourhood of the closed disk. By Lemma~\ref{l:lem:branch}(a) the circumdisk lifts, for large $k$, to a round disk for $\si_k$ close to $D$. The points of $X\sm\overline D$ have a positive distance from $\overline D$, so this round disk contains no point of $X_k$.

There are finitely many faces modulo $\Ga$. We make these choices equivariantly and get a triangulation $T_k$ of $S$ whose circumdisks are empty for $V_k$. It refines the decomposition of $V$ by diagonals. For each edge of $T_k$ the two circumdisks do not contain the opposite vertices. So its angle for $(\si_k,V_k)$, as in Definition~\ref{def:angle}, is not in $(-\pi,0)$ modulo $2\pi$. It is close to $\theta_e\in[0,\pi)$, so it is nonnegative. By (a) the set $V_k$ is Delaunay, and by the uniqueness in Lemma~\ref{lem:thurston}, applied to $V_k$, each circumdisk is a face disk of $V_k$ and each triangle lies in the corresponding face. Therefore $T_k$ refines the decomposition of $V_k$ by diagonals. At an edge of the decomposition of $(\si,V)$ the angle is close to $\theta_e>0$, so this edge is not a diagonal for $V_k$.
\end{proof}

Let $J_0\subset J$ be the set of edges of the decomposition of $S$ given by $V$, without the diagonals.

\begin{theorem}\label{thm:break}
Let $(\si_t,V_t)$, $t\in[0,\eps)$, be a path with $(\si_0,V_0)=(\si,V)$ which has a derivative at $t=0$. Suppose that the conformal structure of $\si_t$ is fixed to first order at $t=0$, and that the exterior dihedral angles at the edges in $J_0$ are fixed to first order. Then the derivative of $(\si_t,V_t)$ at $t=0$ is trivial.
\end{theorem}
For $e\in J_0$ and small $t$ the edge $e$ persists, and its angle is that of the triangulations $T_t$ given by Lemma~\ref{l:lem:persist}.
\begin{proof}
The path is continuous at $t=0$, so Lemma~\ref{l:lem:persist} applies to $(\si_{t_k},V_{t_k})$ for every sequence $t_k\to0$. For small $t$ it gives a triangulation $T_t$, one of finitely many, which refines the decompositions of $V$ and of $V_t$ by diagonals. The edges in $J_0$ are edges of the decomposition of $V_t$, their angles for $T_t$ are the dihedral angles, and all angles $\theta_e(t)$ of $T_t$ are nonnegative. Choose a sequence $t_k\to0$ such that $T_{t_k}=T'$ is constant, and let $u\in\cU$ be the derivative of the path. For a diagonal $d$ of $T'$ we have $\theta_d(t_k)\ge0=\theta_d(0)$, so $\dot\theta_d(u)\ge0$. For $e\in J_0$ we have $\dot\theta_e(u)=0$. By Lemma~\ref{lem:kerB}, applied to $T'$, the sum of $\dot\theta_e(u)=\Im x_e(u)$ over the edges of $T'$ at a vertex is zero. So $\dot\theta_d(u)=0$ for all diagonals $d$ of $T'$. Now apply Theorem~\ref{thm:main}(ii) to $T'$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:main}(ii) holds for every triangulation $T$ that refines the decomposition. An element $u\in\cU$ for which only the $\dot\theta_e$ with $e\in J_0$ vanish, and the $\dot\theta_d$ of the diagonals of a fixed triangulation have both signs, is not covered. Such $u\neq0$ exist in general. By (ii) and a count of dimensions, $u\mapsto\dot\theta(u)$ is an isomorphism from $\cU$ onto the space of functions on the edges of $T$ with sum zero at each vertex, and this space contains nonzero functions that vanish on $J_0$ if there are more than $n$ diagonals, for example if there is one vertex and one face. By Theorem~\ref{thm:break} they are not derivatives of paths of convex hulls whose angles at the edges in $J_0$ are fixed to first order.
\end{remark}

\section{Statement of the global theorem}\label{g:sec:statement}

\subsection{Admissible data}
As before, $S$ is a closed oriented surface of genus $g\ge2$, and $\Ga=\pi_1(S)$. We write $\operatorname{Teich}(S)$ for the Teichm\"uller space and $\mathcal C(S)$ for the space of complex projective structures on $S$, both up to isotopy. Two homeomorphisms of $S$ are homotopic if and only if they are isotopic. A homeomorphism isotopic to the identity has a unique lift to $\tS$ which commutes with $\Ga$, and we always use this lift.

A \emph{decomposition} of $S$ is a cell decomposition $\mathcal G$ whose vertex set is a finite nonempty set $V\subset S$ and whose faces are open disks with at least three sides, counted with multiplicity. Loops, multiple edges and faces glued to themselves are allowed. Let $\widetilde{\mathcal G}$ be the lift to $\tS$, and let $\mathcal G^*$, $\widetilde{\mathcal G}^*$ be the dual decompositions. Thus the vertices of $\mathcal G^*$ are the faces of $\mathcal G$. A \emph{dual path} is a closed edge path in $\mathcal G^*$. It is given by a cyclic sequence of faces, each of which is left through an edge of $\mathcal G$. It \emph{backtracks} if, at some place of the cyclic sequence, it crosses an edge and then immediately crosses the same edge back. A homotopically trivial dual path is one that lifts to a closed path in $\widetilde{\mathcal G}^*$. The \emph{star path} of a vertex $p$ of $\widetilde{\mathcal G}$ is the path that runs once around $p$ through the faces at $p$.

\begin{definition}\label{g:def:adm}
Let $\theta$ be a function on the edges of $\mathcal G$ with values in $(0,\pi)$. The pair $(\mathcal G,\theta)$ is \emph{admissible} if
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every $v\in V$ the sum of $\theta_e$ over the edges at $v$, with loops counted twice, is $2\pi$;
\item for every homotopically trivial dual path without backtracking whose lift is not a star path, the sum of $\theta$ over the edges crossed, with multiplicity, is greater than $2\pi$.
\end{enumerate}
Two pairs are identified if a homeomorphism of $S$ isotopic to the identity carries one to the other.
\end{definition}

The points of $V$ may move under this isotopy. This is the notion of \cite[Section 1.5]{SY18}, where it is formulated for the dual decomposition, and of \cite[Definition 1.4]{Sch}. In (ii) all closed paths are considered, not only simple ones. A path that runs $m\ge2$ times around a vertex has the sum $2\pi m$ by (i), so (ii) holds for it.

Let $V$ be Delaunay for $\si$, in the sense of Definition~\ref{def:delaunay}. The construction of Section~\ref{sec:decomp} gives a decomposition $\mathcal G(\si,V)$ and angles $\theta(\si,V)$: we collapse each strip to an edge. We call this pair the \emph{data} of $(\si,V)$. In Lemma~\ref{g:lem:nec} we show that it is admissible.

\subsection{Spaces}
Two pairs $(\si,V)$, $(\si',V')$ are identified if there is a projective isomorphism isotopic to the identity that carries $V$ to $V'$. A projective automorphism of $\si$ isotopic to the identity is the identity, because it is a conformal automorphism of a surface of genus $g\ge2$. Hence the pairs $(\si,V)$ with $|V|=n$ form a smooth manifold $\mathcal B_n$. It is a bundle over $\mathcal C(S)$ whose fibre is the space of $n$-point subsets of $S$, and
\[
 \dim\mathcal B_n=12g-12+2n .
\]
Let $\cM_n\subset\mathcal B_n$ be the set of pairs for which $V$ is Delaunay. It is open by Lemma~\ref{g:lem:open}. Let $\mathcal A_n$ be the set of admissible pairs $(\mathcal G,\theta)$ with $n$ vertices, and for $a=(\mathcal G,\theta)\in\mathcal A_n$ let
\[
 \mathcal P(\mathcal G,\theta)=\{(\si,V)\in\cM_n:\ (\si,V)\text{ has data }(\mathcal G,\theta)\}
\]
with the subspace topology.

Let $\mathcal F_n$ be the space of pairs $(h,V)$, where $h$ is a hyperbolic metric up to isotopy and $|V|=n$. We regard $h$ as a Fuchsian projective structure, so $\mathcal F_n\subset\mathcal B_n$. This is a connected manifold of dimension $6g-6+2n$: it is a bundle over $\operatorname{Teich}(S)$ whose fibre is the space of $n$-point subsets of a connected surface. By the theorem of Bobenko and Springborn, in the form of Proposition~\ref{g:prop:BS}, each $(h,V)$ is Delaunay, and the map $\beta\colon\mathcal F_n\to\mathcal A_n$ that sends $(h,V)$ to its data is a bijection. We give $\mathcal A_n$ the topology for which $\beta$ is a homeomorphism. It is described in terms of the angles in Lemma~\ref{g:lem:top}: faces may break along diagonals with small angles.

\subsection{The theorems}

\begin{theorem}\label{g:thm:main}
Let $S$ be a closed oriented surface of genus $g\ge2$, and let $(\mathcal G,\theta)$ be admissible. Then $\mathcal P(\mathcal G,\theta)$ is a smooth submanifold of $\cM_n$ of dimension $6g-6$, and the map
\[
 \mathcal P(\mathcal G,\theta)\to\operatorname{Teich}(S)
\]
which sends $(\si,V)$ to the conformal structure of $\si$ is a diffeomorphism.
\end{theorem}

\begin{theorem}\label{g:thm:all}
For every $n\ge1$ the map
\[
 \Phi\colon\cM_n\to\operatorname{Teich}(S)\times\mathcal A_n,\qquad
 \Phi(\si,V)=\bigl(\text{conformal structure of }\si,\ \text{data of }(\si,V)\bigr),
\]
is a homeomorphism. Equivalently, $(\si,V)\mapsto(c,\beta^{-1}(\mathcal G(\si,V),\theta(\si,V)))$ is a homeomorphism from $\cM_n$ onto $\operatorname{Teich}(S)\times\mathcal F_n$.
\end{theorem}

The second form says that a Delaunay pair is determined by two independent invariants: its conformal structure and the Fuchsian pair with the same combinatorics and the same angles. The points of $V$ need not be marked, since the identification of data is up to isotopy.

Theorem~\ref{g:thm:main} is Theorem~\ref{i:thm:A} of the introduction. The properness of the map for a fixed pair is \cite[Theorem 1.14]{SY18}. We need properness of $\Phi$, where the angles vary and may tend to $0$ on diagonals. It is proved in Section~\ref{g:sec:proper}. For genus $1$ the corresponding statement is due to Lam, see \cite{Lam21,Lam24b}. For genus $0$ it corresponds to Rivin's theorem on ideal polyhedra; see \cite{Rivin96,BS04}. For circle packings with triangulated nerves, the global argument shares its base case with that of \cite{LX} and is otherwise different, as explained in Section~\ref{sec:credit}. It compares all patterns with $n$ points at the same time, and it needs angles even if one is only interested in packings.

\subsection{Outline}
The map $\Phi$ is a local homeomorphism by Theorem~\ref{thm:main}, and it is proper. The target is connected, so $\Phi$ is a covering with a finite number $N_S(n)$ of sheets, which depends only on $S$ and $n$. It remains to find $N_S(n)$. If a point is inserted into a suitable triangular face, we get $N_S(m)\le N_S(m+1)$ for $m\ge3$. If $S'\to S$ is a covering of degree $d$, then $N_S(m)\le N_{S'}(dm)$. For circle packings with one disk, Kojima, Mizushima and Tan proved that the space of cross ratio parameters is homeomorphic to $\R^{6g-6}$, hence connected. This gives $N_S(6g-3)=1$. By inserting disks into the interstices we get $N_S(6g-3+3k)=1$ for all $k\ge0$, and the inequalities give $N_S(n)=1$ for all $n$.

The space $\mathcal A_n$ is connected but not simply connected. We use that $\operatorname{Teich}(S)$ is simply connected only over a fixed element of $\mathcal A_n$.

\section{Circle packings and hyperbolic ends}\label{g:sec:cor}

\subsection{Circle packings}\label{g:sec:packdef}
Let $\si$ be a projective structure on $S$. A \emph{circle packing} is a $\Ga$-invariant family of relatively compact round disks $D_v$ in $\tS$, finite modulo $\Ga$, which are pairwise disjoint, and whose complementary regions are polygonal in the following sense. Each component $I$ of $\tS\sm\bigcup_v\overline{D_v}$, called an \emph{interstice}, is contained in a relatively compact round disk $D_I$, the \emph{dual disk}. It is bounded by arcs of $k\ge3$ of the disks $D_v$, cyclically ordered, consecutive ones being tangent at a point of $\bd D_I$, and these $k$ circles are orthogonal to $\bd D_I$. The disks $D_v$ are round in $\tS$. They are disjoint from their translates, so they embed in $S$. The \emph{nerve} is the decomposition of $S$ with one vertex for each disk, one edge for each point of tangency and one face for each interstice. This agrees with \cite[Section 1.3]{SY18}, except that we require injectivity of the covering only on the open disks, as in \cite{KMT03,LX}.

Let $\tau$ be a cell decomposition of $S$ in which every vertex has degree at least $3$ and every face has at least three sides. Let $\mathcal P_\tau$ be the space of pairs consisting of a projective structure and a packing with nerve isotopic to $\tau$, up to projective isomorphisms isotopic to the identity. The topology is that of the structures and the disks. The \emph{medial decomposition} $m(\tau)$ has one vertex on each edge of $\tau$. Two of them are joined by an edge whenever they are consecutive around a corner of $\tau$. The faces of $m(\tau)$ correspond to the vertices and to the faces of $\tau$, and each edge of $m(\tau)$ separates a face of the first type from one of the second type.

\begin{definition}\label{g:def:poly}
The decomposition $\tau$ is \emph{polyhedral} if in the lift $\widetilde\tau$ every closed face is an embedded closed disk, and the intersection of two distinct closed faces is empty, a vertex, or a closed edge.
\end{definition}

\begin{proposition}\label{g:prop:nerve}
The pair $(m(\tau),\pi/2)$ is admissible if and only if $\tau$ is polyhedral. If $\tau$ is a triangulation, this holds if and only if the lifted $1$-skeleton is a simple graph, that is, has no loops and no multiple edges.
\end{proposition}
\begin{proof}
Each vertex of $m(\tau)$ has degree $4$, so condition (i) of Definition~\ref{g:def:adm} holds. The dual of $m(\widetilde\tau)$ is the graph $R$ whose vertices are the vertices and the faces of $\widetilde\tau$, with one edge for each corner of a face at a vertex. It is bipartite, and its complementary regions are quadrilaterals, one for each edge of $\widetilde\tau$. Condition (ii) says that the only closed paths without backtracking in $R$ of length at most $4$ are the boundaries of these quadrilaterals. Closed paths have even length.

There is a closed path of length $2$ without backtracking if and only if a face has two corners at the same vertex. This happens if and only if some closed face is not an embedded disk. Suppose that this does not occur. Then a closed path of length $4$ without backtracking is $v,F,v',F'$ with distinct vertices $v\ne v'$ and distinct faces $F\ne F'$ that both contain $v$ and $v'$. It bounds a quadrilateral if and only if $v,v'$ are the endpoints of an edge that separates $F$ and $F'$.

If $\tau$ is polyhedral, then two faces with two common vertices $v,v'$ meet in a closed edge with these endpoints. Hence (ii) holds. Conversely, assume (ii). Then closed faces are embedded. Let $F\neq F'$ have at least two common vertices. Any two common vertices are joined by an edge on the boundary of both faces. If there were three common vertices, these edges would form the whole boundary of $F$ and of $F'$, and $\tS$ would contain a sphere. So there are exactly two common vertices $v,v'$. There is only one common edge, since two edges with endpoints $v,v'$ would form the whole boundary of $F$, which has at least three sides. Thus $\overline F\cap\overline{F'}$ is a closed edge.

Let $\tau$ be a triangulation. If the $1$-skeleton of $\widetilde\tau$ is simple, then each triangle has three distinct vertices and is embedded. If two triangles have two common vertices, they have the edge between them in common, because this edge is unique. If they had three common vertices, they would have the same boundary and form a sphere. So $\tau$ is polyhedral. Conversely, let $\tau$ be polyhedral. A loop is excluded because closed faces are embedded. Let $e\ne e'$ be edges with the endpoints $v,v'$, and let $F$ be a triangle at $e$ and $F'$ a triangle at $e'$. Then $F\ne F'$, since a triangle with three distinct vertices has only one side from $v$ to $v'$. Thus $\overline F\cap\overline{F'}$ is a closed edge with endpoints $v,v'$. It is the only side of $F$ with these endpoints, so it equals $e$, and in the same way it equals $e'$, a contradiction.
\end{proof}

\begin{theorem}\label{g:thm:pack}
Let $\tau$ be a cell decomposition of $S$ with all degrees at least $3$ and all faces with at least three sides.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\tau$ is not polyhedral, then no projective structure on $S$ carries a circle packing with nerve $\tau$.
\item If $\tau$ is polyhedral, then for every conformal structure $c$ on $S$ there is exactly one pair, up to isotopy, of a projective structure with underlying conformal structure $c$ and a circle packing with nerve $\tau$. The map $\mathcal P_\tau\to\operatorname{Teich}(S)$ is a homeomorphism.
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemma~\ref{g:lem:pack} below, the map that sends a packing to the set of its points of tangency is a homeomorphism from $\mathcal P_\tau$ onto the space of Delaunay pairs with data $(m(\tau),\pi/2)$. If $\mathcal P_\tau\neq\emptyset$, these data are admissible by Lemma~\ref{g:lem:nec}, and $\tau$ is polyhedral by Proposition~\ref{g:prop:nerve}. This proves (i). Part (ii) follows from Proposition~\ref{g:prop:nerve} and Theorem~\ref{g:thm:main}.
\end{proof}

For triangulations that lift to a simple graph this is the conjecture of Kojima, Mizushima and Tan \cite{KMT03,KMTprop}, in the form of \cite[Conjecture 1.6]{SY18}. For polygonal nerves it is \cite[Conjecture 1.1]{SY18}, with the condition on the nerve made explicit. Some condition of this kind is necessary by (i). If two faces of $\widetilde\tau$ have two vertices in common that are not joined by a common edge, then the $1$-skeleton of $\widetilde\tau$ may still be simple, but the dual path through the two vertices and the two faces has the sum exactly $2\pi$.

\subsection{Ideal polyhedral surfaces in hyperbolic ends}
A projective structure $\si$ is the boundary at infinity of a unique hyperbolic end $E(\si)$. An \emph{ideal polyhedral surface} in $E(\si)$ is the boundary $\Sigma$ of the convex hull of a finite nonempty set $V\subset S$ of ideal points, provided that this hull is proper. Its \emph{data} are the decomposition of $S$ given by the faces, with vertex set $V$, up to isotopy, and the exterior dihedral angles. By Proposition~\ref{prop:hull} the pairs $(E,\Sigma)$, up to isometries isotopic to the identity, correspond to the pairs $(\si,V)$ in $\bigcup_n\cM_n$. By Section~\ref{sec:decomp} the data agree. We give the space of pairs $(E,\Sigma)$ the topology of $\bigcup_n\cM_n$. We obtain the following reformulation.

\begin{corollary}\label{g:cor:ends}
Let $c\in\operatorname{Teich}(S)$ and let $(\mathcal G,\theta)$ be admissible. There is a hyperbolic end $E$ with conformal structure $c$ at infinity which contains an ideal polyhedral surface $\Sigma$ with combinatorics $\mathcal G$ and exterior dihedral angles $\theta$. The pair $(E,\Sigma)$ is unique up to an isometry isotopic to the identity. It depends continuously on $(c,(\mathcal G,\theta))\in\operatorname{Teich}(S)\times\mathcal A_n$, also where the combinatorics changes.
\end{corollary}

In particular the end itself is determined by its conformal structure at infinity together with the marked combinatorics and the dihedral angles of one ideal polyhedral surface in it. These data can be prescribed arbitrarily, subject only to admissibility.

\section{The cells seen from a point}\label{g:sec:cells}

\subsection{Unions of round disks}
Let $V$ be Delaunay for $\si$, and let $X\subset\tS$ be its preimage. For a face $F$ of $X$ let $D(F)$ be its face disk. It is open, relatively compact and empty, and $\overline{D(F)}\cap X$ is the set of vertices of $F$. By Section~\ref{sec:decomp} a face is determined by its disk. We often use the coordinate $s=x+iy=\log Z$ of \eqref{eq:logcoord}. Let $e=pq$ be an edge with adjacent faces $F$ and $G$. With suitable orientation,
\begin{equation}\label{g:eq:pencil}
 D(F)=D^{\alpha_+},\qquad D(G)=D^{\alpha_-},\qquad \theta_e=\alpha_+-\alpha_-\in(0,\pi),
\end{equation}
where $D^\alpha=\{|y-\alpha|<\pi/2\}$. The vertices of $F$ other than $p,q$ lie on the ray $y=\alpha_++\pi/2$, and those of $G$ on the ray $y=\alpha_--\pi/2$. Since $\theta_e<\pi$, we have
\begin{equation}\label{g:eq:union}
 D(F)\cup D(G)=\{\alpha_--\pi/2<y<\alpha_++\pi/2\},\qquad D^\alpha\subset D(F)\cup D(G)\ \text{ for }\alpha\in[\alpha_-,\alpha_+].
\end{equation}
Every point of $\tS\sm X$ lies in a face or in a strip. Hence the open disks $D(F)$ cover $\tS\sm X$.

\begin{lemma}\label{g:lem:fact0}
Let $D,D'$ be round disks in $\tS$ with $D\cap D'\ne\emptyset$. Then $\dev$ is injective on $D\cup D'$ and maps $D\cap D'$ onto $\dev(D)\cap\dev(D')$. If $D$ and $D'$ are relatively compact, then $\dev$ is injective on $\overline D\cup\overline{D'}$.
\end{lemma}
\begin{proof}
The inverse branches agree on $\dev(D)\cap\dev(D')$, as noted in the preliminaries to Lemma~\ref{lem:closure}. This gives the first statement. For the second, let $y\in\overline D$, $y'\in\overline{D'}$ and $\dev(y)=\dev(y')=\xi$. If two open round disks in $\CP$ intersect, then every point in both closures is a limit of points of the intersection. So there are $\xi_k\to\xi$ in $\dev(D)\cap\dev(D')$. Their common preimages in $D\cap D'$ converge to $y$ and to $y'$, because the inverse branches extend continuously to the closed disks (Lemma~\ref{lem:closure}). Hence $y=y'$.
\end{proof}

The next lemma is a converse of Lemma~\ref{lem:thurston}. We use it whenever we have to show that a set is Delaunay.

\begin{lemma}\label{g:lem:crit}
Let $V\subset S$ be finite and nonempty, with preimage $X$. Let $\mathcal D$ be a family of empty relatively compact round disks in $\tS$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item each $x\in\tS\sm X$ lies in some $D\in\mathcal D$ with $x\in\conv_D(\overline D\cap X)$;
\item for each $x\in\tS$ the union of all $D\in\mathcal D$ with $x\in D$ is relatively compact.
\end{enumerate}
Then $V$ is Delaunay.
\end{lemma}
\begin{proof}
Suppose that $D$ is an empty round disk that is not relatively compact. Let $f$ be its inverse branch. As in the proof of Lemma~\ref{lem:finite}, choose the coordinate such that $\dev(D)=\{\Im z>0\}$ and $f$ does not extend at $0$, and put $x_h=f(ih)$. Then $x_h$ leaves every compact subset of $\tS$ as $h\to0$. Let $h<1$, and let $D'\in\mathcal D$ be a disk as in (a) for $x_h$. It is relatively compact, so $D'\ne D$. The uniqueness part of the proof of Lemma~\ref{lem:thurston} uses only that $D'$ is empty and relatively compact, that $x_h\in\conv_{D'}(\overline{D'}\cap X)$, and that $D$ is another empty round disk containing $x_h$. It gives
\[
 \rho_{D'}(x_h)<\rho_D(x_h)=\frac1h .
\]
The inverse branches on $D$ and $D'$ agree on the overlap, and $f$ does not extend at $0$. Hence $0\notin\dev(D')$. If $\infty\notin\dev(D')$, then $\rho_{D'}(x_h)\ge1/h$ as in the proof of Lemma~\ref{lem:finite}, a contradiction. So the complement of $\dev(D')$ is a closed Euclidean disk with centre $a$ and radius $r\ge|a|$, and
\[
 \frac{2r}{|ih-a|^2-r^2}<\frac1h .
\]
This means that $h^2-2h\Im a+|a|^2-r^2>2rh$, so $r+\Im a<h/2$. Hence the complement of $\dev(D')$ lies in $\{\Im z<h/2\}$, and $i\in\dev(D')\cap\dev(D)$. It follows that $f(i)\in D'$. By (b), applied to the point $f(i)$, all these disks $D'$ lie in a compact set that does not depend on $h$. This contradicts the fact that $x_h\in D'$ leaves every compact set.
\end{proof}

\begin{remark}\label{g:rem:crit}
In the situation of Lemma~\ref{g:lem:crit} the disks in (a) are the disks of Lemma~\ref{lem:thurston}, by uniqueness. So a disk $D\in\mathcal D$ with $|\overline D\cap X|\ge3$ that occurs in (a) is a face disk of $V$.
\end{remark}

\subsection{The key lemma}
For $x\in\tS\sm X$ let $R_x$ be the set of faces $F$ of $X$ with $x\in D(F)$. It is nonempty. It is finite, because there are finitely many faces modulo $\Ga$ and their disks are relatively compact. An edge is \emph{interior for} $x$ if both adjacent faces are in $R_x$.

\begin{lemma}\label{g:lem:key}
Let $V$ be Delaunay and $x\in\tS\sm X$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Any two faces in $R_x$ are joined by a chain of faces in $R_x$ in which consecutive faces are adjacent across an edge.
\item The sum of $\theta_e$ over all edges $e$ that are interior for $x$ is less than $\pi$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $w$ be a developing map with $w(x)=\infty$. By Lemma~\ref{g:lem:fact0}, $w$ is injective on the union of the closed disks $\overline{D(F)}$, $F\in R_x$. For $F\in R_x$ put $B_F=\CP\sm w(D(F))$. This is a closed Euclidean disk of finite positive radius. Let $W$ be the set of the images $w(p)$ of all vertices $p$ of faces in $R_x$, and let $C=\bigcap_{F\in R_x}B_F$. If $p$ is a vertex of some face in $R_x$, then $p$ is in no $D(F)$, so $w(p)\in B_F$ for all $F\in R_x$ by injectivity. Hence $W\subset C$. The vertices of $F$ are mapped to $\bd B_F$. The set $C$ is convex and compact. Since it contains three points of a circle, it has nonempty interior. For $F\in R_x$ let $\pi(F)\subset B_F$ be the Euclidean convex polygon whose corners are the images of the vertices of $F$.

\emph{Proof of} (b). Let $p$ be a vertex of a face in $R_x$, and let $N_p$ be the arc of unit outer normals of $C$ at $w(p)\in\bd C$. Its length is less than $\pi$, since $C$ has interior. For $F\in R_x$ with vertex $p$, the outer unit normal $\nu_F$ of $B_F$ at $w(p)$ lies in $N_p$, because $C\subset B_F$. We compare these normals with the polygon $D_p(X)$ of Section~\ref{sec:view}. By Lemma~\ref{lem:polygon} the disk $D(F)$ is mapped by $z_p$ to the open half-plane exterior to a side of $D_p(X)$. Let $u_F$ be the outer unit normal of this side. There are constants $A\neq0$ and $b$ with $w-w(p)=A/(z_p-b)$ on $D(F)$, where $b=z_p(x)$ lies in the half-plane. These constants are the same for all $F\in R_x$ with vertex $p$, since $w$ and $z_p$ are two developing maps of the same structure. The half-plane is $\{\Re(\bar u_F(z-b))>m\}$ with $m<0$, and in the coordinate $\zeta=w-w(p)$ it is $\{\Re(\bar u_FA\bar\zeta)>m|\zeta|^2\}$. Hence
\begin{equation}\label{g:eq:normals}
 \nu_F=\frac{A}{|A|}\,\bar u_F .
\end{equation}
The map $u\mapsto A\bar u/|A|$ is an isometry of the circle. The normals of two consecutive sides of $D_p(X)$ bound an arc whose length is the exterior angle at the corner between them, and the open arcs of different corners are disjoint. So for each edge $e$ at $p$ that is interior for $x$ we get an arc of length $\theta_e<\pi$ between two points of $N_p$. It lies in $N_p$, because $|N_p|<\pi$. The open arcs for different edges at $p$ are disjoint. Every interior edge has two distinct endpoints in $\tS$. Therefore
\[
 2\sum_{e\text{ interior}}\theta_e\le\sum_{w(p)\in W}|N_p| .
\]
The boundary of $C$ consists of finitely many corners and finitely many circular arcs of finite radius. The normals at the points of $\bd C$ cover the unit circle, and the open normal arcs of different corners and of the circular arcs are pairwise disjoint. There is at least one circular arc of positive length, and it contributes a positive amount. A point of $W$ in the interior of a circular arc has $|N_p|=0$. Hence the right side is less than $2\pi$, which proves (b).

\emph{A claim for} (a). \emph{Let $F\in R_x$, let $e=pq$ be a side of $F$, and let $G$ be the face across $e$. Suppose that $G\notin R_x$. Then for every $F'\in R_x$ the polygon $\pi(F')$ lies in the closed half-plane that is bounded by the line through $w(p),w(q)$ and contains $\pi(F)$.}

Use the coordinate $s$ and \eqref{g:eq:pencil}. Since $x\in D(F)\sm D(G)$, we have
\[
 \alpha_-+\pi/2\le y(x)<\alpha_++\pi/2 .
\]
The line through $w(p),w(q)$ is the circle through $p,q,x$, which consists of the rays $y=y(x)$ and $y=y(x)-\pi$. The open half-plane $H$ not containing the other vertices of $F$, which lie on $y=\alpha_++\pi/2$, is the sector $\{y(x)-\pi<y<y(x)\}$. By \eqref{g:eq:union} it is contained in the image of $D(F)\cup D(G)$. Let $\psi\colon H\to D(F)\cup D(G)$ be the inverse branch of $w$. Suppose that a vertex $u$ of $F'$ satisfies $w(u)\in H$. The set $H\sm B_{F'}$ is connected, since $B_{F'}$ is a closed disk. On it the inverse branch $\psi'$ of $w$ on $D(F')$ is defined. The branches $\psi$ and $\psi'$ agree near $\infty$, because $x\in D(F)\cap D(F')$, and so they agree on $H\sm B_{F'}$. The point $w(u)$ lies in $H\cap\bd B_{F'}$, so it is a limit of points of $H\sm B_{F'}$. Both branches extend continuously to $w(u)$, and we get $u=\psi(w(u))\in D(F)\cup D(G)$. This contradicts $u\in X$ and proves the claim.

\emph{Proof of} (a). Let $F,F'\in R_x$. Choose $a\in\operatorname{int}\pi(F)$ and $b\in\operatorname{int}\pi(F')$ such that the segment $[a,b]$ contains no point of the finite set $W$. Put $F_0=F$. Suppose that $F_i\in R_x$ has been found, that $[a,b]$ meets the interior of $\pi(F_i)$, and that $b\notin\pi(F_i)$. The segment leaves $\pi(F_i)$ through the relative interior of a side, which corresponds to a side $e=pq$ of $F_i$. Then $b$ lies strictly beyond the line of this side. As $b\in\pi(F')$, the claim shows that the face $F_{i+1}$ across $e$ is in $R_x$. In this case $x\in D(F_i)\cap D(F_{i+1})$, so $\alpha_+-\pi/2<y(x)<\alpha_-+\pi/2$ in the notation of \eqref{g:eq:pencil}. Hence the rays $y=\alpha_++\pi/2$ and $y=\alpha_--\pi/2$, on which the other vertices of the two faces lie, are on different sides of the circle through $p,q,x$. So $\pi(F_{i+1})$ lies on the other side of the line through $w(p),w(q)$, and the segment enters its interior when it leaves $\pi(F_i)$. The intersections of $[a,b]$ with the polygons $\pi(F_0),\pi(F_1),\dots$ are consecutive intervals of positive length. By convexity a polygon occurs only once. Since $R_x$ is finite, the process ends with a face $F''=F_k\in R_x$ such that $b\in\pi(F'')$.

It remains to show that $F''=F'$. For $F\in R_x$ let $P_F(z)=|z-c_F|^2-r_F^2$, where $c_F$ and $r_F$ are the centre and the radius of $B_F$. The function $\delta=P_{F'}-P_{F''}$ is affine. Since $W\subset C$, we have $P_{F''}\le0$ on $W$, and $P_{F'}=0$ at the corners of $\pi(F')$. Hence $\delta\ge0$ on $\pi(F')$. In the same way $\delta\le0$ on $\pi(F'')$. Thus $\delta(b)=0$, and $b$ is an interior point of $\pi(F')$, on which the affine function $\delta$ is nonnegative. So $\delta$ is identically zero, $B_{F'}=B_{F''}$ and $D(F')=D(F'')$. A face is determined by its disk, so $F'=F''$.
\end{proof}

\subsection{Combinatorial automorphisms}

\begin{lemma}\label{g:lem:aut}
Let $\mathcal G$ be a decomposition of $S$ and let $\phi$ be a homeomorphism of $S$ isotopic to the identity which maps $\mathcal G$ to itself. Then $\phi$ maps every cell to itself, and its lift that commutes with $\Ga$ maps every cell of $\widetilde{\mathcal G}$ to itself.
\end{lemma}
\begin{proof}
The map $\phi$ permutes the flags of $\mathcal G$, that is, the triangles of the barycentric subdivision. After an isotopy that preserves all cells, $\phi$ is affine on these triangles and hence has finite order. If $\phi$ were not the identity, its fixed points would be isolated of index $1$, because $\phi$ preserves the orientation. The Lefschetz number of $\phi$ would be nonnegative. But it equals $2-2g<0$, since $\phi$ is homotopic to the identity. So $\phi$ fixes all flags. The lift maps a flag of $\widetilde{\mathcal G}$ to its image under some $\ga\in\Ga$. Adjacent flags have the same $\ga$, so $\ga$ is constant. The lift commutes with $\Ga$, so $\ga$ is central in $\Ga$, and $\ga=1$.
\end{proof}

Hence, if two decompositions are isotopic, the cells of their lifts correspond to each other in a canonical way. In the following we use this to label lifted vertices, edges and faces by those of a fixed model.

\section{Spaces of patterns and data}\label{g:sec:spaces}

\subsection{Necessity of the angle conditions}

\begin{lemma}\label{g:lem:nec}
If $V$ is Delaunay for $\si$, then the data of $(\si,V)$ are admissible.
\end{lemma}
This is \cite[Lemma 1.11]{SY18}. We give the argument, since we need the statement for all closed paths.
\begin{proof}
Condition (i) follows from Lemma~\ref{lem:polygon}(c), because the exterior angles of a convex polygon have the sum $2\pi$. For (ii) let $F_1,\dots,F_k$ be the faces of a closed path in $\widetilde{\mathcal G}^*$ without backtracking, which crosses the edge $e_i$ from $F_i$ to $F_{i+1}$. We read the indices modulo $k$. We regard the faces as faces of the pleated surface that bounds the hull of $X$. For $i\in\mathbb Z$ glue copies of the ideal polygons $F_i$ along the $e_i$ as they are glued in this surface, and develop the result into $\HH^2$. Since $e_{i-1}$ and $e_i$ are different sides of $F_i$, the edges $e_i$ bound half-planes $H_i$ with $H_{i+1}\subsetneq H_i$. There is an isometry $\tau$ of $\HH^2$ with $\tau(H_i)=H_{i+k}$. It is not elliptic, since $\tau^m(H_0)\subsetneq H_0$ for $m\ge1$.

If $\tau$ is parabolic with fixed point $\xi$, then for every $i$ the point $\xi$ lies in the closure of $H_i$ and of its complement. So $\xi$ is an endpoint of all $e_i$. If $\tau$ is hyperbolic and a fixed point of $\tau$ is an endpoint of some $e_i$, it is an endpoint of all $\tau^m(e_i)$ and, since the half-planes are nested, of all edges. In both cases all $e_i$ have a common vertex $p\in X$. Since there is no backtracking, the path runs $m\ge1$ times around $p$ in one direction, and the sum of the angles is $2\pi m$. For $m=1$ it is a star path, and otherwise the sum is greater than $2\pi$.

In the remaining case $\tau$ is hyperbolic and its axis crosses all $e_i$. The images of the segments of the axis in the faces form a closed polygon in $\HH^3$, since the path in $\widetilde{\mathcal G}^*$ is closed. At $e_i$ the polygon makes the same angle $\psi$ with $e_i$ on both sides. Its exterior angle $\alpha$ there satisfies $\cos\alpha=\cos^2\psi+\sin^2\psi\cos\theta_{e_i}$, so $\alpha\le\theta_{e_i}<\pi$. The polygon is not contained in a line, since otherwise some exterior angle would be $\pi$. Let $x_1,\dots,x_k$ be its corners; consecutive ones are different. Let $o$ be a point in the interior of the side $x_1x_2$ which is not a corner. Consider the $k-1$ triangles with corner $o$ over the sides $x_2x_3,\dots,x_{k-1}x_k,x_kx_1$. The angle of the polygon at a corner is at most the sum of the angles of the triangles there. The angles at $o$ have at least the sum $\pi$, since they form a path of directions from $x_2$ to the opposite direction $x_1$. At least one triangle is not degenerate, so the sum of all angles of the triangles is less than $(k-1)\pi$. Hence the sum of the angles of the polygon is less than $(k-2)\pi$, and the sum of its exterior angles is greater than $2\pi$.
\end{proof}

\subsection{Fuchsian patterns}

\begin{proposition}[Bobenko--Springborn]\label{g:prop:BS}
Every pair $(h,V)\in\mathcal F_n$ is Delaunay. The map $\beta\colon\mathcal F_n\to\mathcal A_n$ is a bijection.
\end{proposition}
\begin{proof}
For a hyperbolic metric $h$ we have $\tS=\HH^2\subset\CP$. A round disk in $\HH^2$ that is not relatively compact contains metric disks of arbitrarily large radius, so it contains points of $X$. Hence $V$ is Delaunay, and by Lemma~\ref{g:lem:nec} the map $\beta$ is defined.

Let $(\mathcal G,\theta)$ be admissible. The theorem \cite[Theorem 4]{BS04} has the following hypothesis. The angles have the sum $2\pi$ at each vertex, and if $S$ is cut along a set of edges of $\mathcal G^*$, then for every piece that is a disk the sum over its boundary is at least $2\pi$, with equality if and only if the piece consists of one face of $\mathcal G^*$. This follows from Definition~\ref{g:def:adm}. Indeed, let $Q$ be a piece that is a disk and contains at least two faces of $\mathcal G^*$, that is, at least two vertices of $\mathcal G$. Lift $Q$ to $\tS$. If an edge has $Q$ on both sides, it is counted twice in the sum over the boundary of $Q$, and it occurs twice in the boundary path. The boundary path of $Q$ lifts to a closed path in $\widetilde{\mathcal G}^*$ which has winding number $1$ about each vertex of $\widetilde{\mathcal G}$ in the lift of $Q$. Remove all backtracks, cyclically. The sum does not increase, and the winding numbers do not change. The reduced path is not constant, and it is not a star path, since it winds around at least two vertices. So its sum is greater than $2\pi$ by (ii). If $Q$ is one face, the sum is $2\pi$ by (i).

By \cite[Theorem 4]{BS04} there is a hyperbolic circle pattern which is combinatorially equivalent to $\mathcal G$ and has the exterior intersection angles $\theta$, and it is unique up to isometry. We use the combinatorial equivalence to transport the metric to $S$, and obtain a metric $h$ and a set $V$. The pattern lifts to a tiling of $\HH^2$ by polygons with at least three corners, each inscribed in a circle. At each edge the exterior angle lies in $(0,\pi)$. So for two adjacent polygons $F,G$ the vertices of $G$ that are not on the common side lie outside the closed disk of $F$.

We show that all disks of the pattern are empty. In the hyperboloid model $\HH^2\subset\R^{2,1}$ the disk of $F$ is $\{x:p_F(x)<0\}$, where $p_F$ is the restriction of an affine function on $\R^{2,1}$ with constant term $-1$. If $F$ and $G$ are adjacent, then $p_F-p_G$ is the restriction of a linear function which vanishes on the line of the common side. It is positive at the other vertices of $G$, so it is positive on the side of $G$. Let $v$ be a vertex of the tiling and $F_0$ a polygon that does not have $v$ as a vertex. Choose a point in the interior of $F_0$ such that the segment to $v$ contains no vertex except $v$. It passes through finitely many polygons $F_0,F_1,\dots,F_k$, and $v$ is a vertex of $F_k$. When it passes from $F_i$ to $F_{i+1}$, it crosses the line of the common side, and $v$ is on the side of $F_{i+1}$. Hence $p_{F_i}(v)>p_{F_{i+1}}(v)$, and $p_{F_0}(v)>p_{F_k}(v)=0$. So $v$ is not in the closed disk of $F_0$. Therefore the data of $(h,V)$ are $(\mathcal G,\theta)$; compare \cite[Theorem 1.12]{SY18}. If $(h',V')$ has the same data, then by the uniqueness statement there is an isometry from $h$ to $h'$ that induces the canonical bijection of cells. It is isotopic to the identity, so $(h,V)=(h',V')$ in $\mathcal F_n$.
\end{proof}

\subsection{Combinatorial convergence}
Let $a_j=(\mathcal G_j,\theta_j)$ and $a=(\mathcal G,\theta)$ be in $\mathcal A_n$. We say that $a_j$ converges to $a$ \emph{combinatorially} if for all large $j$, up to isotopy, $\mathcal G_j$ is obtained from $\mathcal G$ by adding pairwise disjoint diagonals of faces, the angles $\theta_j$ converge to $\theta$ on the edges of $\mathcal G$, and the angles of the added diagonals converge to $0$. The labels of the edges are well defined by Lemma~\ref{g:lem:aut}. There are finitely many ways to add diagonals.

\begin{lemma}\label{g:lem:unique}
A sequence in $\mathcal A_n$ has at most one combinatorial limit.
\end{lemma}
\begin{proof}
Let $a$ and $a'$ be limits. Pass to a subsequence for which $\mathcal G_j=\mathcal G_*$ is constant. The decomposition of $a$ arises from $\mathcal G_*$ by deleting the edges on which $\theta_j\to0$, and its angles are the limits of $\theta_j$ on the other edges. The same holds for $a'$.
\end{proof}

\begin{lemma}\label{g:lem:open}
The set $\cM_n$ is open in $\mathcal B_n$. If $x_j\to x$ in $\cM_n$, then the data of $x_j$ converge combinatorially to the data of $x$.
\end{lemma}
\begin{proof}
Let $(\si_j,V_j)\to(\si,V)$ in $\mathcal B_n$, with $V$ Delaunay for $\si$. We apply Lemma~\ref{l:lem:persist}. For all large $j$ the set $V_j$ is Delaunay for $\si_j$, and there is a triangulation $T_j$ of $S$ which refines the decomposition of $(\si,V)$ by diagonals, and which, with the vertices moved to $V_j$, refines the decomposition of $(\si_j,V_j)$ by diagonals. The angles of $T_j$ are close to those of $T_j$ for $(\si,V)$, that is, close to $\theta_e>0$ at the edges of $\mathcal G(\si,V)$ and close to $0$ at the diagonals. The decomposition of $(\si_j,V_j)$ arises from $T_j$ by deleting the edges with angle $0$. These are diagonals of faces of $\mathcal G(\si,V)$. The correspondence of the lifted cells commutes with $\Ga$, so it is induced by a homeomorphism isotopic to the identity. This proves both statements.
\end{proof}

\section{Limits of patterns and properness}\label{g:sec:proper}

\subsection{Compactness for convergent projective structures}

\begin{proposition}\label{g:prop:limit}
Let $x_j=(\si_j,V_j)\in\cM_n$ have data $a_j$. Suppose that $\si_j\to\si_\infty$ in $\mathcal C(S)$ and that $a_j$ converges combinatorially to $a_\infty=(\mathcal G_\infty,\theta_\infty)\in\mathcal A_n$. Then a subsequence of $x_j$ converges in $\cM_n$ to a pair with data $a_\infty$.
\end{proposition}

The proof has four steps. After passing to a subsequence we may assume that the decomposition of $x_j$ is isotopic to a fixed decomposition $\mathcal G$, which arises from $\mathcal G_\infty$ by adding diagonals. We denote the angles by $\theta_j$. Put $\theta_\infty=0$ on the diagonals, so $\theta_j\to\theta_\infty$ on all edges of $\mathcal G$. All angles $\theta_j$ are positive. We use the vertices, edges and faces of $\widetilde{\mathcal G}$ as labels, see Lemma~\ref{g:lem:aut}. The face disk of the face $F$ of $\widetilde{\mathcal G}$ for $x_j$ is denoted by $D_j(F)$, and the position of a lifted vertex $v$ is denoted by $v_j\in\tS$. All constructions are $\Ga$-equivariant. Let
\[
 \mu_0=\tfrac12\min\{\theta_\infty(e):e\text{ an edge of }\mathcal G_\infty\}>0,
\]
and let $K$ be the largest number of faces of $\mathcal G$ in a face of $\mathcal G_\infty$.

\begin{lemma}\label{g:lem:mult}
For all large $j$ every point of $\tS$ lies in at most $C=K(1+\pi/\mu_0)$ of the disks $D_j(F)$. If $\nu$ is an area form on $\tS$ that is invariant under $\Ga$, then
\begin{equation}\label{g:eq:area}
 \int_{D_j(F)}\nu\le C\int_S\nu\qquad\text{for every face }F .
\end{equation}
These statements do not use the convergence of $\si_j$.
\end{lemma}
\begin{proof}
Let $x\in\tS$ be not a lifted vertex, and consider the faces of $\widetilde{\mathcal G}_\infty$ that contain a face in $R_x$. By Lemma~\ref{g:lem:key}(a) they are connected through edges of $\widetilde{\mathcal G}_\infty$ that are interior for $x$. For large $j$ these edges have angles at least $\mu_0$, so by Lemma~\ref{g:lem:key}(b) there are fewer than $\pi/\mu_0$ of them. Hence there are at most $1+\pi/\mu_0$ such faces of $\widetilde{\mathcal G}_\infty$, and $|R_x|\le C$. A lifted vertex lies in none of the disks. The stabilizer of $F$ in $\Ga$ is trivial, so $x$ lies in at most $C$ of the disks $\ga D_j(F)=D_j(\ga F)$, $\ga\in\Ga$. Integration over $S$ gives \eqref{g:eq:area}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{g:prop:limit}]
Fix the smooth action of $\Ga$ on $\tS$ and a $\Ga$-invariant hyperbolic metric with distance $d$. We choose the structures $\si_j$ in their isotopy classes and developing maps such that $\dev_j\to\dev_\infty$ smoothly on compact subsets of $\tS$. Since $\Ga$ acts cocompactly, there is a constant $\La\ge1$ such that for all large $j$ every $y\in\tS$ has a neighbourhood $N_y$ and a chart $w\colon N_y\to\{|w|<2\}$ of $\si_j$ which is onto, satisfies $w(y)=0$, and is bi-Lipschitz with constant $\La$ for $d$ and the Euclidean metric.

\emph{Step 1: the disks have bounded diameter.} Let $D=D_j(F)$ and $y\in D$. Both $D$ and $N_y$ are round disks for $\si_j$. By Lemma~\ref{g:lem:fact0} there is an open round disk $\Delta\subset\CP$ containing $0$ with $w(D\cap N_y)=\Delta\cap\{|w|<2\}$. Suppose first that $\Delta$ is a Euclidean disk of radius less than $1/4$. Then $D\subset N_y$, and the diameter of $D$ is at most $4\La$. Otherwise $\Delta$ is a larger Euclidean disk, a half-plane or the exterior of a closed disk, and in each case it contains a Euclidean disk of radius $1/4$ whose closure contains $0$. Hence $D$ contains a subset of the $d$-ball of radius $R=2\La$ around $y$ whose area is at least a constant $\eps_0>0$, which does not depend on $j,F,y$. If the first case does not occur for any $y\in D$, choose $y_0,y_1\in D$ and let $m$ be the integer part of $d(y_0,y_1)/3R$. Since $D$ is connected, it contains points at distance $3Ri$ from $y_0$ for $i=0,\dots,m$. The balls of radius $R$ around these points are disjoint. By \eqref{g:eq:area} we have $(m+1)\eps_0\le C\area(S)$. So there is a constant $R_1$ with
\begin{equation}\label{g:eq:diam}
 \operatorname{diam}D_j(F)\le R_1\qquad\text{for all large }j\text{ and all }F .
\end{equation}

\emph{Step 2: convergence of the lifts.} Fix a face $F$ and let $\delta\in\Ga$. Join $F$ to $\delta F$ by a chain of $l$ steps in $\widetilde{\mathcal G}^*$. The number $l$ does not depend on $j$, and the disks of adjacent faces intersect. By \eqref{g:eq:diam} we have $d(y,\delta y)\le(l+1)R_1$ for $y\in D_j(F)$. Apply this to two elements $\delta_1,\delta_2$ whose axes in $\tS\cong\HH^2$ have no common endpoint. The points that are moved by at most a given distance by both elements form a compact set. Hence for each $F$ there is a compact set $K_F\subset\tS$ which contains $\overline{D_j(F)}$ for all large $j$. We can take $K_{\ga F}=\ga K_F$. There are finitely many faces modulo $\Ga$, so only finitely many of the sets $K_F$ meet a given compact set.

After passing to a subsequence, $v_j\to v_\infty\in\tS$ for every lifted vertex $v$, and $(\ga v)_\infty=\ga v_\infty$. We may also assume that for every $F$ the closed disks $\dev_j(\overline{D_j(F)})$ converge in the Hausdorff sense to a closed round disk, to a point, or to $\CP$. The inverse branches $s_j$ on these disks take values in $K_F$. By the choice of the charts they are locally Lipschitz with a uniform constant at a uniform scale. If the limit is $\CP$, the complements of the disks shrink to a point $\xi$. By the theorem of Arzel\`a and Ascoli a subsequence of $s_j$ converges to a Lipschitz section of $\dev_\infty$ over $\CP\sm\{\xi\}$ with values in $K_F$. It extends to a section over $\CP$, and $\tS$ contains a sphere, which is impossible. If the limit is a point, then $\overline{D_j(F)}$ converges to a point of $\tS$. If the limit is a closed round disk, then $s_j$ converges, after a small normalization of the disks, to a section of $\dev_\infty$ over the limit. In this case $\overline{D_j(F)}$ converges to the closure of a relatively compact round disk $D_\infty(F)$ of $\si_\infty$, and every compact subset of $D_\infty(F)$ lies in $D_j(F)$ for large $j$. The points $v_\infty$ of the vertices $v$ of $F$ lie on $\bd D_\infty(F)$. For every lifted vertex $u$ we have $u_\infty\notin D_\infty(F)$, since $u_j\notin D_j(F)$.

\emph{Step 3: distinct vertices have distinct limits.} Suppose that the set $Z$ of all lifted vertices $v$ with $v_\infty=z$ has at least two elements, for some $z\in\tS$. If $v\in Z$ and $\ga v\in Z$, then $\ga z=z$ and $\ga=1$. So $Z$ is finite. Let $E_Z$ be the set of edges of $\widetilde{\mathcal G}$ with exactly one endpoint in $Z$. It is finite and nonempty.

Let $F$ be a face with vertices in $Z$ and vertices not in $Z$. Then $D_\infty(F)$ exists, and $z\in\bd D_\infty(F)$. The vertices of $F$ in $Z$ are consecutive in the cyclic order. Otherwise there are vertices $v,u,v',u'$ in this order on $\bd D_j(F)$ with $v,v'\in Z$ and $u,u'\notin Z$. One of the two arcs between $v_j$ and $v'_j$ shrinks to $z$, so $u_j\to z$ or $u'_j\to z$, a contradiction. Hence exactly two sides of $F$ belong to $E_Z$. The two faces at an edge are distinct. It follows that the edges dual to $E_Z$ form a finite disjoint union of simple closed curves in the plane $\tS$.

Two vertices in the same complementary component of these curves can be joined by a path of edges that are not in $E_Z$, since a face that is crossed by one of the curves is crossed only once. So the vertices in one component are all in $Z$ or all outside $Z$. The unbounded component contains infinitely many vertices, and they are not in $Z$. Let $\kappa$ be one of the curves in its frontier. Then the unbounded component lies in the exterior of $\kappa$. Write
\[
 \kappa=(F_1,\dots,F_m),\qquad e_i\text{ the edge between }F_{i-1}\text{ and }F_i,
\]
with indices modulo $m$ and with the counterclockwise orientation. Every $e_i$ has one endpoint $p_i\in Z$, which is inside $\kappa$, and one endpoint $q_i\notin Z$ outside.

\emph{Claim. $\kappa$ has winding number $1$ around every $v\in Z$, and $\sum_{i=1}^m\theta_\infty(e_i)=2\pi$.} Let $w_j$ be charts of $\si_j$ near $z$ which converge to a chart $w_\infty$ of $\si_\infty$ with $w_\infty(z)=0$. Let $r>0$ be so small that these charts are defined on $\{|w|\le2r\}$ and that no $(q_i)_\infty$ has $|w_\infty|\le2r$. Let $\kappa_r=\{|w_j|=r\}$. For large $j$ the points $v_j$ with $v\in Z$ are close to $0$. The set $\overline{D_j(F_{i-1})}\cap\overline{D_j(F_i)}$ is a closed lens with corners $(p_i)_j$ and $(q_i)_j$. It is connected, so it contains a point $y_i$ of $\kappa_r$. The boundary of $D_\infty(F_i)$ passes through $z$ and through a point outside $\{|w_\infty|\le2r\}$. Hence for small $r$ and large $j$ the set $\kappa_r\cap\overline{D_j(F_i)}$ is an arc, different from $\kappa_r$. It contains $y_i$ and $y_{i+1}$. Let $\kappa'$ be the closed path in $\kappa_r$ that runs from $y_i$ to $y_{i+1}$ in this arc, for $i=1,\dots,m$.

Let $v$ be a lifted vertex with $v_j\notin\kappa_r$. The point $v_j$ is in no open face disk. A closed disk minus a boundary point and a closed lens minus a corner are contractible. The path $\kappa$, realized for $x_j$, passes from $D_j(F_{i-1})$ to $D_j(F_i)$ through the lens. Hence $\kappa$ and $\kappa'$ are freely homotopic in $\tS\sm\{v_j\}$. For $v\in Z$ the winding number of $\kappa'$ around $v_j$ is its winding number around $0$, so it is the same for all $v\in Z$. It is $1$ for $v=p_1$, since $\kappa$ is a simple counterclockwise curve and $p_1$ is inside. This is the first part of the claim.

Let $n_i$ be the inner unit normal of $w_\infty(D_\infty(F_i))$ at $0$. For small $r$ and large $j$ the arguments of the points of $\kappa_r\cap\overline{D_j(F_i)}$ differ from a value $\varphi_i$ of $\arg n_i$ by at most $\pi/2+\eta$, where $\eta\to0$ as $r\to0$ and then $j\to\infty$. We choose the values $\varphi_i$ successively along $\kappa'$, for a continuous argument along $\kappa'$. The arcs for $F_{i-1}$ and $F_i$ have the point $y_i$ in common, so
\[
 |\varphi_i-\varphi_{i-1}|\le\pi+2\eta .
\]
Since the winding number of $\kappa'$ around $0$ is $1$, we have $\varphi_{i+m}=\varphi_i+2\pi$. We compute $\varphi_i-\varphi_{i-1}$ modulo $2\pi$. By Lemma~\ref{lem:polygon}, seen from the vertex $p_i$, the outer normals of the polygon $D_{p_i}$ turn counterclockwise by the angle of the edge when we pass from a side to the next one in the counterclockwise order. In a chart near $p_i$ the inversion $1/z$ reverses this order and conjugates the normals, as in \eqref{g:eq:normals}. So when we pass around $p_i$ counterclockwise in $\tS$ across $e_i$, the inner normal of the face disk at $p_i$ turns counterclockwise by $\theta_j(e_i)$. The curve $\kappa$ crosses $e_i$ in this direction, because $p_i$ is inside $\kappa$. In the limit we get $\varphi_i-\varphi_{i-1}\in\theta_\infty(e_i)+2\pi\mathbb Z$. Here $0\le\theta_\infty(e_i)<\pi$, and $2\pi-\theta_\infty(e_i)>\pi+2\eta$ if $\eta$ is small. Hence $\varphi_i-\varphi_{i-1}=\theta_\infty(e_i)$. The sum over $i$ is $2\pi$, which proves the claim.

We now forget the diagonals. The path $\kappa$ gives a closed path in $\widetilde{\mathcal G}_\infty^*$, which crosses those $e_i$ that are edges of $\widetilde{\mathcal G}_\infty$. It is homotopic to $\kappa$ in the complement of the vertices, because the faces of $\widetilde{\mathcal G}_\infty$ are disks without vertices in the interior. The sum of its angles is still $2\pi$, since $\theta_\infty=0$ on diagonals. This path may pass several times through the same face of $\widetilde{\mathcal G}_\infty$, and it may backtrack. Remove backtracks cyclically. This does not increase the sum and does not change the winding numbers. The reduced path has winding number $1$ around at least two vertices. So it is not constant and not a star path. It is closed in $\widetilde{\mathcal G}^*_\infty$, so it is homotopically trivial. By condition (ii) of Definition~\ref{g:def:adm} for $a_\infty$ the sum of its angles is greater than $2\pi$. This is a contradiction.

\emph{Step 4: the limit.} Let $V_\infty\subset S$ be the image of the points $v_\infty$, and let $X_\infty$ be the set of all $v_\infty$. By Step 3, $V_\infty$ has $n$ points, and $X_\infty$ is its preimage. Every face has at least three vertices, whose limits are distinct, so all $D_\infty(F)$ exist. They are empty for $X_\infty$ and relatively compact.

We show that $V_\infty$ is Delaunay for $\si_\infty$ by Lemma~\ref{g:lem:crit}. Let $\mathcal D$ consist of the disks $D_\infty(F)$ and, for each edge $e$ with adjacent faces $F$ and $G$, of the round disks $D$ in the pencil through the endpoints of $e$ from $D_\infty(G)$ to $D_\infty(F)$. By \eqref{g:eq:union}, which passes to the limit since $\theta_\infty(e)<\pi$, these disks lie in $D_\infty(F)\cup D_\infty(G)$. So they are empty and relatively compact. Condition (b) of the lemma holds, since only finitely many of the sets $K_F$ meet a given compact set. For (a) let $x\in\tS\sm X_\infty$. For large $j$ the point $x$ lies in a face or in a strip for $x_j$. By Step 2 only finitely many labels are possible, so after passing to a subsequence the label is constant. In the case of a face $F$ we have $x\in\conv_{D_j(F)}(\{v_j\})$, where $v$ runs through the vertices of $F$. The closures of these polygons in the closed disks converge to the closure of the ideal polygon in $D_\infty(F)$ with the vertices $v_\infty$. Since $x\notin X_\infty$, it lies in this polygon. In the case of a strip, $x$ lies on the geodesic between the endpoints $p_j,q_j$ of $e$ in a disk of the pencil from $D_j(G)$ to $D_j(F)$. These disks converge, after passing to a subsequence, to a disk $D\in\mathcal D$. Since $p_\infty\ne q_\infty$ and $x\notin X_\infty$, the point $x$ lies on the geodesic of $D$ from $p_\infty$ to $q_\infty$. This proves (a), and $V_\infty$ is Delaunay.

Thus $x_\infty=(\si_\infty,V_\infty)\in\cM_n$, and $x_j\to x_\infty$ in $\cM_n$ for the chosen subsequence. By Lemma~\ref{g:lem:open} the data $a_j$ converge combinatorially to the data of $x_\infty$. By Lemma~\ref{g:lem:unique} the data of $x_\infty$ are $a_\infty$.
\end{proof}

The limit pair is a pair of a projective structure and a Delaunay set in the sense of Definition~\ref{def:delaunay}. In particular its hull is proper. This follows from the diameter bound \eqref{g:eq:diam}, which rests on the inequality $\mu_0>0$ for the edges of the decomposition $\mathcal G_\infty$. The strict inequality in (ii) prevents the collision of vertices.

\subsection{The topology of \texorpdfstring{$\mathcal A_n$}{A\_n}}

\begin{lemma}\label{g:lem:top}
A sequence converges in $\mathcal A_n$ if and only if it converges combinatorially. The map $\Phi$ is continuous.
\end{lemma}
\begin{proof}
If $(h_j,V_j)\to(h,V)$ in $\mathcal F_n$, the data converge combinatorially by Lemma~\ref{g:lem:open}. Conversely let $a_j\to a_\infty$ combinatorially and $(h_j,V_j)=\beta^{-1}(a_j)$. It suffices to show that every subsequence has a further subsequence that converges to $\beta^{-1}(a_\infty)$ in $\mathcal F_n$. As above we may assume that the decomposition is constant. Lemma~\ref{g:lem:mult} applies, with the area of the metric $h_j$, for which $\area(S)=4\pi(g-1)$. The disks $D_j(F)$ are metric disks in the hyperbolic plane $(\tS,h_j)$, and their area is bounded by \eqref{g:eq:area}. So their radii are bounded by a constant $r_1$. Fix a face $F$ and let $y_j$ be the centre of $D_j(F)$. For generators $\delta_i$ of $\Ga$ use chains of faces from $F$ to $\delta_iF$. They show that $y_j$ is moved by $\delta_i$ by at most a constant that does not depend on $j$. We identify $(\tS,h_j)$ with $\HH^2$ such that $y_j$ is a fixed base point. The holonomies then lie in a compact set of homomorphisms $\Ga\to\mathrm{PSL}_2(\R)$, and a subsequence converges. A limit of discrete faithful representations of $\Ga$ is discrete and faithful, and the Euler number is constant. Hence the limit is the holonomy of a point $h_\infty\in\operatorname{Teich}(S)$, and $h_j\to h_\infty$. Now Proposition~\ref{g:prop:limit} applies to the Fuchsian structures $\si_j=h_j$. A subsequence of $(h_j,V_j)$ converges to a pair $(h_\infty,V_\infty)$ with data $a_\infty$. By Proposition~\ref{g:prop:BS} it is $\beta^{-1}(a_\infty)$. This proves the first statement. The second follows from it and from Lemma~\ref{g:lem:open}.
\end{proof}

\subsection{\texorpdfstring{$\Phi$}{Phi} is a local homeomorphism}

\begin{proposition}\label{g:prop:local}
The map $\Phi$ is a local homeomorphism. For every $a=(\mathcal G,\theta)\in\mathcal A_n$ the set $\mathcal P(\mathcal G,\theta)$ is a smooth submanifold of $\cM_n$ of dimension $6g-6$ or empty, and $\mathcal P(\mathcal G,\theta)\to\operatorname{Teich}(S)$ is a local diffeomorphism.
\end{proposition}
\begin{proof}
Let $x_0=(\si_0,V_0)\in\cM_n$ have data $(\mathcal G_0,\theta_0)$, and let $T$ be one of the finitely many triangulations that refine $\mathcal G_0$ by diagonals. For $x$ near $x_0$ let $\theta^T(x)$ be the signed angles of Definition~\ref{def:angle}. They are smooth functions of $x$, and their sum at each vertex is $2\pi$, by continuity, since it is the total turning of a closed polygon. Let $L_T$ be the affine space of all functions on the edges of $T$ with the sum $2\pi$ at each vertex, where loops count twice. The $1$-skeleton of $T$ is connected and contains a closed path of length $3$, so it is not bipartite, and the $n$ equations are independent. The number of edges of $T$ is $3n+6g-6$, so $\dim L_T=2n+6g-6$. The map
\[
 \Psi_T=(c,\theta^T)\colon\ U\to\operatorname{Teich}(S)\times L_T
\]
is defined and smooth on a neighbourhood $U$ of $x_0$, between manifolds of the same dimension $12g-12+2n$. A tangent vector in the kernel of its differential at $x_0$ fixes $c$ to first order, so it is an element $u\in\cU$, and it fixes all angles of $T$. By Theorem~\ref{thm:main}(ii) it is zero. Hence $\Psi_T$ is a local diffeomorphism at $x_0$. We choose $U$ such that all $\Psi_T$ are diffeomorphisms from $U$ onto open sets.

\emph{$\Phi$ is injective near $x_0$.} After shrinking $U$, Lemma~\ref{g:lem:open} shows that for $x\in U$ the decomposition of $x$ is $\mathcal G_0$ with a set $\Delta(x)$ of diagonals, that the angles on the edges of $\mathcal G_0$ are greater than $\frac12\min\theta_0$, and that those on $\Delta(x)$ are smaller. Let $x,y\in U$ and $\Phi(x)=\Phi(y)$. There is a homeomorphism isotopic to the identity that carries the decomposition of $x$ with its angles to that of $y$. Then it carries the edges of $\mathcal G_0$ to edges of $\mathcal G_0$, so it induces an automorphism of $\mathcal G_0$ as in Lemma~\ref{g:lem:aut}. This automorphism fixes all cells, so $\Delta(x)=\Delta(y)$, and the angles agree edge by edge. Choose $T$ that contains $\Delta(x)$. The signed angles of $T$ for $x$ are the angles of $x$ on $\mathcal G_0\cup\Delta(x)$, and zero on the other diagonals, and the same holds for $y$. Hence $\Psi_T(x)=\Psi_T(y)$ and $x=y$.

So $\Phi$ is continuous and locally injective. Its target is a manifold, since $\mathcal A_n$ is homeomorphic to $\mathcal F_n$, and it has the same dimension $12g-12+2n$ as $\cM_n$. By invariance of domain $\Phi$ is a local homeomorphism.

\emph{The spaces $\mathcal P(\mathcal G,\theta)$.} Let $x_0\in\mathcal P(\mathcal G,\theta)$, so $\mathcal G_0=\mathcal G$. Fix one triangulation $T$ and extend $\theta$ by $0$ to its diagonals. Let $x\in U$. If $x$ has data $(\mathcal G,\theta)$, then by the argument above $\theta^T(x)=\theta$. Conversely, let $\theta^T(x)=\theta$. Then the triangles in one face of $\mathcal G$ have the same circumdisk, on whose boundary all vertices of the face lie, so $x$ has no diagonals, and its data are $(\mathcal G,\theta)$. Hence $\mathcal P(\mathcal G,\theta)\cap U=\{x\in U:\theta^T(x)=\theta\}$. Since $\Psi_T$ is a diffeomorphism onto an open set, this is a smooth submanifold which is mapped diffeomorphically onto an open subset of $\operatorname{Teich}(S)$ by $c$. The smooth structure is induced from $\cM_n$ and does not depend on $T$.
\end{proof}

\subsection{Bounded bending and properness}\label{g:sec:bend}
Let $h_\si\in\operatorname{Teich}(S)$ be the metric and $\mu_\si\in\mathcal{ML}(S)$ the bending lamination of the pleated boundary $\bd_0E(\si)$. By a theorem of Thurston \cite{KT92} the grafting map $\mathrm{Gr}\colon\operatorname{Teich}(S)\times\mathcal{ML}(S)\to\mathcal C(S)$ is a homeomorphism with inverse $\si\mapsto(h_\si,\mu_\si)$. Let $\mathrm{gr}_\mu(h)$ be the conformal structure of $\mathrm{Gr}(h,\mu)$. By a theorem of Scannell and Wolf the map $\mathrm{gr}_\mu\colon\operatorname{Teich}(S)\to\operatorname{Teich}(S)$ is a homeomorphism for each fixed $\mu$ \cite[Theorem A]{SW02}. Both results are used here in the form stated in \cite[proof of Proposition 4.3]{SY18}. The following consequence is contained in the proofs of \cite[Proposition 4.3 and Lemma 4.4]{SY18}.

\begin{lemma}\label{g:lem:graft}
Let $A\subset\operatorname{Teich}(S)$ and $B\subset\mathcal{ML}(S)$ be compact. The set of all $\si\in\mathcal C(S)$ whose conformal structure lies in $A$ and whose bending lamination lies in $B$ is compact.
\end{lemma}
\begin{proof}
The map $(h,\mu)\mapsto(\mathrm{gr}_\mu(h),\mu)$ is a continuous bijection of $\operatorname{Teich}(S)\times\mathcal{ML}(S)\cong\R^{12g-12}$ onto itself, so it is a homeomorphism by invariance of domain. The set in question is the image of $A\times B$ under its inverse followed by $\mathrm{Gr}$.
\end{proof}

The next lemma is a version of the Roof Lemma of Bridgeman and Canary \cite[Lemma 4.1]{BC03}. We give a proof, since we need it for ends whose developing map is not injective. A round disk in $\tS$ is \emph{maximal} if it is not contained in a larger one. For a maximal disk $D$ with inverse branch $f$ let $D^\infty\subset\bd\dev(D)$ be the closed set of points at which $f$ does not extend, and let $C(D)=\conv_D(D^\infty)$ be the \emph{stratum} of $D$. We use the following facts \cite{KP}. Every round disk is contained in a maximal one, because an increasing union of round disks is a round disk. The set $D^\infty$ has at least two points, since otherwise $D$ could be enlarged. The strata of the maximal disks are pairwise disjoint and cover $\tS$. They correspond to the strata of the pleated surface $\bd_0\tE$, where a leaf with an atom corresponds to the strata of a pencil of disks. The bending measure of a geodesic arc in $\bd_0\tE$ is the limit of the sums of the angles between consecutive support planes under refinement of a subdivision.

For two different maximal disks $D,D'$ with $D\cap D'\neq\emptyset$ the circles $\bd\dev(D)$, $\bd\dev(D')$ meet in two points, since the disks are not nested and $\tS$ contains no sphere. Let $\angle(D,D')\in(0,\pi)$ be the exterior angle of the two planes. We put $\angle(D,D)=0$.

\begin{lemma}\label{g:lem:side}
Let $D\ne D'$ be maximal, $D\cap D'\neq\emptyset$, and let $l\subset C(D)$ be a complete geodesic of $D$ with endpoints $\zeta,\zeta'\in D^\infty$. Let $y\in C(D')$. Then $D'\sm D$ does not meet $l$, it is connected, and it lies on the same side of $l$ in $\tS$ as $y$. The arc $\dev(D')\cap\bd\dev(D)$ lies in the component of $\bd\dev(D)\sm\{\zeta,\zeta'\}$ on this side.
\end{lemma}
\begin{proof}
The curve $l$ is properly embedded in $\tS$, because the inverse branch does not extend at its ends. So it has two sides. If $\zeta$ or $\zeta'$ were in $\dev(D')$, the inverse branch on $D$ would extend there. Hence the arc $\dev(D')\cap\bd\dev(D)$ lies in one component $\beta$ of $\bd\dev(D)\sm\{\zeta,\zeta'\}$. The set $D'\sm D$ is connected, contains this arc and does not meet $l$. Hence it lies on the side of $l$ that corresponds to $\beta$.

The strata $C(D)$ and $C(D')$ are disjoint, so $C(D')$ lies on one side of $l$. Suppose first that $C(D')$ has an ideal point $\omega\in D'^\infty$ different from $\zeta,\zeta'$. We have $\omega\notin\dev(D)$. If $\omega$ is not on $\bd\dev(D)$, then the points of $C(D')$ near $\omega$ lie in $D'\sm D$. If $\omega\in\bd\dev(D)$, then $\omega$ is an endpoint of the arc $\dev(D')\cap\bd\dev(D)$ and lies in $\beta$, and near $\omega$ all points of $D'$ are on the side of $\beta$. In both cases $C(D')$ is on this side. Otherwise $C(D')$ is the geodesic of $D'$ with the endpoints $\zeta,\zeta'$. Then $D$ and $D'$ belong to the pencil of $\zeta,\zeta'$, and in the coordinate \eqref{eq:logcoord} we have $D=D^0$, $D'=D^\alpha$ with $0<|\alpha|<\pi$. The set $D'\sm D$ and the line $C(D')=\{y=\alpha\}$ are on the same side of $\{y=0\}$.
\end{proof}

\begin{lemma}\label{g:lem:roof}
Let $D_1,D_2$ be maximal disks with $D_1\cap D_2\ne\emptyset$, and let $y_i\in C(D_i)$, with image $r_i\in\bd_0\tE$. The bending measure of the geodesic arc from $r_1$ to $r_2$, measured from the support plane of $D_1$ to that of $D_2$, is at most $\angle(D_1,D_2)<\pi$.
\end{lemma}
\begin{proof}
The arc meets every stratum in a connected set. Let $D_1=B_0,B_1,\dots,B_m=D_2$ be the maximal disks for the points of a subdivision of the arc, in their order; at a leaf with an atom several disks of the pencil may occur, in the order of the angle. We omit repetitions. We may assume that $B_i\cap B_{i+1}\neq\emptyset$: the arc is compact, support planes at nearby points are close if the bending between them is small, and at the finitely many leaves with large atoms we insert disks of the pencil. If $i<k<j$, then $C(B_k)$ contains a geodesic $l$ with endpoints in $B_k^\infty$ which separates $C(B_i)$ from $C(B_j)$ in $\tS$: if $C(B_k)$ is a geodesic, take $l=C(B_k)$, and otherwise take the boundary leaf of $C(B_k)$ through which the arc enters. Here $C(B_j)$ and $C(B_k)\sm l$ are on the same side of $l$.

\emph{Step 1: $B_0\cap B_k\ne\emptyset$ for all $k$.} Let $0<k<m$ and let $l\subset C(B_k)$ separate $C(B_0)$ from $C(B_m)$. Suppose that $B_0\cap B_k=\emptyset$. Then $B_0$ does not meet $l$, so it lies on the side of $C(B_0)$. If $B_m\cap B_k=\emptyset$, then $B_m$ lies on the side of $C(B_m)$, and $B_0\cap B_m=\emptyset$, a contradiction. If $B_m\cap B_k\neq\emptyset$, then by Lemma~\ref{g:lem:side} the set $B_m\sm B_k$ is on the side of $C(B_m)$. It contains $B_0\cap B_m\neq\emptyset$, which is on the other side, a contradiction.

\emph{Step 2: $\angle(B_0,B_k)+\angle(B_k,B_{k+1})\le\angle(B_0,B_{k+1})$ for $0<k<m$.} Write $A=B_0$, $B=B_k$, $C=B_{k+1}$. By Step 1 these disks intersect pairwise. Let $l\subset C(B)$ with endpoints $\zeta,\zeta'$ separate $C(A)$ from $C(C)$. By Lemma~\ref{g:lem:side} the arcs $\dev(A)\cap\bd\dev(B)$ and $\dev(C)\cap\bd\dev(B)$ lie in different components of $\bd\dev(B)\sm\{\zeta,\zeta'\}$. So the lines $P_A\cap P_B$ and $P_C\cap P_B$ lie in different closed half-planes of $P_B$ bounded by the line $\zeta\zeta'$, and the parts of $P_B$ in $\dev(H_A)$ and in $\dev(H_C)$ are the half-planes beyond these lines. If both lines are equal to $\zeta\zeta'$, the three disks belong to one pencil. In the coordinate \eqref{eq:logcoord} we have $\dev(A)=D^{-a}$, $\dev(B)=D^0$, $\dev(C)=D^{c}$ with $a,c\in(0,\pi)$. If $a+c=\pi$, then $\dev(A)\cap\dev(C)=\emptyset$, but $A\cap C\ne\emptyset$. If $a+c>\pi$, then $\dev$ is injective on $A\cup B\cup C$, since the disks intersect pairwise, and its image is $\CP\sm\{\zeta,\zeta'\}$; this is excluded by the argument with the annulus below. Thus $a+c<\pi$, and the angles add up. Otherwise the two lines are disjoint in $\HH^3$, and the three planes have no common point in $\HH^3$. Since they intersect pairwise, they are orthogonal to a common plane, or they have a common ideal point. We consider the section with this plane, or with a horosphere at the common ideal point. The planes give three lines in $\HH^2$ or in $\R^2$, which intersect pairwise in different points and bound a triangle $T$. By the position of the half-planes in $P_B$ the side of $T$ on $P_B$ is outside $\dev(H_A)$ and $\dev(H_C)$. Therefore $T$ is outside these two half-spaces, and its angle at the corner on $P_A\cap P_C$ is $\pi-\angle(A,C)$.

We claim that $T\subset\dev(H_B)$. Otherwise $\dev(H_A)$, $\dev(H_B)$ and $\dev(H_C)$ have no common point, and the union of the disks $\dev(A),\dev(B),\dev(C)$ is an annulus whose complement has two components, one containing $\zeta$ and the other $\zeta'$. Since the disks intersect pairwise in $\tS$, the map $\dev$ is injective on $A\cup B\cup C$. A core curve of this annulus bounds a closed disk $Q$ in $\tS$. As in the proof of Lemma~\ref{g:lem:inter} below, $\dev$ maps $Q$ homeomorphically onto one of the two closed disks bounded by the image of the core curve. This disk contains $\zeta$ or $\zeta'$. The inverse branches on the annulus and on $\dev(Q)$ agree near the core curve, and hence on the intersection of the annulus with the interior of $\dev(Q)$, which is connected. So the inverse branch on $B$ extends at $\zeta$ or $\zeta'$, a contradiction.

Hence the angles of $T$ on $P_A\cap P_B$ and $P_B\cap P_C$ are $\angle(A,B)$ and $\angle(B,C)$. The sum of the angles of $T$ is at most $\pi$, which is the assertion.

By induction, $\sum_{i<m}\angle(B_i,B_{i+1})\le\angle(B_0,B_m)$. Under refinement the left side converges to the bending measure of the arc.
\end{proof}

\begin{lemma}\label{g:lem:bend}
Let $\mathcal G$ be a decomposition of $S$. There is a compact set $B\subset\mathcal{ML}(S)$ that contains the bending laminations $\mu_\si$ of all pairs $(\si,V)$ in $\cM_n$ whose decomposition is isotopic to $\mathcal G$, for all values of the angles.
\end{lemma}
For the laminations of one admissible pair this is \cite[Lemma 4.1]{SY18}. The proof given there also shows that the bound depends only on the decomposition.
\begin{proof}
Choose a closed path $\gamma$ in $\mathcal G^*$ which is filling in $S$, and let $N$ be the number of its edges. For every face $F$ of $X$ choose a maximal disk $M_F\supset D(F)$ and a point $y_F\in C(M_F)$, equivariantly under $\Ga$. If $F$ and $G$ are adjacent, then $D(F)\cap D(G)\ne\emptyset$, so $M_F\cap M_G\neq\emptyset$. By Lemma~\ref{g:lem:roof} the bending measure of the geodesic arc in $\bd_0\tE$ from the image of $y_F$ to that of $y_G$, measured from the support plane of $M_F$ to that of $M_G$, is at most $\pi$. The arcs for the $N$ edges of $\gamma$ form a closed curve in the class of $\gamma$, because each of them is homotopic to the retraction of a path in the simply connected set $M_F\cup M_G$, which also contains the corresponding step of $\gamma$. At each corner the same support plane is used for both arcs. Hence
\[
 i(\gamma,\mu_\si)\le N\pi .
\]
The number $N$ depends only on $\mathcal G$ and $\gamma$. Since $\gamma$ is filling, the set of all $\mu\in\mathcal{ML}(S)$ with $i(\gamma,\mu)\le N\pi$ is compact \cite[Proposition 4]{Bon88}.
\end{proof}

\begin{proposition}\label{g:prop:proper}
The map $\Phi\colon\cM_n\to\operatorname{Teich}(S)\times\mathcal A_n$ is proper.
\end{proposition}
\begin{proof}
Let $x_j=(\si_j,V_j)\in\cM_n$ be such that the conformal structures $c_j$ converge to $c$ and the data $a_j$ converge to $a_\infty$ in $\mathcal A_n$. By Lemma~\ref{g:lem:top} the data converge combinatorially. So finitely many decompositions $\mathcal G$ occur for large $j$. By Lemma~\ref{g:lem:bend} the bending laminations of $\si_j$ lie in a compact set, and by Lemma~\ref{g:lem:graft} the structures $\si_j$ lie in a compact subset of $\mathcal C(S)$. We pass to a subsequence with $\si_j\to\si_\infty$. By Proposition~\ref{g:prop:limit} a further subsequence of $x_j$ converges in $\cM_n$.
\end{proof}

\begin{corollary}\label{g:cor:sheets}
The map $\Phi$ is a covering with a finite number $N_S(n)\ge1$ of sheets. For every $a=(\mathcal G,\theta)\in\mathcal A_n$ the map $\mathcal P(\mathcal G,\theta)\to\operatorname{Teich}(S)$ is a covering with $N_S(n)$ sheets.
\end{corollary}
\begin{proof}
A proper local homeomorphism onto a connected manifold is a finite covering. The target of $\Phi$ is connected, since $\mathcal F_n$ is connected. The image of $\Phi$ is open and closed, and nonempty because $\mathcal F_n\subset\cM_n$. The second statement is the restriction to $\operatorname{Teich}(S)\times\{a\}$.
\end{proof}

\section{The number of sheets}\label{g:sec:sheets}

\subsection{Finite coverings}

\begin{lemma}\label{g:lem:cover}
If $S'\to S$ is a covering of degree $d$, then $N_S(m)\le N_{S'}(dm)$ for all $m\ge1$.
\end{lemma}
\begin{proof}
Fix a Riemann surface $(S,c)$ and $a\in\mathcal A_m$. Let $x_1,\dots,x_N$, $N=N_S(m)$, be the different pairs $(\si_i,V_i)$ over $(c,a)$. We represent them by projective structures $\si_i$ on the same Riemann surface $(S,c)$. The preimages $(\si_i',V_i')$ on $S'$ are Delaunay, because the sets $X$ and the round disks in $\tS$ are the same. They all have the conformal structure $c'$ lifted from $c$ and the data $a'$ lifted from $a$. Suppose that $(\si_1',V_1')$ and $(\si_2',V_2')$ represent the same point. Then there is a projective isomorphism between them that is isotopic to the identity of $S'$. It is a conformal automorphism of $(S',c')$ isotopic to the identity, so it is the identity. Hence $\si_1'=\si_2'$ and $V_1'=V_2'$, and therefore $\si_1=\si_2$ and $V_1=V_2$. So there are at least $N$ points over $(c',a')$.
\end{proof}

\subsection{Insertion of a point into a triangle}
Insertion of points into Delaunay triangulations of surfaces with a fixed projective structure is studied from an algorithmic point of view in \cite{DPP}. We need a version that depends only on the angles.

\begin{lemma}\label{g:lem:insert}
$N_S(m)\le N_S(m+1)$ for all $m\ge3$.
\end{lemma}
\begin{proof}
\emph{Choice of the data.} Fix a hyperbolic metric $h$ on $S$, a point $o$ and $m-3$ further points. For small $r>0$ let $V$ consist of the further points and of the corners $v_1,v_2,v_3$ of an equilateral triangle with centre $o$ and circumradius $r$. All points of $X$ except the three corners near a lift of $o$ have distance at least $\rho_1$ from this lift, where $\rho_1>0$ does not depend on $r$. So for small $r$ the triangle is a face $F$ of $(h,V)$, whose disk is the metric disk with centre $o$ and radius $r$. Let $e_1,e_2,e_3$ be its sides, with $e_i$ opposite to $v_i$, and let $G_i$ be the face across $e_i$. We claim that $\theta(e_i)>\pi/3$ for small $r$. We rescale by $1/r$ around $o$. The closed disk of $G_i$ contains the endpoints of $e_i$, not $v_i$ in its interior, and it contains a vertex whose rescaled distance from $o$ tends to $\infty$. Hence the rescaled disks converge to the half-plane beyond the line through $e_i$. The angle between this half-plane and the disk of $F$, in the sense of \eqref{g:eq:pencil}, is $\pi-\pi/3$, since the interior angle of the triangle at $v_i$ is $\pi/3$. This proves the claim. We fix such an $r$ and denote the data of $(h,V)$ by $a=(\mathcal G,\theta)\in\mathcal A_m$. We put $\alpha_i=\pi/3$, so
\begin{equation}\label{g:eq:alpha}
 0<\alpha_i<\theta(e_i),\qquad \alpha_1+\alpha_2+\alpha_3=\pi .
\end{equation}

\emph{Insertion.} Let $x=(\si,V_x)\in\cM_m$ be any pair with data $a$, with preimage $X$ of $V_x$. Fix a lift of $F$, which we denote again by $F$, with vertices $v_i\in X$. There is a unique point $p\in D(F)$ such that in a developing coordinate $w$ with $w(p)=\infty$ the points $w(v_1),w(v_2),w(v_3)$ are the corners of a Euclidean triangle $\pi(F)$ with the angle $\alpha_i$ at $w(v_i)$. Indeed the triangle is determined up to similarity, and the exterior of its circumdisk is the image of $D(F)$. Let $H_i$ be the open half-plane beyond the side $w(e_i)$ of $\pi(F)$, and let $D_i$ be the round disk through $p$ and the endpoints of $e_i$ with $w(D_i)=H_i$. We now show that $D_i$ is defined and lies in the strip of $e_i$. Use \eqref{g:eq:pencil} for $e_i$ with adjacent faces $F$ and $G_i$. The angle between the circle $\bd B_F$ and the line through $w(e_i)$ is the inscribed angle $\alpha_i$ over the chord $w(e_i)$. Hence the disk in question is
\begin{equation}\label{g:eq:Di}
 D_i=D^{\beta_i},\qquad\beta_i=\alpha_+-\alpha_i\in(\alpha_-,\alpha_+) .
\end{equation}
By \eqref{g:eq:union} we have $D_i\subset D(F)\cup D(G_i)$. The open rays $y=\beta_i\pm\pi/2$ also lie in $D(F)\cup D(G_i)$, so $\overline{D_i}\cap X$ consists of the two endpoints of $e_i$. The point $p$ lies in $D(F)$ and on one of these rays. Since $\beta_i-\pi/2<\alpha_+-\pi/2$, it lies on $y=\beta_i+\pi/2>\alpha_-+\pi/2$. Hence
\begin{equation}\label{g:eq:notG}
 p\notin\overline{D(G_i)}\qquad(i=1,2,3).
\end{equation}

\emph{Position of $p$.} We claim that $p\notin\overline{D(F')}$ for every face $F'\ne F$ of $X$. If $p\in D(F')$, then $F,F'\in R_p$, and by Lemma~\ref{g:lem:key}(a) some $G_i$ is in $R_p$, in contradiction to \eqref{g:eq:notG}. If $p\in\bd D(F')$, choose a point $q\in D(F')\cap D(F)$ near $p$ that lies in no $\overline{D(G_i)}$. Then $F,F'\in R_q$, but no neighbour of $F$ is in $R_q$, which contradicts Lemma~\ref{g:lem:key}(a) for $q$.

It follows that $\ga p\notin\overline{D(F)}$ for $\ga\in\Ga$, $\ga\ne1$, since the stabilizer of $F$ is trivial. The faces $G_i$ are not translates of $F$. Indeed, if $G_i=\ga F$, then $\ga F$ and $F$ have a common vertex. The vertices of $F$ represent three different points of $V_x$, because this is so for the data $a$. So $\ga$ fixes this vertex, $\ga=1$ and $G_i=F$, a contradiction. Hence $\ga p\notin\overline{D(G_i)}$ for all $\ga\in\Ga$, and
\begin{equation}\label{g:eq:DiX}
 \overline{D_i}\cap(X\cup\Ga p)=\{p,\ \text{the endpoints of }e_i\}.
\end{equation}

\emph{The new pair is Delaunay.} Let $V_x^+$ be $V_x$ together with the image of $p$, and let $X^+=X\cup\Ga p$. Let $\mathcal D$ consist of the $\Ga$-translates of the following disks: the disks $D(F')$, where $F'$ is a face of $X$ that is not a translate of $F$; the disks of the strips of the edges of $X$ that are not sides of a translate of $F$; the disks $D_1,D_2,D_3$; the disks $D^\alpha$, $\alpha\in[\alpha_-,\beta_i]$, in the strip of $e_i$; and for each vertex $v_l$ the disks of the pencil through $p$ and $v_l$ which in the coordinate $w$ are the half-planes that miss $\pi(F)$ and have $w(v_l)$ on the boundary. Each of these disks lies in the union of two disks among the $D(F')$ and the $D_i$, or is one of them. So all are empty for $X^+$ by the previous paragraph and \eqref{g:eq:DiX}. They are relatively compact, and condition (b) of Lemma~\ref{g:lem:crit} holds, since there are finitely many faces modulo $\Ga$.

For condition (a) we compare the tilings. Let $Q$ be the union of the face $F$ and of the parts $\{\beta_i\le y\le\alpha_+\}$ of the strips of $e_1,e_2,e_3$. It is contained in $D(F)\cup\{v_1,v_2,v_3\}$, because $\alpha_i=\pi/3<\pi/2$. It contains $p$, and it is bounded by the geodesics $y=\beta_i$ of $D_i$ between the endpoints of $e_i$. In the coordinate $w$ the geodesic $y=\beta_i$ is the semicircle in $H_i$ over the segment $w(e_i)$. So $w(Q)$ is the closed exterior of the region $\pi(F)$ enlarged by the three half-disks over its sides. It is divided into the three ideal triangles, one in each $D_i$, with the vertices $p$ and the endpoints of $e_i$, and the three sectors at the points $w(v_l)$ between the normals of the two adjacent sides. The triangle in $H_i$ is bounded by the semicircle and by the two lines orthogonal to $w(e_i)$ at its endpoints. A point of the sector at $w(v_l)$ lies on the geodesic from $p$ to $v_l$ of a half-plane that misses $\pi(F)$. Outside the translates of $Q$ the tiling of $X$ is unchanged. Every point of $\tS\sm X^+$ therefore satisfies (a), and $V_x^+$ is Delaunay by Lemma~\ref{g:lem:crit}.

By Remark~\ref{g:rem:crit} the faces of $X^+$ are the faces of $X$ that are not translates of $F$, and the translates of the three triangles with vertex $p$. The new angles are
\[
 \theta(e_i)-\alpha_i\ \text{ at }e_i,\qquad \pi-\alpha_l\ \text{ at the edge }pv_l,\qquad\text{and }\theta(e)\text{ at the other edges},
\]
by \eqref{g:eq:Di} and since $\pi-\alpha_l$ is the exterior angle of $\pi(F)$ at $w(v_l)$. So the data $a^+$ of $x^+=(\si,V_x^+)$ depend only on $a$ and the $\alpha_i$, and not on $x$. The conformal structure of $x^+$ is that of $x$.

\emph{Injectivity.} Suppose that $x_1^+=x_2^+$ in $\cM_{m+1}$. The projective isomorphism between them induces an isotopy class of isomorphisms of the decomposition of $a^+$ which contains the identity. By Lemma~\ref{g:lem:aut} it carries the inserted point of $x_1^+$ to that of $x_2^+$. So it carries $V_{x_1}$ to $V_{x_2}$, and $x_1=x_2$. Fix $c\in\operatorname{Teich}(S)$. We have found $N_S(m)$ different points of $\cM_{m+1}$ over $(c,a^+)$.
\end{proof}

\subsection{Packings and right-angled patterns}

\begin{lemma}\label{g:lem:pack}
Let $\tau$ be a cell decomposition of $S$ with all degrees at least $3$ and all faces with at least three sides. The map that sends a circle packing with nerve $\tau$ to its set of points of tangency is a homeomorphism from $\mathcal P_\tau$ onto the space $\mathcal P(m(\tau),\pi/2)$ of all Delaunay pairs with data $(m(\tau),\pi/2)$. It does not change the projective structure.
\end{lemma}
\begin{proof}
\emph{From packings to patterns.} This is \cite[Example 1.8 and Remark 2.2]{SY18}; we check it with Lemma~\ref{g:lem:crit}. Let $D_v$ be the disks of a packing, $D_I$ the dual disks, and let $X$ be the set of points of tangency in $\tS$. The disks $D_v$ are empty. The set $D_I\sm\bigcup_v D_v$ is the closure of $I$ in $D_I$, and its boundary in $D_I$ consists of open arcs of the disks $D_v$ around $I$. A second disk of the packing cannot touch such an arc, because it would meet $I$. Hence $D_I$ is empty as well. Let $p,q$ be consecutive points of $X$ on $\bd D_v$, and let $I$ be the interstice on the other side of the arc between them. In the coordinate \eqref{eq:logcoord} for $p,q$ we have $D_v=D^0$ and $D_I=D^{\pi/2}$, after a normalization, because the circles are orthogonal. The arc is the ray $y=\pi/2$, which is the geodesic of $D_I$ from $p$ to $q$. So the part of $D_v$ beyond its geodesic from $p$ to $q$, together with the arc, is the sector $0<y\le\pi/2$, which is filled by the geodesics of the disks $D^\alpha\subset D_v\cup D_I$, $0<\alpha\le\pi/2$. It follows that the polygons $\conv_{D_v}(\overline{D_v}\cap X)$, the closures of the interstices $I=\operatorname{int}\conv_{D_I}(\overline{D_I}\cap X)$, and these sectors cover $\tS\sm X$. Lemma~\ref{g:lem:crit} shows that $X$ is the lift of a Delaunay set $V$. By Remark~\ref{g:rem:crit} its faces are given by the disks $D_v$ and $D_I$, its decomposition is $m(\tau)$, and all angles are $\pi/2$.

\emph{From patterns to packings.} Compare \cite[Remark 2.1]{SY18}. Let $(\si,V)$ have the data $(m(\tau),\pi/2)$. For a vertex $v$ and a face $t$ of $\widetilde\tau$ let $D_v$ and $D_t$ be the corresponding face disks. By Lemma~\ref{g:lem:key}(b) at most one edge is interior for a given point $x$, so by (a) the set $R_x$ has at most two elements, and if it has two, they are adjacent, hence of different type. So the disks $D_v$ are pairwise disjoint, and the disks $D_t$ are pairwise disjoint. Moreover, if $D_v\cap D_t\neq\emptyset$, then $v$ is a vertex of $t$, and the circles are orthogonal. A point $p\in X$ is a vertex of $m(\widetilde\tau)$ of degree $4$ with all angles $\pi/2$. By Lemma~\ref{lem:polygon} the polygon $D_p(X)$ is a rectangle. Thus the two disks $D_v,D_{v'}$ at $p$, which correspond to opposite sides, are tangent at $p$, and $v,v'$ are the endpoints of the edge of $\widetilde\tau$ that contains $p$.

We show that $\overline{D_v}\cap\overline{D_{v'}}\subset X$ for $v\neq v'$. Let $q$ be a point of this intersection with $q\notin X$. Then $q$ lies on an open arc of $\bd D_v$ between two consecutive vertices $p,p'$ of the face of $v$. By \eqref{g:eq:pencil} this arc is contained in the disk $D_t$ of the adjacent face. Since $q\in\overline{D_{v'}}$, the disk $D_{v'}$ meets $D_t$, so it is also orthogonal to $D_t$. In the hyperbolic metric of $D_t$ the sets $\bd D_v\cap D_t$ and $\bd D_{v'}\cap D_t$ are geodesics through $q$. The disks $D_v$ and $D_{v'}$ are disjoint, so these geodesics coincide, and $D_v,D_{v'}$ contain the two half-planes of $D_t$ bounded by this geodesic. Then the open arcs of $\bd D_t$ on both sides lie in $D_v\cup D_{v'}$, and $D_t$ has only the two vertices $p,p'$. This is a contradiction.

The disks $D_v$ and $D_t$ cover $\tS\sm X$. So every point outside $\bigcup_v\overline{D_v}$ lies in exactly one $D_t$. If $t$ has $k$ vertices, the $k$ adjacent disks $D_v$ cut off from $D_t$ the half-planes beyond the sides of the ideal polygon $\conv_{D_t}(\overline{D_t}\cap X)$, and no other $\overline{D_v}$ meets $D_t$. Hence the interstices are the interiors of these polygons, with dual disks $D_t$. Therefore the $D_v$ form a circle packing with nerve $\tau$, whose set of points of tangency is $X$. The two constructions are inverse to each other.

\emph{Continuity.} In one direction the points of tangency depend continuously on the structure and on the disks. In the other direction the face disks $D_v$ depend continuously on $(\si,V)\in\mathcal P(m(\tau),\pi/2)$, since the combinatorics is fixed and each disk is determined by three of its vertices.
\end{proof}

\begin{lemma}\label{g:lem:inter}
Let $D_1,D_2,D_3$ be pairwise tangent disjoint round disks in $\tS$ and let $Q\subset\tS$ be a closed disk whose boundary consists of the three arcs of the $D_i$ between the points of tangency, and whose interior is disjoint from the $D_i$. Then $\dev$ maps $Q$ homeomorphically onto one of the two closed regions bounded by the three circles $\bd\dev(D_i)$. There is exactly one round disk in $Q$ that is tangent to all three disks.
\end{lemma}
\begin{proof}
The map $\dev$ is injective on each $\overline{D_i}$, so it sends $\bd Q$ homeomorphically to a Jordan curve $J$ formed by arcs of the three mutually tangent circles. Along these arcs the interior of $Q$ and the disks $D_i$ lie on different sides. Hence near $J$ the image of the interior of $Q$ lies in one component $U$ of $\CP\sm J$, the one that does not contain the disks $\dev(D_i)$ near their arcs. Glue to $Q$ along $\bd Q$ a copy of the closure of the other component. We get a sphere with a local homeomorphism to $\CP$. This is a covering, hence a homeomorphism. So $\dev$ is injective on $Q$ and maps it onto $\overline U$. At a point of tangency of $D_i$ and $D_j$ the set $Q$ is disjoint from both open disks, so the two arcs of $J$ leave this point on the same side. Hence $U$ is one of the two regions between the three circles. After a M\"obius map the three circles are two parallel lines and a circle between them that touches both, and the statement on the inscribed disk is clear.
\end{proof}

\subsection{Packings by one disk}

\begin{proposition}\label{g:prop:one}
$N_S(6g-3+3k)=1$ for all $k\ge0$.
\end{proposition}
\begin{proof}
Let $\tau_0$ be a triangulation of $S$ with exactly one vertex, for example the triangulation of a $4g$-gon with sides identified in the usual way by diagonals from one corner. It has $6g-3$ edges, and its $1$-skeleton lifts to a simple graph \cite{KMT03}. For triangulated nerves the packings of \cite{KMT03} are those of Section~\ref{g:sec:packdef}. Indeed, by Lemma~\ref{g:lem:inter} the interstices develop onto the regions between three mutually tangent circles, and the circle through the three points of tangency is orthogonal to these circles. The dual disk is embedded in $\tS$, because it is covered by the interstice and by parts of the three disks, on which the inverse branches fit together. Kojima, Mizushima and Tan introduce the space $\mathcal C_{\tau_0}$ of cross ratio parameters, a subset of $\R^{6g-3}$. We use two statements of \cite{KMT03}, with the numbering of the version arXiv:math/0111214.
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item Packings with nerve $\tau_0$, up to projective isomorphisms isotopic to the identity, correspond bijectively to the points of $\mathcal C_{\tau_0}$ \cite[Lemma 2.17]{KMT03}.
\item The space $\mathcal C_{\tau_0}$ is homeomorphic to $\R^{6g-6}$ \cite[Main Theorem (i), Lemma 4.7]{KMT03}.
\end{enumerate}
In (K1) the surface is marked, and the nerve is $\tau_0$ up to isotopy of $S$. This is the marking used in the definition of $\mathcal P_{\tau_0}$ in Section~\ref{g:sec:packdef}. Since $S$ is closed, it makes no difference whether isotopic or homotopic to the identity is required. By (K1) and (K2) the packings with nerve $\tau_0$ are the images of the parameters in a nonempty connected space.

\emph{The map $\mathcal C_{\tau_0}\to\cM_{6g-3}$ that sends a parameter to the points of tangency is continuous.} Normalize the developing map on one fixed interstice. The developed position of any other lifted interstice is obtained from it by a finite product of matrices in $\mathrm{PSL}_2(\C)$ that depend continuously on the parameter. So for each label the developed disks $\dev(D_v)$, $\dev(D_t)$ and the developed points of tangency depend continuously on the parameter, and so does the holonomy. Consider the tiling of $\tS$ by the faces and strips of the pattern of Lemma~\ref{g:lem:pack}. Its combinatorics is fixed. Each tile is embedded by $\dev$, and its image is bounded by circular arcs that depend continuously on the parameter. Hence, if parameters converge, there are $\Ga$-equivariant homeomorphisms between the universal covers which map tiles to tiles and are such that the developing maps, composed with them, converge uniformly on compact sets. This means convergence in $\mathcal C(S)$, and the points of tangency converge as well.

By Lemma~\ref{g:lem:pack} the image of this map is $\mathcal P(m(\tau_0),\pi/2)$. So this space is nonempty and connected. Its data are admissible by Lemma~\ref{g:lem:nec}, and they have $6g-3$ vertices. By Corollary~\ref{g:cor:sheets} it is a connected covering of the simply connected space $\operatorname{Teich}(S)$ with $N_S(6g-3)$ sheets. Hence $N_S(6g-3)=1$.

Let $\tau_k$ arise from $\tau_{k-1}$ by placing a new vertex in one triangle and joining it to the three corners. Then $\tau_k$ has $6g-3+3k$ edges, and all its degrees are at least $3$. This is the insertion of \cite[Lemma 9.2]{LX}. We show by induction that for every conformal structure $c$ there is exactly one packing with nerve $\tau_k$ on a projective structure over $c$. For $k=0$ this has been shown. Given a packing with nerve $\tau_{k-1}$, insert the unique disk of Lemma~\ref{g:lem:inter} into the closure of the interstice of the chosen triangle, and do this equivariantly. We get a packing with nerve $\tau_k$ on the same structure. Conversely, let a packing with nerve $\tau_k$ be given and delete the disk of the new vertex. The union of this closed disk and of the three adjacent closed interstices is a closed disk $Q$ as in Lemma~\ref{g:lem:inter}, bounded by arcs of the three neighbouring disks, which are pairwise tangent. By the lemma it is a triangular interstice, and the deleted disk is the unique inscribed one. So the two operations are inverse to each other, and they do not change the projective structure. This proves the assertion on $\tau_k$. By Lemma~\ref{g:lem:pack} the space $\mathcal P(m(\tau_k),\pi/2)$ is nonempty and has exactly one point over each $c$. By Lemma~\ref{g:lem:nec} its data are admissible, with $6g-3+3k$ vertices, and Corollary~\ref{g:cor:sheets} gives $N_S(6g-3+3k)=1$.
\end{proof}

\section{Conclusion of the proof}\label{g:sec:end}

\begin{proof}[Proof of Theorems~\ref{g:thm:main} and \ref{g:thm:all}]
We show that $N_S(n)=1$ for every closed oriented surface $S$ of genus $g\ge2$ and every $n\ge1$. Let $n\ge3$, and choose $k$ with $6g-3+3k\ge n$. By Lemma~\ref{g:lem:insert} and Proposition~\ref{g:prop:one},
\[
 1\le N_S(n)\le N_S(6g-3+3k)=1 .
\]
Let $n\in\{1,2\}$. The surface $S$ has a connected covering $S'$ of degree $3$, whose genus is $3g-2\ge2$. By Lemma~\ref{g:lem:cover} and the first case for $S'$ we have $1\le N_S(n)\le N_{S'}(3n)=1$.

By Corollary~\ref{g:cor:sheets} the map $\Phi$ is a covering with one sheet, so it is a homeomorphism. This is Theorem~\ref{g:thm:all}; the second form follows, because $\beta$ is a homeomorphism by the definition of the topology of $\mathcal A_n$. For every admissible $(\mathcal G,\theta)$ the map $\mathcal P(\mathcal G,\theta)\to\operatorname{Teich}(S)$ is a bijection by the same corollary. By Proposition~\ref{g:prop:local} the space $\mathcal P(\mathcal G,\theta)$ is a smooth submanifold of dimension $6g-6$ and the map is a local diffeomorphism. Hence it is a diffeomorphism, and Theorem~\ref{g:thm:main} is proved.
\end{proof}

\part{Prescribed induced metric}\label{p:two}

\section{The hull of an arbitrary finite set}\label{m:sec:start}

We keep the notation of Sections~\ref{l:sec:local} to~\ref{l:sec:last}. The set $V$ is no longer assumed to be Delaunay.

\subsection{The space of pairs}\label{m:sec:space}
Fix $V_0=\{v_1,\dots,v_n\}\subset S$ with $n\ge1$. Let $\mathcal C(S)$ be the space of marked projective structures on $S$. It is a complex manifold, and the map $\mathcal C(S)\to\operatorname{Teich}(S)$ to the underlying conformal structure is a holomorphic affine bundle with fibre $\C^{3g-3}$. Let $p\colon\operatorname{Teich}(S,V_0)\to\operatorname{Teich}(S)$ be the map that forgets the marked points. We define
\[
 \mathcal X=\mathcal C(S)\times_{\operatorname{Teich}(S)}\operatorname{Teich}(S,V_0).
\]
A point of $\mathcal X$ is a pair $(\si,V)$ of a marked projective structure and an ordered set $V$ of $n$ distinct points, with a homeomorphism $(S,V_0)\to(S,V)$ which is isotopic to the marking of $\si$ when the points are forgotten, up to isotopy relative to $V_0$. Since $\operatorname{Teich}(S,V_0)$ is a cell of dimension $6g-6+2n$, the space $\mathcal X$ is a cell of dimension $12g-12+2n$. This is also the dimension of $\operatorname{Teich}(S)\times\operatorname{Teich}(S,V_0)$.

\begin{remark}\label{m:rem:braid}
Let $\mathcal{PB}$ be the kernel of $\mathrm{PMod}(S,V_0)\to\mathrm{Mod}(S)$, the group of pure braids. It acts on $\mathcal X$ and on $\operatorname{Teich}(S,V_0)$, and trivially on $\mathcal C(S)$ and $\operatorname{Teich}(S)$. The space $\mathcal X$ is a covering of the space of pairs $(\si,V)$ without the relative marking, with group $\mathcal{PB}$. All maps below are equivariant under $\mathcal{PB}$. We work on $\mathcal X$ and not on the quotient, because the metric $h$ is prescribed as a point of $\operatorname{Teich}(S,V_0)$, and because the degree is computed between cells.
\end{remark}

Near a point of $\mathcal X$ we may represent the pairs $x=(\si_x,V_x)$ by projective structures on $S$ for which the marked set is $V_0$. Thus for a small ball $Q\subset\mathcal X$ there are developing maps $\dev_x\colon\tS\to\CP$, $x\in Q$, smooth in $(x,y)$ and equivariant under holonomies $\hol_x$ that depend smoothly on $x$. They are orientation preserving local diffeomorphisms for a fixed smooth structure on $\tS$. We write $X\subset\tS$ for the preimage of $V_0$.

\subsection{Admissible disks}
For Section~\ref{m:sec:degree} we need a more general family of hulls. Let $\si$ be a projective structure on $S$ and let $V=(v_1,\dots,v_n)$ be points of $S$, not necessarily distinct. The nearest point retraction $\tE\to\bd_0\tE$ gives for every $v\in\tS$ a geodesic ray in $\tE$ which starts orthogonally at a point of $\bd_0\tE$ and ends at $v$. For $0\le t<\infty$ let $v(t)$ be its point at distance $t$ from $\bd_0\tE$, and put $v(\infty)=v$. We call $\xi=(\si,V,t)$, $t\in[0,\infty]$, a \emph{configuration}. A round disk $D\subset\tS$ is \emph{admissible for $\xi$} if $v(t)\notin H_D$ for every lift $v$ of a point of $V$; for $t=\infty$ this means that $D$ is empty. Let $\mathfrak D_\xi$ be the set of admissible disks, and
\[
 W_\xi=\bigcup_{D\in\mathfrak D_\xi}H_D\subset\tE,\qquad \tS_\xi=\bigcup_{D\in\mathfrak D_\xi}D .
\]
Sufficiently small round disks at a point $y$ are admissible, except when $t=\infty$ and $y\in X$. Hence $\tS_\xi=\tS$ for $t<\infty$, and $\tS_\xi=\tS\sm X$ for $t=\infty$. For $t=0$ all disks are admissible and $W_\xi=\tE$.

For a round disk $D$, $y\in D$ and $s\ge0$ let $p^s_D(y)$ be the point at distance $s$ from $P_D$ on the ray in the closure of $H_D$ that is orthogonal to $P_D$ and ends at $y$. The map $p_D^0$ is an isometry from $(D,\rho_D)$ to $P_D$. The number $\rho_D(y)$ in a fixed coordinate is a decreasing function of the largest horoball in $H_D$ centred at $y$, and this horoball touches $P_D$ at $p^0_D(y)$.

For $q\in W_\xi$ let $\mathfrak D_q=\{D\in\mathfrak D_\xi:q\in H_D\}$, and for $q\in\tS_\xi$ let $\mathfrak D_q=\{D\in\mathfrak D_\xi:q\in D\}$. Any two members of $\mathfrak D_q$ intersect, and the inverse branches of $\dev$ on them agree on the intersection. The same holds for the half-spaces. So $\dev$ is injective on $U_q=\bigcup_{\mathfrak D_q}D$ and on $\bigcup_{\mathfrak D_q}H_D$. Let
\[
 C_q=\CP\sm\dev(U_q),\qquad K_q=\HH^3\sm\bigcup_{D\in\mathfrak D_q}\dev(H_D).
\]
The set $K_q$ is closed and convex. The set $C_q$ has at least two points, since the hyperbolic surface $\tS$ contains no copy of $\C$. A geodesic with endpoints in $C_q$ lies in $K_q$, so $K_q\ne\emptyset$.

\begin{lemma}\label{m:lem:halfspace}
Let $H\subset\HH^3$ be an open half-space with $H\cap K_q=\emptyset$. Then $H=\dev(H_D)$ for some $D\in\mathfrak D_\xi$ with $D\subset U_q$.
\end{lemma}
\begin{proof}
Let $D'$ be the open disk at infinity of $H$. If $\zeta\in D'\cap C_q$, choose $\zeta'\in C_q$ different from $\zeta$. The geodesic $\zeta\zeta'$ lies in $K_q$ and enters $H$, a contradiction. So $D'\subset\dev(U_q)$ lifts to a round disk $D\subset U_q$, and $H_D$ is the lift of $H$ to $\bigcup_{\mathfrak D_q}H_{D''}$. This union contains no point $v(t)$, and for $t=\infty$ the set $U_q$ contains no point of $X$. Hence $D$ is admissible.
\end{proof}

\begin{lemma}\label{m:lem:disk}
For every $y\in\tS_\xi$ there is exactly one disk $D=D_\xi(y)\in\mathfrak D_\xi$, $y\in D$, for which $\rho_D(y)$ is minimal. Put $p^s_\xi(y)=p^s_{D_\xi(y)}(y)$ and $\kappa_\xi=p^0_\xi$. No admissible half-space contains $\kappa_\xi(y)$. Conversely, if $D\in\mathfrak D_\xi$, $y\in D$ and no admissible half-space of a disk containing $y$ contains $p^0_D(y)$, then $D=D_\xi(y)$.
\end{lemma}
Here $\kappa_\xi(y)$ is a point of $\tE\cup\bd_0\tE$. We use the same symbol for its image in $\HH^3$. For $t=0$ we have $v(s)=p^s_{(\si,V,0)}(v)$.
\begin{proof}
By Lemma~\ref{lem:limits} a minimizer exists, because the densities converge; a limit of admissible disks is admissible, because $H_D$ is open and, by Lemma~\ref{lem:limits}(a), every point of the limit half-space lies in the approximating ones. Let $B$ be the largest open horoball centred at $\dev(y)$ that is disjoint from $K_y$. It exists since $K_y\neq\emptyset$ and $K_y$ stays away from $\dev(y)$. Its closure meets $K_y$ in exactly one point $a$, because horoballs are strictly convex. The plane tangent to $B$ at $a$ separates $B$ from $K_y$. By Lemma~\ref{m:lem:halfspace} it bounds an admissible half-space $H_D$ with $y\in D$. If $D'\in\mathfrak D_y$, then $a\notin H_{D'}$, so the largest horoball in $H_{D'}$ centred at $y$ is contained in $B$. If it equals $B$, then $P_{D'}$ is tangent to $B$ at $a$ and $D'=D$. This proves uniqueness.

Now let $D'\in\mathfrak D_\xi$ with $a=\kappa_\xi(y)\in H_{D'}$. Then $D\cap D'\ne\emptyset$, since $p^s_\xi(y)$ is in both half-spaces for small $s>0$. If $y\in D'$, this contradicts $a\in K_y$. Let $y\notin D'$. The planes $P_D$ and $P_{D'}$ intersect: otherwise $D\subset D'$, or $D\cup D'$ is a sphere in $\tS$, because $a\in P_D\cap H_{D'}$. Rotate $P_D$ about the line $P_D\cap P_{D'}$ towards $P_{D'}$. The disks of the pencil are contained in $D\cup D'$ and their half-spaces in $H_D\cup H_{D'}$, so they are admissible. After a small rotation the disk still contains $y$, and its half-space contains $a$. This contradicts $a\in K_y$.

For the converse, the horoball at $y$ that touches $P_D$ at $a=p^0_D(y)\in K_y$ is contained in $\dev(H_D)$, hence disjoint from $K_y$. So it is the horoball $B$ above, and $D=D_\xi(y)$.
\end{proof}

We say that configurations $\xi_j=(\si_j,V_j,t_j)$ converge to $\xi=(\si,V,t)$ if $\si_j\to\si$, realized by developing maps $\dev_j\to\dev$ in $C^\infty$ on compact sets, $V_j\to V$ in $S^n$ and $t_j\to t$ in $[0,\infty]$. For $t=\infty$ we assume that the points of $V$ are distinct. Points of $\tE$ for $\si_j$ and $\si$ are compared by their developed images in half-spaces of converging disks.

\begin{lemma}\label{m:lem:contD}
If $\xi_j\to\xi$ and $y_j\to y\in\tS_\xi$, then $y_j\in\tS_{\xi_j}$ for large $j$, $D_{\xi_j}(y_j)\to D_\xi(y)$, and $p^s_{\xi_j}(y_j)\to p^s_\xi(y)$ for all $s\ge0$. The convergence is uniform for $y_j$ in compact subsets of $\tS_\xi$.
\end{lemma}
\begin{proof}
Let $D=D_\xi(y)$, in a coordinate with $\dev(D)=\DD$ and $\dev(y)=0$. For $0<\eps<1$ let $D^\eps\subset D$ be the disk of radius $1-\eps$, and let $D^\eps_j$ be the round disk for $\si_j$ with the same developed image and $D_j^\eps\to D^\eps$, see Lemma~\ref{l:lem:branch}(a). Suppose that for every $\eps$ the disk $D^\eps_j$ is admissible for $\xi_j$ for large $j$. Then $\rho_{D_{\xi_j}(y_j)}(y_j)\le\rho_{D_j^\eps}(y_j)\to(1-\eps)^{-1}\rho_D(y)$. By Lemma~\ref{lem:limits} a subsequence of $D_{\xi_j}(y_j)$ converges to a round disk $D_\infty\ni y$ with $\rho_{D_\infty}(y)\le\rho_D(y)$. If $D_\infty$ is admissible for $\xi$, then $D_\infty=D$ by uniqueness, and the lemma follows; the uniform statement follows by contradiction.

\emph{The case $t_j=t=0$.} All round disks are admissible, so the lemma holds. In particular the disks $D_{0,j}(v)=D_{(\si_j,V_j,0)}(v)$ depend continuously on $v$ and $\si_j$, and $v_j(s_j)\to v(s)$ if $v_j\to v$ and $s_j\to s\in[0,\infty]$.

\emph{$D_\infty$ is admissible.} For $t=\infty$ let $v\in D_\infty$ be a lift of a point of $V$. Then $v_j\in D_{\xi_j}(y_j)$ for large $j$, and also $v_j(t_j)\in H_{D_{\xi_j}(y_j)}$ if $t_j<\infty$, since $t_j\to\infty$. This is a contradiction. For $t<\infty$ let $v(t)\in H_{D_\infty}$. Then $t>0$ and $v(t)\in H_{D_0}$ with $D_0=D_{(\si,V,0)}(v)$. The disks $D_\infty$ and $D_0$ intersect, so $D_{\xi_j}(y_j)$ and $D_{0,j}(v_j)$ intersect for large $j$. The map $\dev_j$ is injective on the union of their half-spaces, and $\dev_j(v_j(t_j))\in\dev_j(H_{D_{\xi_j}(y_j)})$ for large $j$. Hence $v_j(t_j)\in H_{D_{\xi_j}(y_j)}$, a contradiction.

\emph{$D_j^\eps$ is admissible for large $j$.} The closure $Y$ of $H_{D^\eps}\cup D^\eps$ is a compact subset of $H_D\cup D$. So it contains no point $v(t)$. Suppose that for infinitely many $j$ there are $\ga_j\in\Ga$ and lifts $v'_j=\ga_jv_{i,j}$ with $v'_j(t_j)\in H_{D^\eps_j}$, or $v'_j\in D^\eps_j$ if $t_j=\infty$. We may take $i$ fixed and $v_{i,j}\to v_i$. We show that there are points $u_j\in D_j^{\eps/2}\cap D_{0,j}(v'_j)$ whose distance from $v_j'$ in the hyperbolic metric of $D_{0,j}(v_j')$ is bounded. If $t_j=\infty$, take $u_j=v'_j$. Otherwise consider the visual sphere of $q=v'_j(t_j)$. The point $q$ has a distance from the plane of $D_j^{\eps/2}$ that is bounded from below, because $q\in H_{D_j^\eps}$. Hence $D_j^{\eps/2}$ is seen from $q$ as a cap of angular radius at least $\frac\pi2+2\delta$ with a fixed $\delta>0$. Hence it contains a point $u_j$ at angle at most $\frac\pi2-\delta$ from $v'_j$. As $q$ lies on the axis of $D_{0,j}(v'_j)$ at $v'_j$, at distance $t_j\geq0$ from the plane, $u_j\in D_{0,j}(v'_j)$ has bounded distance from $v'_j$. Now $D_{0,j}(v_{i,j})\to D_{(\si,V,0)}(v_i)$, so the points $\ga_j^{-1}u_j$ stay in a compact subset of $\tS$, and so do the points $u_j\in D_j^{\eps/2}$. Therefore $\ga_j$ takes finitely many values. For a subsequence $\ga_j=\ga$, and $v'_j(t_j)$ converges to $(\ga v_i)(t)\in Y$, a contradiction.
\end{proof}

\begin{proposition}\label{m:prop:normal}
Let $\xi$ be a configuration.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The disk $D_\xi(y)$ depends continuously on $y\in\tS_\xi$.
\item The map $(y,s)\mapsto p_\xi^s(y)$ is a homeomorphism from $\tS_\xi\times(0,\infty)$ onto $W_\xi$.
\item For $0\le s<s'$ the map $p_\xi^{s'}(y)\mapsto p^s_\xi(y)$ is locally $1$-Lipschitz, and so is the map $W_\xi\to\tE\cup\bd_0\tE$, $p^s_\xi(y)\mapsto\kappa_\xi(y)$. The maps $\kappa_\xi$ and $p_\xi^s$ are locally Lipschitz, and the inverse of the homeomorphism in \textup{(b)} is locally Lipschitz.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) This is Lemma~\ref{m:lem:contD} for a constant sequence.

(b) Let $z\in W_\xi$ and let $a$ be the point of $K_z$ nearest to $\dev(z)$. The plane through $a$ orthogonal to the segment from $a$ to $z$ bounds a half-space $H\ni z$ disjoint from $K_z$. By Lemma~\ref{m:lem:halfspace}, $H=H_D$ with $D\in\mathfrak D_z$. Let $y\in D$ be the end of the ray from $a$ through $z$. Suppose that $a\in H_{D'}$ with $D'\in\mathfrak D_y$. Then the whole ray from $a$ to $y$ lies in $\dev(H_{D'})$, and near $y$ the inverse branches agree. So $z\in H_{D'}$ and $D'\in\mathfrak D_z$, in contradiction to $a\in K_z$. By Lemma~\ref{m:lem:disk}, $D=D_\xi(y)$ and $z=p^s_\xi(y)$ with $s=\dist(z,a)$.

If $z=p_\xi^s(y)$ for some pair $(y,s)$, then $D_\xi(y)\in\mathfrak D_z$, and $\kappa_\xi(y)\in K_z$ by Lemma~\ref{m:lem:disk}. The plane $P_{D_\xi(y)}$ separates $z$ from $K_z$, and $\kappa_\xi(y)$ is the foot of $z$ on it. Hence $\kappa_\xi(y)$ is the point of $K_z$ nearest to $z$, and the pair is unique. By (a) the map is a continuous bijection between $3$-manifolds, and a homeomorphism by invariance of domain.

(c) Let $z=p^{s'}_\xi(y)$. For $y'$ near $y$ we have $z\in H_{D_\xi(y')}$ by (a), so near $z$ the points $p_\xi^{s'}(y')$ lie in the complement of the convex set $K_z$, their feet on $K_z$ are the points $\kappa_\xi(y')$, and $p_\xi^{s}(y')$ is the foot on the closed $s$-neighbourhood of $K_z$. Nearest point projections to convex sets are $1$-Lipschitz. This gives the first two statements. Near $z$ the foot $\kappa_\xi(y')$ on $K_z$ is thus a Lipschitz function of the point $p^{s''}_\xi(y')$, and so are $s''$, the distance from the foot, and $y'$, the endpoint of the ray from the foot through the point. This is the last statement. For the third, let $b_y$ be a Busemann function centred at $\dev(y)$, depending smoothly on $y$. The point $\kappa_\xi(y)$ minimizes $b_y$ on the set $A=\{\kappa_\xi(y'):y'\text{ near }y\}$, which lies behind the plane $P_{D_\xi(y)}$. On this plane, and behind it, $b_y(q)\ge b_y(\kappa_\xi(y))+c\,\dist(q,\kappa_\xi(y))^2$ for $q$ in a bounded set, with $c>0$. Moreover $b_y-b_{y'}$ is Lipschitz on bounded sets with constant $C|y-y'|$. Adding the two inequalities for $y,y'$ gives $2c\,d^2\le C|y-y'|d$ with $d=\dist(\kappa_\xi(y),\kappa_\xi(y'))$. So $\kappa_\xi$ is locally Lipschitz. The unit vector at $\kappa_\xi(y)$ pointing to $y$ is then locally Lipschitz as well, and so is $p^s_\xi$.
\end{proof}

Let $\tau_\xi$ be the metric on $\tS_\xi$ whose norm at $y$ is that of $\rho_{D_\xi(y)}$. This is the Kulkarni--Pinkall metric \cite{KP}, also called the Thurston metric.

\begin{lemma}\label{m:lem:AB}
Let $c$ be a Lipschitz curve in $\tS_\xi$, and let $n(s)$ be the unit vector at $\kappa_\xi(c(s))$ pointing to $c(s)$. For almost every $s$ put $a=(\kappa_\xi\circ c)'(s)$ and let $b$ be the covariant derivative of $n$. Then $|a|$ and $|b|$ are at most $|c'(s)|_{\tau_\xi}$, and $|(p_\xi^r\circ c)'(s)|\le\cosh r\,|a|+\sinh r\,|b|$ for $r\ge0$.
\end{lemma}
\begin{proof}
The vectors $a$ and $b$ are orthogonal to $n$: for $b$ this is clear, and the curve $\kappa_\xi\circ c$ stays on one side of each plane $P_{D_\xi(c(s))}$. By the formula for Jacobi fields, $|(p^r_\xi\circ c)'|=|\cosh r\,a+\sinh r\,b|$ after parallel transport along the ray. The derivative of the endpoint of the ray, measured in the visual metric from $\kappa_\xi(c(s))$, is $a+b$, and this visual metric at $c(s)$ is $\rho_{D_\xi(c(s))}$. Thus $|c'|_{\tau_\xi}=|a+b|$. By Proposition~\ref{m:prop:normal}(c), $|\cosh r\,a+\sinh r\,b|^2$ is nondecreasing in $r$. Its derivative at $r=0$ is $2\langle a,b\rangle$. Hence $\langle a,b\rangle\ge0$ and $|a+b|^2\ge|a|^2+|b|^2$.
\end{proof}

\subsection{The pleated surface}\label{m:sec:pleated}
Let $d_\xi(y,y')$ be the infimum of the lengths of $\kappa_\xi\circ c$ over the Lipschitz curves $c$ in $\tS_\xi$ from $y$ to $y'$. This is a $\Ga$-invariant pseudo-distance. Let $\widetilde\Sigma_\xi$ be the associated metric space, in which points at distance $0$ are identified, and $\Sigma_\xi=\widetilde\Sigma_\xi/\Ga$. We also write $\kappa_\xi$ for the projections $\tS_\xi\to\widetilde\Sigma_\xi$ and $S_\xi=\tS_\xi/\Ga\to\Sigma_\xi$. For $\xi=(\si,V,\infty)$ with $V$ a set of $n$ distinct points we write $\Sigma(\si,V)$.

The space $\Sigma_\xi$ is the frontier of the hull $\tE\cup\bd_0\tE\sm W_\xi$, \emph{seen from infinity}. It carries a map to $E\cup\bd_0E$, which need not be injective. If the hull is a surface with boundary near a point, then the two sides of it are different parts of $\Sigma_\xi$, which are folded onto each other along the boundary. If $\Sigma_\xi$ meets $\bd_0E$, it coincides there with a part of $\bd_0 E$.

The \emph{hull} of $\xi$ is $\mathcal K_\xi=(\tE\cup\bd_0\tE)\sm W_\xi$. The next two facts are used several times.

(F1) \emph{Let $y''\in\tS_\xi$, $D=D_\xi(y'')$ and $z\in H_D$. If $e\in K_z\cap P_D$ and $y_e\in D$ is the point with $p_D^0(y_e)=e$, then $D_\xi(y_e)=D$ and $\kappa_\xi(y_e)=e$.} Otherwise, by Lemma~\ref{m:lem:disk}, there is an admissible disk $D'$ whose half-space contains $e$. It does not contain $b=\kappa_\xi(y'')\in P_D$, so $P_D$ and $P_{D'}$ intersect. Rotate $P_D$ about $P_D\cap P_{D'}$ towards $P_{D'}$. The disks of the pencil lie in $D\cup D'$ and are admissible. After a small rotation the half-space contains $e$ and still contains $z$. This contradicts $e\in K_z$.

(F2) \emph{If a geodesic segment in $\tE$ has one endpoint in $\mathcal K_\xi\cap\tE$ and the other in $\mathcal K_\xi$, then it lies in $\mathcal K_\xi$.} Let an admissible $H_D$ contain an interior point. The part of the segment with image in $\dev(H_D)$ that contains this point is relatively open and reaches an endpoint. By uniqueness of lifts it lies in $H_D$, and so does that endpoint, a contradiction.

\begin{lemma}\label{m:lem:fibres}
For $y\in\tS_\xi$ let $F(y)$ be the component of $y$ in $\{y':\kappa_\xi(y')=\kappa_\xi(y)\}$, where the values are taken in $\HH^3$. Then $F(y)$ is a point, a compact arc or a compact disk, any two of its points are joined in it by a Lipschitz curve, and $F(y)=\{y':d_\xi(y,y')=0\}$. If $d_\xi(y,y_j)\to0$, then $y_j$ is in any given neighbourhood of $F(y)$ for large $j$. If $t\in\{0,\infty\}$, or if $a=\kappa_\xi(y)$ is not one of the points $v(t)$, then $a$ is an interior point of a geodesic segment $I=\kappa_\xi(\tilde I)$, where $\tilde I$ is a geodesic segment of $D_\xi(y)$ on which $D_\xi$ is constant, and $F(y)$ is a point or an arc.
\end{lemma}
\begin{proof}
\emph{Step 1: extreme points.} Let $z=p^1_\xi(y)$, and suppose that $a$ is an extreme point of $K_z$. Geodesics with endpoints in $C_z$ lie in $K_z$, so $a$ is also an extreme point of the closure of $K_z$ in the closed ball of the projective model. The slices of a compact convex set by open half-spaces that contain a given extreme point form a neighbourhood basis of this point. Hence there are half-spaces $H\ni a$ for which $H\cap K_z$ has arbitrarily small diameter. If the disk at infinity of $H$ contained a point $\zeta\in C_z$, the ray from $a$ to $\zeta$ would lie in the bounded set $H\cap K_z$. So this disk lifts to a round disk $D\subset U_z$. We have $\kappa_\xi(y)\in H_D$, because $p_\xi^s(y)\in H_D$ for small $s>0$. By Lemma~\ref{m:lem:disk}, $D$ is not admissible. For $t=\infty$ this contradicts $D\subset U_z$. For $t=0$ it is impossible. Let $0<t<\infty$. Then $v(t)\in H_D$ for some lift $v$. Its image is in $K_z$: otherwise it is in $\dev(H_{D''})$ with $D''\in\mathfrak D_z$, and since $\dev$ is injective on $U_z\supset D\cup D''$, we get $v(t)\in H_{D''}$, a contradiction. Thus $v(t)$ and $\kappa_\xi(y)$ are points of $H_D$ with images in the small set $H\cap K_z$. As $\dev$ is an isometry on $H_D$, their distance tends to $0$ with the diameter of $H\cap K_z$. The points $v(t)$ form a discrete set in $\tE$, so $\kappa_\xi(y)=v(t)$ for some $v$.

\emph{Step 2: the segment.} Let $\kappa_\xi(y)$ be none of the points $v(t)$ in $\tE$, $0<t<\infty$. By Step 1, $a$ is an interior point of a segment $I\subset K_z$. Since $K_z$ lies behind $P_{D_\xi(y)}$, we have $I\subset P_{D_\xi(y)}$. By (F1) with $y''=y$, $I=\kappa_\xi(\tilde I)$ as claimed.

\emph{Step 3: points and arcs.} If $v(t)\in\tE$, then $\dev$ is injective on a neighbourhood of $v(t)$ in $\tE$, and the points $v(t)$ are discrete. So the set of $y'\in F(y)$ for which $\kappa_\xi(y')$ is one of the points $v(t)$ is open and closed in $F(y)$. Suppose that it is empty. For $y'\in F(y)$ let $I(y')$ be a segment as in Step 2. If $y''\in F(y)$ is near $y'$, then $p^1_\xi(y')\in H_{D_\xi(y'')}$, and $I(y')$, which is in $K_{p^1_\xi(y')}$ and contains $a\in P_{D_\xi(y'')}$ in its interior, lies in $P_{D_\xi(y'')}$. If $y''\ne y'''$ are points of $F(y)$ near $y'$ and near each other, the planes of $D_\xi(y'')$ and $D_\xi(y''')$ are different, since $p^0_D$ is injective for each $D$. Both contain $I(y')$ and $I(y'')$. Therefore the line through $I(y')$ is locally constant on $F(y)$. As $F(y)$ is connected, all planes $P_{D_\xi(y')}$, $y'\in F(y)$, contain the same line $\ell$ through $a$.

Take a coordinate $Z$ in which $\ell$ is the geodesic from $0$ to $\infty$ and $a$ has height $1$, and let $\log Z=x+i\vartheta$. Then $\dev$ maps $F(y)$ into the circle $|Z|=1$. So $F(y)$ is a closed connected subset of a $1$-manifold. We parametrize it by $\vartheta=\alpha\in J$, where $J$ is a closed interval; if $F(y)$ is a closed curve, we take its universal covering and $J=\R$. The disk $D_\xi(y')$ for the parameter $\alpha$ develops to the sector $|\vartheta-\alpha|<\pi/2$. Let $\mathcal S=\{x+i\vartheta:|\vartheta-\alpha|<\pi/2\text{ for some }\alpha\in J\}$. There is a map $\Lambda\colon\mathcal S\to\tS$ with $\dev\circ\Lambda=\exp$ which on each sector is the inverse branch of its disk. It is well defined: if a point is in the sectors of $\alpha<\alpha'$, it is in all sectors between them, and the branches agree along $[\alpha,\alpha']$ by continuity. The map $\Lambda$ is holomorphic. If $J=\R$, then $\mathcal S=\C$. This is impossible by Liouville's theorem, since $\tS$ is conformally a disk. If $\Lambda(w)=\Lambda(w')$ with $w\ne w'$, then $w'-w=2\pi ik$, and by uniqueness of lifts $\Lambda$ has the period $2\pi ik$ where both sides are defined. Then $\Lambda$ extends to a periodic holomorphic map $\C\to\tS$, again a contradiction. Hence $\Lambda$ is injective.

Suppose that $J$ is not bounded from above. For large $\alpha$ the disk $\{|w-i\alpha|<\alpha/2\}$ lies in $\mathcal S$. Put $q_\alpha=\Lambda(i\alpha)$, and let $\psi\colon\tS\to\DD$ be conformal with $\psi(q_\alpha)=0$. By \eqref{eq:Dx} there is a round disk $D_\alpha\ni q_\alpha$ whose density at $q_\alpha$ is at most $C\rho_{\tS}(q_\alpha)$, with $C$ independent of $\alpha$. A Riemann map $\DD\to\psi(D_\alpha)$ that fixes $0$ therefore has a derivative of modulus at least $1/C$ at $0$. By Koebe's theorem $\psi(D_\alpha)$ contains the disk of radius $r_0=1/(4C)$ about $0$. By the Schwarz lemma $\psi\circ\Lambda$ maps $\{|w-i\alpha|<r_0\alpha/2\}$ into this disk. Hence $\Lambda(\{|w-i\alpha|<r_0\alpha/2\})\subset D_\alpha$. If $r_0\alpha>4\pi$, this set contains the points $\Lambda(i\alpha)\ne\Lambda(i\alpha+2\pi i)$, which have the same image under $\dev$. This contradicts the injectivity of $\dev$ on $D_\alpha$. In the same way $J$ is bounded from below. So $F(y)$ is a point or a compact smooth arc.

\emph{Step 4: the points $v(t)$.} Let $0<t<\infty$ and $\kappa_\xi(y)=v(t)$. We identify directions at $v(t)$ with points of $S^2$. Let $N\subset S^2$ be the set of outer unit normals $u$ at $v(t)$ of the half-spaces $H_D$ with $D$ admissible and $v(t)\in P_D$. Since no admissible half-space contains $v(t)$, Lemma~\ref{m:lem:disk} shows that $u\mapsto$ (endpoint of the ray with direction $u$) is a bijection from $N$ onto $\{y':\kappa_\xi(y')=v(t)\text{ in }\tE\}$, with inverse $y'\mapsto n(y')$. The set $N$ is compact. Indeed, let $u_k\in N$, $u_k\to u$, with disks $D_k$. The points $w_k$ at distance $1$ from $v(t)$ in the direction $u_k$ stay in a compact subset of the complete space $\tE\cup\bd_0\tE$, and the balls of radius $1$ about $w_k$ are in $H_{D_k}$. So for a subsequence $w_k\to w\in\tE$, with $w\in H_{D_k}$ for large $k$. The inverse branches on these $D_k$ agree on overlaps. The endpoints of the rays converge in $\tS$, and by Lemma~\ref{lem:limits} the $D_k$ converge to an admissible disk with normal $u$. If $u,u'\in N$ are not antipodal, the disks of the pencil between the two disks lie in their union, so the shorter great arc from $u$ to $u'$ is in $N$.

We show that $\kappa_\xi(v)=v(t)$. The half-space at $v(t)$ orthogonal to the ray and facing $v$ lies in the half-space supported at $v(0)$, and all its points have distance greater than $t$ from $\bd_0\tE$. So it is admissible. An admissible disk $D\ni v$ has $v(t)\notin H_D$, so $\rho_D(v)$ is at least the density of this one. This gives $\kappa_\xi(v)=v(t)$. Thus the direction $u_0$ of the ray from $v(t)$ to $v$ is in $N$. Then $-u_0$ is the direction from $v(t)$ to $v(0)$. The segment from $v(t)$ to $v(0)\in\bd_0\tE$ is in $\mathcal K_\xi$ by (F2). Therefore $\langle u,-u_0\rangle\le0$ for $u\in N$, and $-u_0\notin N$. The set $\{ru:u\in N,r\ge0\}$ is thus a closed convex cone in $\R^3$ that is not a linear subspace, and its intersection $N$ with $S^2$ is a point, an arc or a disk. In particular it is connected. By the first remark in Step 3, $F(y)$ is the image of $N$. Great arcs give the Lipschitz curves.

\emph{Step 5: distance zero.} On Lipschitz curves in $F(y)$ the map $\kappa_\xi$ is constant, so $d_\xi=0$ on $F(y)$. Conversely let $d_\xi(y,y_j)\to0$. As $F(y)$ is a compact component of a closed set, there are relatively compact open sets $O\supset F(y)$ in any given neighbourhood of $F(y)$ whose boundary does not meet $\{\kappa_\xi=a\}$. There are curves $c_j$ from $y$ to $y_j$ with length of $\kappa_\xi\circ c_j$ tending to $0$. If $c_j$ leaves $O$ for infinitely many $j$, a limit point of points of $c_j\cap\bd O$ satisfies $\kappa_\xi=a$, a contradiction. So $y_j\in O$ for large $j$. For $y_j=y'$ constant this gives $y'\in F(y)$.
\end{proof}

By the lemma the topology of $\widetilde\Sigma_\xi$ is the quotient topology, and $\kappa_\xi\colon\tS_\xi\to\widetilde\Sigma_\xi$ is a proper map.

An arc $F(y)$ can have any angle. If the angle is at least $\pi$, then the hull is contained in a plane near $\kappa_\xi(y)$, and $\Sigma_\xi$ is not locally the boundary of a convex set with interior. The hull can also be a flat piece of a plane near a point $v(t)$. For this reason the arguments below use the parametrization by $y\in\tS_\xi$.

\emph{Convex surfaces.} For a compact convex set $K\subset\HH^3$ of dimension at least $2$ let $\bd K$ be its boundary surface; if $K$ has dimension $2$, it is the double of $K$. Let $N(K)$ be the space of pairs $(b,u)$ of a point $b\in\bd K$ and an outer unit normal $u$ of a support plane at $b$. It is homeomorphic to the boundary of the $1$-neighbourhood of $K$. Let $d_K$ be the intrinsic metric of $\bd K$, the infimum of lengths of curves. We use that $d_{K_m}\to d_K$ uniformly in two cases: the $K_m\subset K$ are convex hulls of finite sets, have the same dimension as $K$ and converge to $K$ in the Hausdorff metric; or $K_m=K^{\eps_m}$ is the closed $\eps_m$-neighbourhood of $K$ and $\eps_m\to0$. For Euclidean convex surfaces compare \cite[Ch.~III]{Ale}. Here is a proof. If $K'\subset K''$ are compact convex sets, the nearest point projection $\bd K''\to\bd K'$ does not increase the lengths of curves. Suppose first that $K$ has interior. Let $o$ be an interior point, and let $\phi_\lambda$ be the homothety with centre $o$ and factor $\lambda$ in the projective model with centre $o$. On compact sets it is bi-Lipschitz with a constant that tends to $1$ as $\lambda\to1$. For large $m$ we have $\phi_{1/\lambda}(K)\subset K_m\subset\phi_\lambda(K)$, with $\lambda=\lambda_m\to1$. The two projections between the boundaries of these sets move points by a distance that tends to $0$, and on the boundaries of convex sets that contain a fixed ball about $o$ and lie in a fixed compact set, the intrinsic distance of nearby points is at most a uniform constant times their distance in $\HH^3$. This gives the convergence. If $K$ has dimension $2$ and $K_m\subset K$, the same argument applies in the plane and on the double. If $K$ has dimension $2$ and $K_m=K^{\eps_m}$, the projection gives $d_K\le d_{K_m}$ at corresponding points. Conversely, two points of the double of $K$ are joined by a shortest curve that is a segment or consists of two segments in different sheets. On $\bd K^{\eps}$ it lifts to a curve that is longer by a factor at most $\cosh\eps$ and an additional length of at most $\pi\sinh\eps$.

\begin{proposition}\label{m:prop:surface}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\kappa_\xi\colon S_\xi\to\Sigma_\xi$ is a proper cell-like map onto a surface. It is a uniform limit of homeomorphisms.
\item The metric of $\Sigma_\xi$ is hyperbolic away from the points $v_i(t)$, $0<t<\infty$. At these points it has a cone singularity with angle in $(0,2\pi]$.
\item If $0<t<\infty$, then $\kappa_\xi(v_i)=v_i(t)$, and $v_i(t)\neq v_k(t)$ for $v_i\ne v_k$.
\item If $t=\infty$ and the points of $V$ are distinct, then $\Sigma(\si,V)$ is a complete hyperbolic surface of finite area with a cusp at each point of $V$.
\item If $q$ is a continuous curve in $\widetilde\Sigma_\xi$ whose image in $\HH^3$ has length $\ell$, then the distance of its endpoints is at most $\ell$.
\end{enumerate}
\end{proposition}
\begin{proof}
(c) The first statement was shown in Step 4 of the proof of Lemma~\ref{m:lem:fibres}. Different rays do not meet at distance $t>0$ by Proposition~\ref{m:prop:normal}(b) for the configuration $(\si,V,0)$.

(d), \emph{ends.} Let $t=\infty$ and $v\in X$. Take a chart with $\dev(v)=\infty$ in which $N_v=\{|z|>R\}\cup\{\infty\}$ embeds in $\tS$ and contains no other point of $X$. Then $H_{N_v}=\{|z|^2+\eta^2>R^2\}$ in the upper half-space. Let $B\subset\C$ be the complement of the union of all open half-planes that lift to empty round disks meeting $N_v$. All half-planes in $\{|z|>R\}$ are of this kind, so $B$ is a compact convex subset of $\{|z|\le R\}$. \emph{For $\eta>R$ the point $(z,\eta)$ is in the hull if and only if $z\in B$.} If $z\notin B$, then $(z,\eta)$ is over an empty half-plane. Conversely let $(z,\eta)\in H_D$ with $D$ empty. Then $D$ meets $N_v$ and $\infty\notin\dev(D)$. If $\dev(D)$ is a half-plane, $z\notin B$. Otherwise it is a disk with centre $c$ and radius $r$, and $|z-c|^2+\eta^2<r^2$. Consider $E=\{w:2\Re(\bar cw)>R^2+|c|^2-r^2\}$. It contains $z$, because $2\Re(\bar cz)>|z|^2+|c|^2-r^2+\eta^2$. If $w\in E$ and $|w|\le R$, then $|w-c|^2<r^2$. So $E\subset\dev(D)\cup\{|w|>R\}$. If $c=0$, then $r>R$ and $D\cup N_v$ is a sphere in $\tS$, which is impossible. If $c\neq0$, then $E$ is a half-plane which lifts to a round disk in $D\cup N_v$ and is empty. Hence $z\notin B$.

The set $B$ has at least two points. Otherwise the half-planes and $N_v$ cover $\CP$ or $\CP$ without a point; any two of the half-planes that intersect do so in $\{|z|>R\}$, so the inverse branches fit together, and $\tS$ would contain a sphere or a copy of $\C$. Therefore the part of $\Sigma_\xi$ over $\eta>R$ is $\bd B\times(R,\infty)$, where $\bd B$ is run twice if $B$ is a segment, with the metric $\eta^{-2}(d\eta^2+ds^2)$. This is a cusp. If $y\to v$, then $\kappa_\xi(y)$ tends to $v$ in the closed ball: otherwise the densities of the disks $D_\xi(y)$ in the coordinate $1/z$ would be bounded for a sequence, and by Lemma~\ref{lem:limits} there would be an empty limit disk that contains $v$. As $\kappa_\xi(y)$ lies over $B$, its height tends to $\infty$. The function $\log\eta$ is $1$-Lipschitz. So sets of bounded diameter in $\Sigma_\xi$ have relatively compact preimages in $S_\xi$. Hence $\kappa_\xi\colon S_\xi\to\Sigma_\xi$ is proper and $\Sigma_\xi$ is complete. The area is finite once (b) is known.

(a) By Lemma~\ref{m:lem:fibres} the fibres on $\tS_\xi$ are compact cells. A fibre is embedded in $S_\xi$: if $\ga F(y)$ meets $F(y)$, the two are equal, and $\ga$ has a fixed point in the cell, so $\ga=1$. The decomposition into fibres is upper semicontinuous by the last statement of that lemma. Moore's theorem \cite{Dav} gives (a).

(b), \emph{regular points.} Let $\kappa_\xi(y)=a$ be none of the points $v_i(t)$, and $z=p_\xi^1(y)$. For $y''$ in a small neighbourhood $O$ of $y$ we have $z\in H_{D_\xi(y'')}$. So $b=\kappa_\xi(y'')$ is in $\bd K_z$ and $n(y'')$ is an outer normal of $K_z$ at $b$. Let $B$ be a closed ball about $a$ of small radius $r$, and let $y''$ be close to $y$. We claim that $b$ lies in the convex hull of $G_b\cap\bd B$, where $G_b=K_z\cap P_{D_\xi(y'')}$. Otherwise the compact convex set $G_b\cap B$ has an extreme point $e$ in the interior of $B$. It is an extreme point of $G_b$, and hence of $K_z$. By (F1), $e=\kappa_\xi(y_e)$ with $y_e\in D_\xi(y'')$ at distance less than $2r$ from $y''$, so $y_e$ is near $y$, $z\in H_{D_\xi(y_e)}$, and $e$ is none of the points $v(t)$. By Lemma~\ref{m:lem:fibres}, $e$ is an interior point of a segment in the image of $\kappa_\xi$. This segment is in $K_z$, a contradiction.

Let $K$ be the convex hull of $K_z\cap\bd B$, where the radius of $B$ is small, depending on $K_z$. It contains the points $b=\kappa_\xi(y'')$ for $y''$ near $y$, and $n(y'')$ is a normal of $K$ at $b$. The dimension of $K$ is at least $2$: otherwise, since $a$ is an interior point of a segment in $K_z$ and $B$ is small, $K_z$ is contained in a line $\ell$, all half-spaces bounded by planes through $\ell$ are disjoint from $K_z$, and by Lemma~\ref{m:lem:halfspace} the disks of the whole pencil lie in $U_z$, where $\dev$ is injective. Their union would be a copy of $\C\sm\{0\}$ in $\tS$, which is impossible. The map $y''\mapsto(\kappa_\xi(y''),n(y''))\in N(K)$ is continuous and injective near $y$, so it is open by invariance of domain.

\emph{$\bd K$ is hyperbolic near $a$.} Let $K_m$ be convex hulls of finite subsets of $\bd B$ with $K_m\to K$, and let $a_m\in\bd K_m$, $a_m\to a$. All vertices of $K_m$ are on $\bd B$, so $\bd K_m$ is hyperbolic in the interior of $B$. We claim that the ball of a radius $r_1>0$ independent of $m$ about $a_m$ in $\bd K_m$ is an embedded hyperbolic disk. Otherwise there are simple geodesic loops at $a_m$ with length tending to $0$. By the Gauss--Bonnet formula both sides of such a loop contain vertices of $K_m$. So two points of $\bd K_m$ with distance at least $r/2$ from $a_m$ are separated by a set of diameter tending to $0$ at $a_m$. In the limit there are two points of the sphere $\bd K$, different from $a$, which cannot be joined by a curve that avoids a small ball about $a$. This is false. The isometries from the hyperbolic disk of radius $r_1$ to these balls converge, by $d_{K_m}\to d_K$, to an isometry onto the ball about $a$ in $\bd K$, after $r_1$ is made smaller.

\emph{Comparison with $d_\xi$.} Suppose first that all normals of $K$ at $a$ occur in $n(F(y))$, for example if $F(y)$ is one point and is the whole fibre. Then the image of a neighbourhood of $F(y)$ contains all pairs $(b,u)\in N(K)$ with $b$ near $a$. We show that $d_\xi=d_K$ near $a$. A curve $c$ with short $\kappa_\xi\circ c$ stays near $F(y)$ by Lemma~\ref{m:lem:fibres}, so $d_\xi\ge d_K$. Conversely, $p^\eps_\xi$ maps a neighbourhood of $F(y)$ to $\bd K^\eps$, and by Proposition~\ref{m:prop:normal}(c) it is locally bi-Lipschitz. So a short curve in $\bd K^\eps$ is the image of a Lipschitz curve $c$ in $\tS_\xi$, and $\kappa_\xi\circ c$ is not longer. Hence $d_\xi\le\lim_{\eps\to0} d_{K^\eps}=d_K$ near $a$.

In general $F(y)$ is a point or an arc with ends $y_0,y_1$. Let $\Delta$ be a small disk about $[y]$ in the surface $\widetilde\Sigma_\xi$, and $I$ a segment as in Lemma~\ref{m:lem:fibres}, which divides $\Delta$ into $\Delta_0$ and $\Delta_1$. \emph{If $y'$ is an interior point of the arc and $y''\to y'$, then $\kappa_\xi(y'')\in I$.} Indeed $K_{p_\xi^1(y')}$ lies behind two planes through $I$ whose normals lie on both sides of $n(y')$. So its points $q$ near $a$ have a component $q_\perp$ orthogonal to $\ell$ with $\langle q_\perp,n(y')\rangle\le-c|q_\perp|$, in the projective model with centre $a$. The plane of $D_\xi(y'')$ passes through $q=\kappa_\xi(y'')$ and has $I$ behind it, which gives $\langle q_\perp,n(y'')\rangle\ge0$. For $y''$ near $y'$ this implies $q_\perp=0$. Therefore, for small $\Delta$, the preimages of $\Delta_0$ and $\Delta_1$ lie near $\{y_0,y_1\}$, and since they are connected, each of them lies near one end. Points $\Lambda(i\alpha)$ with $\alpha$ slightly outside $J$ are not mapped to $I$, since a point of $D_\xi(\Lambda(i\alpha))$ on the circle $|Z|=1$ with foot in $I$ has foot $a$. Then its plane contains $I$, the disks of the pencil between this disk and $D_\xi(y_i)$ are admissible and have the same foot, and the point would be in $F(y)$. Hence both ends occur, and we may assume that $\Delta_i$ belongs to $y_i$. Let $K_i$ be the set $K$ above for $y_i$ in place of $y$. As before, the image of a neighbourhood of $y_i$ in $N(K_i)$ is open, and it contains all pairs over the part of $\bd K_i$ on the side of $I$ that corresponds to $\Delta_i$, near $a$, and the pairs over $I$ with normals near $n(y_i)$. Here $n(y_i)$ is an extreme normal of $K_i$ along $I$: otherwise, by openness, the normals at $a$ on both sides of $n(y_i)$ come from points of $F(y)$ near $y_i$, and $y_i$ is not an end. The normals at points of $\bd K_i$ on this side that converge to $a$ converge to this extreme normal. If a short curve in $\bd K_i^\eps$ between points of this part crosses the strip over $I$, we replace the part between the first and the last point over $I$ by a curve over $I$; its image under $\kappa_\xi$ is a segment of $I$ and is not longer. As above it follows that $\Delta_i\cup I$ with the metric induced by $d_\xi$ is a part of the hyperbolic surface $\bd K_i$ on one side of the geodesic $I$. Two hyperbolic surfaces glued along a geodesic boundary give a hyperbolic surface. This also covers the case of a point $y=y_0=y_1$ at which $K$ has further normals.

(b), \emph{the points $v(t)$, $0<t<\infty$.} Let $B$ be a small closed ball about $a=v(t)$ which is embedded in $\tE$ and contains no other point $v'(t)$. If an admissible $H_D$ meets $B$, then $H_D\cap B$ is the lift of $\dev(H_D)\cap\dev(B)$, which is convex. So $K'=\mathcal K_\xi\cap B$ is compact and convex. It has dimension at least $2$: by Lemma~\ref{m:lem:fibres} for $(\si,V,0)$ the point $v(0)$ is an interior point of a segment $I_0\subset\bd_0\tE\cap P_{D_0}$, $D_0=D_{(\si,V,0)}(v)$, and the triangle spanned by $v(t)$ and $I_0$ is in $H_{D_0}\cup I_0$, hence in $\mathcal K_\xi$ by (F2). The map $y''\mapsto(\kappa_\xi(y''),n(y''))\in N(K')$ is injective and open near $F(y)$. By Step 4 of the proof of Lemma~\ref{m:lem:fibres} the direction $u_0$ from $a$ to $v$ is a normal of $K'$ at $a$, and $K'$ contains a segment from $a$ in the direction $-u_0$. Thus the cone of normals of $K'$ at $a$ is closed and convex and is not a linear subspace, and the set of unit normals at $a$ is connected. The set $n(F(y))$ is open and closed in it. Therefore all normals at $a$ occur, and by the comparison above $\Sigma_\xi$ is isometric to $\bd K'$ near $a$. Every point of $\bd K'$ near $a$ and different from $a$ is an interior point of a segment in $K'$, so it is not an extreme point. If $a$ is not extreme either, then the arguments for regular points apply to $K'$, and the metric is hyperbolic with angle $2\pi$ at $a$. If $a$ is extreme, let $B'\subset B$ be a smaller ball. The extreme points of $K'\cap B'$ are $a$ and points of $\bd B'$. Hence $K'\cap B'$ is the union of the segments from $a$ to the points of a compact convex set that does not contain $a$. Hence $K'$ is a cone near $a$. Its boundary is a union of rays over the boundary of a convex set in the sphere of directions, of dimension at least $1$, and the angle is the length of this boundary, counted twice if the dimension is $1$. It is in $(0,2\pi]$.

(e) It suffices to prove this locally along $q$ and to add. Near each point $\widetilde\Sigma_\xi$ is isometric to a part of some $\bd K$, or to two such parts that are glued along $I$. The image of $q$ is a curve on $\bd K$, and $d_K$ is by definition at most its length. If $q$ changes from one part to the other, divide it at the first and the last point on $I$; between them the distance is that of two points of $I$, which is at most the length of the image.
\end{proof}

By (a) and (c) there is a homeomorphism $(S,V)\to(\Sigma_\xi,V(t))$ close to $\kappa_\xi$ for $0<t<\infty$. For $t=\infty$ there is a homeomorphism $S\sm V\to\Sigma_\xi$ properly homotopic to $\kappa_\xi$. The isotopy class relative to $V$ is unique in each case, since any two such maps are close to each other, and near a cusp they preserve the end. Thus, for $x=(\si,V)\in\mathcal X$, we get
\[
 h(x)\in\operatorname{Teich}(S,V_0),\qquad h_t(x)\in\operatorname{Teich}(S,V_0)\quad(0<t\le\infty).
\]
Here $h(x)=h_\infty(x)$ is the hyperbolic metric of $\Sigma(\si,V)$, and for $t<\infty$, $h_t(x)$ is the \emph{conformal class} of $\Sigma_{(\si,V,t)}$ with the marked points $v_i(t)$. For $t=0$ the surface $\Sigma_\xi=\bd_0E$ is hyperbolic. Let $w(\si)\in\operatorname{Teich}(S)$ be its metric and $r_\si=\kappa_{(\si,V,0)}\colon S\to\bd_0E$. If the points $r_\si(v_i)$ are distinct we define $h_0(x)=(w(\si),r_\si(V))\in\operatorname{Teich}(S,V_0)$ in the same way.

\begin{definition}\label{m:def:proper}
$\Sigma(\si,V)$ is \emph{proper} if it is disjoint from $\bd_0E$, and \emph{degenerate} otherwise. Let $\cM\subset\mathcal X$ be the set of proper pairs, and $\mathcal N=\mathcal X\sm\cM$. Let
\[
 \Psi\colon\mathcal X\to\operatorname{Teich}(S)\times\operatorname{Teich}(S,V_0),\qquad\Psi(\si,V)=(c(\si),h(\si,V)).
\]
\end{definition}

\begin{lemma}\label{m:lem:proper}
$\Sigma(\si,V)$ is proper if and only if $V$ is Delaunay for $\si$. It is degenerate if and only if there is $y\in\tS\sm X$ with $D_{(\si,V,\infty)}(y)=D_{(\si,V,0)}(y)$.
\end{lemma}
\begin{proof}
If $\kappa_\infty(y)\in\bd_0\tE$, then this point lies in no half-space $H_D$, so $D_\infty(y)$ is minimal among all round disks at $y$. The converse is clear. If $V$ is Delaunay, the hull contains a neighbourhood of $\bd_0\tE$ by Proposition~\ref{prop:hull}, so $\Sigma$ is disjoint from $\bd_0E$. If $V$ is not Delaunay, there are $z_k\in W_\xi$ with $z_k\to a\in\bd_0\tE$. Write $z_k=p_\xi^{s_k}(y_k)$. Since $a$ is in the hull, $s_k\le\dist(z_k,a)\to0$. The feet converge to $a$. As in the first part of the proof of Proposition~\ref{prop:hull}, the points at distance $1$ from the feet on the rays to $y_k$ have a limit point in $\tE$, a subsequence of the disks $D_\xi(y_k)$ converges, and the $y_k$ have a limit point $y\in\tS$. By the proof of Proposition~\ref{m:prop:surface}(d) the $y_k$ stay away from $X$, so $y\notin X$. Then $\kappa_\xi(y)=a$.
\end{proof}

\begin{lemma}\label{m:lem:retract}
Let $0<t\le\infty$, let $\hat\ga$ be a closed curve in $S\sm V$, and $\ga$ its class in $S$. Then the length of $\ga$ for $w(\si)$ is at most the infimum of the lengths of the curves in the class of $\hat\ga$ on $\Sigma_{(\si,V,t)}\sm V(t)$.
\end{lemma}
\begin{proof}
The nearest point map $E\cup\bd_0E\to\bd_0E$ is $1$-Lipschitz by Proposition~\ref{m:prop:normal}(c) for $t=0$. It maps the curve to a curve in the class $\ga$.
\end{proof}

\section{Proper surfaces}\label{m:sec:local}

On $\cM$ the set $V$ is Delaunay and Theorem~\ref{thm:main} applies. By Lemma~\ref{l:lem:persist}, $\cM$ is open. Let $x\in\cM$. By the same lemma, for $y$ near $x$ the decomposition of $y$ is refined by one of finitely many triangulations $T$ of $S$, and each of them refines the decomposition of $x$. We write $z_e=s_e+i\theta_e$ for the complex shear at $e\in T$, that is, the logarithm of $-Z_k/Z_l$ in the notation of \eqref{eq:x0inf}. The functions $z_e$ are holomorphic near $x$. The sum of the $z_e$ around a vertex is constant and equal to $2\pi i$. For $y$ near $x$ let $h_T(y)\in\operatorname{Teich}(S,V_0)$ be the metric obtained by gluing ideal triangles according to $T$ with the shears $s_e(y)=\Re z_e(y)$. It depends real analytically on $y$. If $T$ refines the decomposition of $y$, then $h_T(y)=h(y)$.

\begin{proposition}\label{m:prop:C1}
The map $\Psi$ is $C^1$ on $\cM$, and its differential is invertible at every point of $\cM$.
\end{proposition}
\begin{proof}
Let $T,T'$ be two triangulations that refine the decomposition of $x$. We claim that $h_T$ and $h_{T'}$ have the same value and the same differential at $x$. Two triangulations of a polygon by diagonals are connected by flips, so we may assume that $T'$ is obtained by the flip of a diagonal $e$. Then $\theta_e(x)=0$. The complex shears of $T'$ are obtained from those of $T$ by $z'_{e'}=-z_e$ for the new diagonal, and by adding $\log(1+e^{z_e})$ or $-\log(1+e^{-z_e})$ to the shears of the sides of the quadrilateral. The shears of $h_T$ with respect to $T'$ are given by the same formulas with $z_e$ replaced by $s_e$. At $x$ the number $z_e=s_e$ is real, so the values agree. The derivative of $\Re\log(1+e^{z_e})$ is $\Re\bigl(\dot z_e/(1+e^{-s_e})\bigr)=\dot s_e/(1+e^{-s_e})$, which is the derivative of $\log(1+e^{s_e})$. This proves the claim.

Since $h(y)=h_T(y)$ for one of finitely many $T$ with the same $1$-jet at $x$, the map $h$ is differentiable at $x$ and $dh=dh_T$ there. This applies to all points $y$ near $x$, with a triangulation that depends on $y$. The differentials $dh_T$ are continuous and coincide at $x$. So $dh$ is continuous at $x$. The map $c$ is a smooth submersion. Let $u$ be in the kernel of $d\Psi$ at $x$. Then $u\in\cU$, and all $\dot s_e(u)$ vanish. By Corollary~\ref{cor:length}, $u=0$. The dimensions are equal.
\end{proof}

The corresponding fact for packings is \cite[Theorem 2.2]{LX}.

\begin{proposition}\label{m:prop:sign}
Fix orientations of $\mathcal X$ and of $\operatorname{Teich}(S)\times\operatorname{Teich}(S,V_0)$. The sign of $\det d\Psi$ is the same at all points of $\cM$.
\end{proposition}
\begin{proof}
Let $\mathcal X_c$ be the fibre of $\mathcal X$ over $c\in\operatorname{Teich}(S)$, a complex manifold with tangent spaces $\cU$. Penner \cite{Pen} expressed the Weil--Petersson form in the length coordinates of an ideal triangulation. With the notation of \eqref{eq:omegaA},
\[
 \omega_{\mathrm{WP}}(\dot h,\dot h')=k\,\Om(\dot l,\dot l'),
\]
where $\dot l,\dot l'$ are variations of the lengths $l_e$ for any variation of the horospheres. The constant $k\ne0$ is the same for all triangulations. By Lemma~\ref{lem:kerB} the right side does not depend on the horospheres. Let $x\in\cM\cap\mathcal X_c$ and $u,u'\in\cU$. By the proof of Proposition~\ref{m:prop:C1} we may compute $dh$ with a triangulation $T$ that refines the decomposition of $x$, so $\dot l=2\Re\la(u)$. Write $\la(u)=a+ib$ and $\la(u')=a'+ib'$. Proposition~\ref{prop:iso} gives $\Om(a,a')=\Om(b,b')$. By \eqref{eq:H},
\[
 \Im H(u,u')=-\tfrac12\bigl(\Om(a,a')+\Om(b,b')\bigr)=-\Om(a,a').
\]
Hence $\omega_{\mathrm{WP}}(dh\,u,dh\,u')=-4k\,\Im H(u,u')$. By Theorem~\ref{thm:main} there are complex linear coordinates $u_1,\dots,u_N$ on $\cU$, $N=3g-3+n$, with $H(u,u')=\sum\eps_j\bar u_ju'_j$, where $\eps_j=1$ for $3g-3$ indices and $\eps_j=-1$ for $n$ indices. The $N$-th exterior power of $\Im H$ is $(-1)^nN!$ times the volume form $\bigwedge_j(dx_j\wedge dy_j)$, which is positive for the complex orientation. So $dh|_{T\mathcal X_c}\colon\cU\to T\operatorname{Teich}(S,V_0)$ is an isomorphism, and it changes the complex orientation of $\cU$ and the orientation given by $\omega_{\mathrm{WP}}^N$ by a sign that depends only on $g$, $n$ and $k$.

The differential of $\Psi$ is block triangular with respect to the exact sequence $0\to T\mathcal X_c\to T\mathcal X\xrightarrow{dc}T\operatorname{Teich}(S)\to0$, with diagonal blocks $dh|_{T\mathcal X_c}$ and the identity. The complex orientations of the fibres, of the base and of $\mathcal X$ are compatible. This gives the claim, for all components of $\cM$ at once.
\end{proof}

\section{Continuity}\label{m:sec:cont}

\subsection{Convergence of the surfaces}
We use the convergence of configurations and Lemma~\ref{m:lem:contD}.

\begin{proposition}\label{m:prop:dist}
If $\xi_j\to\xi$, then $d_{\xi_j}\to d_\xi$ uniformly on compact subsets of $\tS_\xi\times\tS_\xi$. If $t=\infty$ and $t_j<\infty$ for all $j$, then the $d_{\xi_j}$-distance from a compact subset of $\tS_\xi$ to the lifts of $V_j$ tends to $\infty$.
\end{proposition}
\begin{proof}
Let $y_j\to y$ and $y'_j\to y'$ in $\tS_\xi$.

\emph{Upper bound.} Let $c$ be a Lipschitz curve from $y$ to $y'$ for which $\kappa_\xi\circ c$ has length at most $d_\xi(y,y')+\eps$, and let $L$ be its length for $\tau_\xi$. For $r>0$ the curve $p_\xi^r\circ c$ has length at most $\cosh r(d_\xi(y,y')+\eps)+L\sinh r$ by Lemma~\ref{m:lem:AB}. By Lemma~\ref{m:lem:contD} its developed image is contained in the half-spaces of $D_{\xi_j}(c(s))$ for large $j$, so it lifts to a curve in $W_{\xi_j}$. By Proposition~\ref{m:prop:normal}(c) its first coordinate in Proposition~\ref{m:prop:normal}(b) is a Lipschitz curve in $\tS_{\xi_j}$. Its projection to $\widetilde\Sigma_{\xi_j}$ is not longer by Proposition~\ref{m:prop:normal}(c). Write the curve in the coordinates of Proposition~\ref{m:prop:normal}(b) for $\xi_j$, and let $y_j^*$ be the first coordinate of its initial point $p_\xi^r(y)=p_{\xi_j}^{r_j}(y^*_j)$. We have $p_{\xi_j}^r(y_j)\to p^r_\xi(y)$, so the segment between these points is short and projects to a short curve from $\kappa_{\xi_j}(y_j)$ to $\kappa_{\xi_j}(y_j^*)$. The same holds at the other end. Hence $\limsup d_{\xi_j}(y_j,y_j')\le\cosh r(d_\xi(y,y')+\eps)+L\sinh r$. Let $r\to0$ and $\eps\to0$.

\emph{Lower bound.} Pass to a subsequence such that $d_{\xi_j}(y_j,y'_j)$ converges to $\ell<\infty$. Let $c_j\colon[0,1]\to\tS_{\xi_j}$ be Lipschitz curves from $y_j$ to $y'_j$ such that the length $\ell_j$ of $\kappa_{\xi_j}\circ c_j$ tends to $\ell$. We parametrize $c_j$ proportionally to the length of $\kappa_{\xi_j}\circ c_j$ plus $(j(1+L_j))^{-1}$ times the $\tau_{\xi_j}$-length, where $L_j$ is the $\tau_{\xi_j}$-length of $c_j$. Then $c_j$ is Lipschitz, and $\kappa_{\xi_j}\circ c_j$ is Lipschitz with a constant $\ell'_j\to\ell$.

(1) \emph{If the $c_j$ stay in a compact set $Y\subset\tS_\xi$, then $d_\xi(y,y')\le\ell$.} Choose a countable dense set $A\subset[0,1]$ containing $0,1$ and a subsequence with $c_j(s)\to c(s)$ for $s\in A$. Put $q(s)=[c(s)]\in\widetilde\Sigma_\xi$. We claim that $q$ is uniformly continuous on $A$. Otherwise there are $s_k,s'_k\in A$ with $s_k-s'_k\to0$ and $d_\xi(c(s_k),c(s'_k))\ge\eps_0$. Choosing $j=j(k)$ large we get arcs of $c_{j(k)}$ whose images under $\kappa_{\xi_{j(k)}}$ have length tending to $0$, and whose endpoints converge to points $a,a'\in Y$ with $d_\xi(a,a')\ge\eps_0$. By Lemma~\ref{m:lem:contD} every limit point of these arcs has the same value under $\kappa_\xi$ in $\HH^3$ as $a$. Let $O$ be a relatively compact neighbourhood of $F(a)$ whose boundary does not meet $\{\kappa_\xi=\kappa_\xi(a)\}$. If infinitely many of the arcs left $O$, they would have a limit point on $\bd O$, a contradiction. Since $O$ can be taken arbitrarily small, $a'\in F(a)$ and $d_\xi(a,a')=0$, a contradiction. Thus $q$ extends to a continuous curve in $\widetilde\Sigma_\xi$ from $[y]$ to $[y']$. Its image in $\HH^3$ is the limit of the developed curves $\kappa_{\xi_j}\circ c_j$, so its length is at most $\ell$. By Proposition~\ref{m:prop:surface}(e), $d_\xi(y,y')\le\ell$.

(2) \emph{The curves stay in a compact set.} The space $\widetilde\Sigma_\xi$ is a complete and locally compact length space, since it covers $\Sigma_\xi$. So its closed balls are compact, and their preimages in $\tS_\xi$ are compact. Let $O\subset\tS_\xi$ be open, relatively compact, and contain the preimage of the ball of radius $\ell+1$ about $[y]$. If $c_j$ leaves $O$ for infinitely many $j$, let $y_j^*\in\bd O$ be the first exit point. By (1), applied to the arcs up to $y^*_j$, a limit point $y^*\in\bd O$ satisfies $d_\xi(y,y^*)\le\ell$, a contradiction. This argument does not use that the endpoints $y_j'$ converge in $\tS_\xi$. For $t=\infty$ and $t_j<\infty$ it shows that a curve from $y_j$ to a lift of a point of $V_j$ cannot have bounded length, since it leaves $O$. This is the last statement.
\end{proof}

\subsection{Convergence of the conformal classes}
\begin{proposition}\label{m:prop:conf}
Let $x_j\to x$ in $\mathcal X$ and $t_j\to t$ in $[0,\infty]$, $t_j>0$. If $t=0$, assume that the points $r_\si(v_i)$ are distinct for $x=(\si,V)$. Then $h_{t_j}(x_j)\to h_t(x)$ in $\operatorname{Teich}(S,V_0)$.
\end{proposition}
Hence $h_t(x)$ is jointly continuous on $\mathcal X\times(0,\infty]$, and also at the points $(x,0)$ for which $h_0(x)$ is defined. In particular $\Psi$ is continuous.
\begin{proof}
Represent the pairs by structures on $S$ with marked set $V_0$, and let $\xi_j,\xi$ be the configurations. Let $\Sigma_\xi^*$ be the surface without the marked points $\kappa_\xi(v_i)$. These points are distinct. Let $Y\subset\Sigma^*_\xi$ be a compact subsurface which is a deformation retract, and $Y'$ a larger one.

\emph{Step 1: almost isometric embeddings.} Choose $\rho>0$ such that all balls of radius $20\rho$ in $\Sigma_\xi$ with centres in $Y'$ are embedded hyperbolic disks without marked points. By Proposition~\ref{m:prop:dist}, for large $j$ the points $\kappa_{\xi_j}(y)$ with $\kappa_\xi(y)\in Y'$ have distance at least $10\rho$ from the marked points $\kappa_{\xi_j}(v_i)$. If $t=\infty$ and $t_j<\infty$, this is the last statement of that proposition. The $4\rho$-ball in $\Sigma_{\xi_j}$ about $\kappa_{\xi_j}(y)$ is then an embedded hyperbolic disk. Otherwise there is a simple geodesic loop $\beta$ at $\kappa_{\xi_j}(y)$ of length less than $8\rho$. By Proposition~\ref{m:prop:surface}(a) there is a homeomorphism $g_j$ from $S_{\xi_j}$ to $\Sigma_{\xi_j}$ that is as close to $\kappa_{\xi_j}$ as we like. The points of the loop $g_j^{-1}(\beta)$ have $d_{\xi_j}$-distance less than $5\rho$ from $y$. By Proposition~\ref{m:prop:dist} and part (2) of its proof they stay in a compact subset of $S_\xi$, and their $d_\xi$-distance from $y$ is less than $9\rho$ for large $j$. So $g_j^{-1}(\beta)$ lies in the preimage under $\kappa_\xi$ of the ball of radius $9\rho$ about $\kappa_\xi(y)$. This is an open disk in $S\sm V_0$, since $\kappa_\xi$ is cell-like. Hence $\beta$ bounds a disk without marked points, which contradicts the Gauss--Bonnet formula.

Let $b_1,\dots,b_m$ be a $\rho/4$-net in $Y'$, $b_k=\kappa_\xi(y_k)$. By Proposition~\ref{m:prop:dist} there are isometries $I_{k,j}$ from the $2\rho$-ball about $b_k$ to the $2\rho$-ball about $\kappa_{\xi_j}(y_k)$, such that $I_{k,j}(\kappa_\xi(y))$ and $\kappa_{\xi_j}(y)$ have distance at most $\eps_j\to0$, uniformly in $y$: maps between hyperbolic disks that change distances by a quantity tending to $0$ and have almost dense image are close to isometries. The $I_{k,j}$ preserve the orientation, because $\kappa_\xi$ and $\kappa_{\xi_j}$ are limits of orientation preserving homeomorphisms. On overlaps $I_{k,j}$ and $I_{k',j}$ are isometries of hyperbolic disks at distance at most $2\eps_j$, so they are $C\eps_j$-close in $C^1$. With a smooth partition of unity $(\chi_k)$ on $Y'$ let $f_j(b)$ be the hyperbolic centre of mass of the points $I_{k,j}(b)$ with weights $\chi_k(b)$. Then $f_j\colon Y'\to\Sigma_{\xi_j}$ is smooth, its differential is $C\eps_j$-close to an isometry, and $f_j\circ\kappa_\xi$ is uniformly close to $\kappa_{\xi_j}$. It is injective on balls of radius $\rho/2$, and by the convergence of the distances it separates points at distance at least $\rho/2$. So $f_j$ is an embedding into $\Sigma^*_{\xi_j}$ whose quasiconformal dilatation tends to $1$. It is compatible with the markings, since it is close to $\kappa_{\xi_j}\circ\kappa_\xi^{-1}$ and the curves in $S\sm V_0$ can be moved into the preimage of $Y$.

\emph{Step 2: passage to the limit.} Exhaust $\Sigma^*_\xi$ by such $Y'$. By a diagonal choice we get embeddings $f_j\colon Y_j\to\Sigma^*_{\xi_j}$ with $\bigcup Y_j=\Sigma^*_\xi$ and dilatation tending to $1$. The marked points have punctured neighbourhoods which are conformal to punctured disks, since the metric there is that of a cone, a cusp or a smooth point. Let $m_j=h_{t_j}(x_j)$ and $m=h_t(x)$, regarded as complete hyperbolic metrics on the punctured surfaces, with holonomies $\varrho_j,\varrho\colon\pi_1(S\sm V_0)\to\mathrm{PSL}_2(\R)$. Lift $f_j$ to equivariant maps $\tilde f_j$ from subsets of $\HH^2$, which exhaust $\HH^2$, to $\HH^2$, normalized by $\tilde f_j(b_0)=b_0$. Quasiconformal maps into $\HH^2$ with bounded dilatation are equicontinuous on compact sets for the hyperbolic metrics. So $\varrho_j(\ga)$ moves $b_0$ by a bounded amount for each $\ga$. After passing to a subsequence $\varrho_j\to\varrho_\infty$ and $\tilde f_j\to\tilde f$ locally uniformly. The map $\tilde f$ is $\varrho_\infty$-equivariant. The limit $\varrho_\infty$ of discrete faithful representations of a nonabelian free group is discrete and faithful, and hence $\tilde f$ is not constant. As the dilatations tend to $1$, $\tilde f$ is holomorphic. Peripheral elements are parabolic for $\varrho_j$, so they have trace $\pm2$ and are nontrivial for $\varrho_\infty$, hence parabolic. The type of the surface $R=\HH^2/\varrho_\infty$ is not known at this point. The induced map $f\colon\Sigma_\xi^*\to R$ is injective. Otherwise $\tilde f(p)=\tilde f(q)$ for two points $p\neq q$, after replacing $q$ by a translate. Choose disjoint disks about $p$ and $q$. As $\tilde f$ is open and $\tilde f_j\to\tilde f$ uniformly near $p$ and $q$, the value $\tilde f(p)$ is attained by $\tilde f_j$ in both disks for large $j$. But $\tilde f_j$ is injective, since $f_j$ is an embedding that induces an isomorphism of fundamental groups. Small loops around a puncture of $\Sigma^*_\xi$ are mapped to loops of a parabolic class, whose hyperbolic lengths tend to $0$ by the Schwarz lemma. Thus $f$ maps a neighbourhood of the puncture into a cusp of $R$ and extends to a holomorphic map from the closed surface $\overline\Sigma_\xi$ into $R$ with $n$ cusps filled in. This map is injective, open, and has compact image, so it is an isomorphism. In particular $R$ has genus $g$ and $n$ cusps, and $f$ maps punctures to punctures. It is compatible with the markings. Hence $m_j\to m$ for the subsequence, and therefore for the whole sequence.
\end{proof}

\subsection{Lipschitz estimate}
For the measure of the exceptional set we need a rate. Let $Q\subset\mathcal X$ be a compact ball with developing maps $\dev_x$ as in Section~\ref{m:sec:space}, and $|x-x'|$ the distance in a chart. For $x,x'\in Q$ and $y\in\tS$ let $M_y=M_y^{x,x'}$ be the M\"obius map that has at $\dev_x(y)$ the same value and the same derivatives $\bd$ and $\bd^2$ as the germ of $\dev_{x'}\circ\dev_x^{-1}$. This is possible since $\bd\ne0$ for an orientation preserving local diffeomorphism. The definition is natural with respect to composition with M\"obius maps on both sides, so $M_{\ga y}=\hol_{x'}(\ga)M_y\hol_x(\ga)^{-1}$. Also $M_y$ is smooth in $(x,x',y)$ and $M^{x,x}_y=1$.

\begin{lemma}\label{m:lem:shrink}
There are $\delta_0>0$ and $C$ such that the following holds for all $x,x'\in Q$ with $\delta=|x-x'|\le\delta_0$. Let $D$ be a round disk for $\si_x$, $y\in D$, and $m$ a M\"obius map with $m(\DD)=\dev_x(D)$, $m(0)=\dev_x(y)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a round disk $D'$ for $\si_{x'}$ with $y\in D'\subset D$ and $\dev_{x'}(D')=M_y\,m(\{|\omega|<1-C\delta\})$.
\item Let $v\in T_y\tS$, and let $|v|_D$ be its norm for $\rho_D$. The M\"obius field $M_y^{-1}dM_y(v)$ has norm at most $C\delta|v|_D$ at the points $p_D^r(y)$, $0\le r\le1$.
\end{enumerate}
\end{lemma}
The disk $D$ is not assumed to be relatively compact, and the constants do not depend on it.
\begin{proof}
Let $\phi\colon\DD\to D$ be the inverse of $m^{-1}\circ\dev_x$, and $F=m^{-1}M_y^{-1}\dev_{x'}\circ\phi\colon\DD\to\CP$. We show that
\begin{equation}\label{m:eq:F}
 |F(\omega)-\omega|\le C_1\delta\qquad\text{for }|\omega|\le1-\delta.
\end{equation}

\emph{Local form.} Let $\omega_0\in\DD$ and $d=1-|\omega_0|$. Choose $\ga\in\Ga$ such that $\ga\phi(\omega_0)$ lies in a fixed compact fundamental set. Near this point $\dev_{x'}=G\circ\dev_x$ with $G=\mathrm{id}+g$ and $|g|_{C^3}\le C\delta$ in one of finitely many affine coordinates, on disks of a fixed radius. The map $N=\hol_x(\ga)\circ m$ is a M\"obius map, and near $\omega_0$ the map $F$ is the composition of $G\circ N$ with a M\"obius map. By the Schwarz--Pick lemma for $\ga\phi\colon\DD\to\tS$, the map $N$ sends the disk of radius $\eps d$ about $\omega_0$ into the fixed disk, for a fixed $\eps>0$, and $|N'(\omega_0)|\le C/d$. Since $N$ is univalent there, $|N''/N'|\le C/d$ and $|N'''/N'|\le C/d^2$ at $\omega_0$.

\emph{Rays.} For a curve $\beta(r)$ in $\C$ with $\beta'\ne0$ let $\mathcal S\beta=\beta'''/\beta'-\frac32(\beta''/\beta')^2$. This is invariant under M\"obius maps, so it is defined for curves in $\CP$, and it vanishes for $r\mapsto N(re^{i\vartheta})$. Let $\beta(r)=F(re^{i\vartheta})$. Inserting $G\circ N=N+g\circ N$ and the bounds for $N$ we find that the first, second and third derivatives of $g\circ N$ along the ray are at most $C\delta|N'|$, $C\delta|N'|/d$ and $C\delta|N'|/d^2$. Hence
\[
 |\mathcal S\beta(r)|\le C\delta(1-r)^{-2}.
\]
At $r=0$ we have $\beta(0)=0$. The derivatives $F_{\omega}(0)=1$, $F_{\omega\omega}(0)=0$ hold by the definition of $M_y$. The local form with $\omega_0=0$, $d=1$ shows in the same way that $F_{\bar\omega}$, $F_{\omega\bar\omega}$ and $F_{\bar\omega\bar\omega}$ are $O(\delta)$ at $0$. So $\beta'(0)=e^{i\vartheta}+O(\delta)$ and $\beta''(0)=O(\delta)$.

\emph{Integration.} Let $f$ be the solution of $f''+\frac12(\mathcal S\beta)f=0$ with $f(0)^{-2}=\beta'(0)$ and $f'(0)=-\frac12\beta''(0)f(0)^3$. Then $\beta'=f^{-2}$ as long as $f\neq0$. As long as $|f|\le2$ and $r\le1-\delta$ we have $|f''|\le C\delta(1-r)^{-2}$, so $|f'|\le C\delta(1-r)^{-1}$ and
\[
 |f(r)-f(0)|\le C\delta\Bigl(1+\log\frac1{1-r}\Bigr)\le C\delta\Bigl(1+\log\frac1\delta\Bigr).
\]
For small $\delta$ the right side is less than $\frac12$, so the bound persists up to $r=1-\delta$ and $f$ has no zero. Since $\int_0^1\log\frac1{1-r}\,dr<\infty$, integration of $\beta'=e^{i\vartheta}+O(\delta(1+\log\frac1{1-r}))$ gives \eqref{m:eq:F}.

(a) Let $|\zeta|<1-(C_1+2)\delta$. By \eqref{m:eq:F} the map $F-\zeta$ has winding number $1$ on the circle $|\omega|=1-\delta$. Since $F$ is an orientation preserving local diffeomorphism, $\zeta$ has exactly one preimage in $|\omega|<1-\delta$. So the disk of radius $1-(C_1+2)\delta$ lifts through $F$ to a subset of $\DD$ containing $0$. Its image under $\phi$ is $D'$.

(b) With $\omega_0=0$ and $N$ as above, the field $\hol_x(\ga)_*(M_y^{-1}dM_y(v))$ is $\mu(\zeta)\bd_\zeta$ with a quadratic polynomial $\mu$ in $\zeta-N(0)$, whose coefficients are at most $C\delta|N'(0)||v|_D$. In the coordinate $\omega$ this field is $\mu(N(\omega))/N'(\omega)$. By the bounds for $N$ at $0$, its value and its first two derivatives at $\omega=0$ are at most $C\delta|v|_D$. These three numbers determine the field. In the coordinate $\omega$ the point $p_D^r(y)$ is at distance $r\le1$ from the centre of the unit half-sphere.
\end{proof}

\begin{lemma}\label{m:lem:bend}
Let $x=(\si,V)\in\mathcal X$, let $\alpha$ be a class of closed curves in $S\sm V$, not trivial and not peripheral, and let $L$ be the infimum of the $\tau_x$-lengths of the curves in $\alpha$. There is a Lipschitz curve $c$ in the class $\alpha$ such that $\kappa\circ c$ is the closed geodesic of $h(x)$ in $\alpha$, of length $\ell_\alpha(x)$, and the $\tau_x$-length of $c$ is at most $\ell_\alpha(x)+L$.
\end{lemma}
\begin{proof}
By \cite[Chapter II.1]{EM}, applied to the convex sets in the proof of Proposition~\ref{m:prop:surface}(b), $\Sigma=\Sigma(\si,V)$ is a pleated surface with a measured bending lamination $\mu$. The transverse measure of an arc is the limit of the sums $\sum\theta_i$ of the angles between consecutive support planes under refinement of the subdivision; at a leaf with an atom one also inserts intermediate support planes. Let $\hat\alpha$ be the closed geodesic. If it is a leaf of $\mu$ or disjoint from $\mu$, then it has a lift $c$ along which the normal vector is parallel, and the $\tau_x$-length of $c$ is $\ell_\alpha(x)$. Otherwise it is transverse to $\mu$. Then $c=\kappa^{-1}(\hat\alpha)$ is a closed curve, since the fibres are points and arcs that cross the strips of the atoms.

Choose consecutive points $y_i$ on $c$, so close to each other that the angle $\theta_i$ between the planes $P_i$ of $D_i=D(y_i)$ and $P_{i+1}$ is at most $\eps$. Put $a_i=\kappa(y_i)$. The points $a_i\in P_i$ and $a_{i+1}\in P_{i+1}$ lie behind both planes. In the plane that contains $a_i$, $a_{i+1}$ and the normal at $a_i$ there is a path from $a_i$ to $a_{i+1}$ in $P_i\cup P_{i+1}$ outside the hull, of length $e_i\le(1+C\eps)\dist(a_i,a_{i+1})$. Move the foot along $P_i$ to the line $P_i\cap P_{i+1}$ with the disk $D_i$, then rotate the plane about this line by $\theta_i$, then move along $P_{i+1}$. The rotating disks are contained in $D_i\cup D_{i+1}$, so they are empty. The endpoints of the normal rays form a curve from $y_i$ to $y_{i+1}$, whose length, measured at each time in the metric $\rho_D$ of the current disk, is $e_i+\theta_i$. As $\tau_x\le\rho_D$, the $\tau_x$-distance from $y_i$ to $y_{i+1}$ is at most $e_i+\theta_i$. Summing and refining we see that $c$ is rectifiable with $\tau_x$-length at most $\ell_\alpha(x)+\mu(\hat\alpha)$. After a change of parameter it is Lipschitz.

It remains to show $\mu(\hat\alpha)\le L$. Let $\beta$ be a closed Lipschitz curve in the class $\alpha$ with $\tau_x$-length at most $L+\eps$. The curve $\kappa\circ\beta$ need not be transverse to $\mu$, so we replace it by a geodesic polygon. Choose consecutive points $z_i$ on $\beta$ and let $\beta_i$ be the short geodesic arc on $\Sigma$ from $\kappa(z_i)$ to $\kappa(z_{i+1})$. We regard the universal covering $\widehat S$ of $S\sm V$ as a simply connected surface with the projective structure given by $\dev$. Its round disks are the lifts of the empty round disks, its maximal disks are the disks $D_x(y)$, and its pleated boundary is the universal covering of $\Sigma$. The disk $D_x(y)$ is the maximal disk whose stratum contains $y$: a disk of minimal density at $y$ is maximal, and by \cite{KP} the maximal disk whose stratum contains $y$ is the one of minimal density at $y$. The facts quoted before Lemma~\ref{g:lem:side} hold for every simply connected projective surface of hyperbolic type \cite{KP}. The proof of Lemma~\ref{g:lem:roof} uses only these facts and that the surface is simply connected and contains no sphere or copy of $\C$. So the lemma applies to $\widehat S$. If the points are close, then $D_x(z_i)$ and $D_x(z_{i+1})$ intersect. Hence the bending measure of $\beta_i$, measured from the plane of $D_x(z_i)$ to that of $D_x(z_{i+1})$, is at most the angle of these planes. By Lemma~\ref{m:lem:AB} the covariant derivative of the normal has norm at most $|\beta'|_{\tau_x}$. In the space $\R^{3,1}$ of the hyperboloid model the derivative of the normal along $\beta$ is this covariant derivative, because $(\kappa\circ\beta)'$ is orthogonal to the normal. It lies in the tangent space at $\kappa\circ\beta$, on which the form is positive definite, and these spaces are close to each other for close points. Hence the angle is at most $1+\eps$ times the $\tau_x$-length of $\beta$ between the two points, if the points are close enough. At each corner of the polygon the same plane is used for both arcs. The polygon is in the class $\alpha$, and its arcs are transverse to $\mu$ or lie in leaves or flat pieces. Its lifts cross every leaf that the corresponding lift of $\hat\alpha$ crosses, with the full weight of an atom. Therefore $\mu(\hat\alpha)\le(1+\eps)(L+\eps)$, and $\eps$ is arbitrary.
\end{proof}

\begin{proposition}\label{m:prop:lip}
For every $\alpha$ as in Lemma~\ref{m:lem:bend} the function $x\mapsto\ell_\alpha(x)$ is locally Lipschitz on $\mathcal X$. The map $\Psi$ is locally Lipschitz.
\end{proposition}
\begin{proof}
Let $Q$, $\delta_0$, $C$ be as in Lemma~\ref{m:lem:shrink}, $x,x'\in Q$ and $\delta=|x-x'|\le\delta_0$. The numbers $L$ of Lemma~\ref{m:lem:bend} are bounded on $Q$, since a fixed curve in $S\sm V_0$ is covered by finitely many embedded disks that are empty round disks up to small changes for $x\in Q$. Let $c$ be the curve of Lemma~\ref{m:lem:bend} for $x$, lifted to $\tS\sm X$. Put $r=2C\delta$; we may assume $r\le1$ and $-\log(1-C\delta)<r$. Consider
\[
 \Phi(s)=M_{c(s)}\bigl(\dev_x p_x^r(c(s))\bigr)\in\HH^3 .
\]
Let $D(s)=D_x(c(s))$ and let $D(s)'$ be the disk of Lemma~\ref{m:lem:shrink}(a) with $y=c(s)$. It is contained in $D(s)$, so it contains no point of $X$. In the coordinate $\omega$ the half-space over $\{|\omega|<1-C\delta\}$ contains the points of the axis at distance more than $-\log(1-C\delta)$ from the unit half-sphere. Therefore $\Phi(s)\in\dev_{x'}(H_{D(s)'})$, and $\Phi(s)$ lifts to a point of $H_{D(s)'}\subset W_{x'}$. The lift is continuous, because for close parameters $s,s_1$ the disks $D(s)'$ and $D(s_1)'$ both contain $c(s_1)$ and the inverse branches agree. By the equivariance of $M$ it defines a closed curve in $W_{x'}/\Ga$. Moving $\Phi(s)$ along the ray in $H_{D(s)'}$ that ends at $c(s)$, we see that the first coordinate of $\Phi$ in Proposition~\ref{m:prop:normal}(b) is a Lipschitz curve in $S\sm V_0$, by part (c) of that proposition, and is freely homotopic to $c$. By Lemma~\ref{m:lem:AB} and Lemma~\ref{m:lem:shrink}(b),
\[
 |\Phi'|\le|(p_x^r\circ c)'|+C\delta|c'|_{\tau_x}\le\cosh r\,|(\kappa\circ c)'|+(\sinh r+C\delta)\,|c'|_{\tau_x}.
\]
Integrating and projecting to $\Sigma(x')$ we get $\ell_\alpha(x')\le\ell_\alpha(x)+C'\delta$, with $C'$ depending only on $Q$ and $\alpha$, since $\ell_\alpha(x)\le L$. Exchange $x$ and $x'$.

The traces of finitely many elements of $\pi_1(S\sm V_0)$ generate the functions on the character variety, and at irreducible representations their differentials span the cotangent space. Traces of peripheral elements are constant on $\operatorname{Teich}(S,V_0)$. So near each point of $\operatorname{Teich}(S,V_0)$ suitable functions $\ell_\alpha$ are smooth local coordinates. Since $h$ is continuous by Proposition~\ref{m:prop:conf}, it is locally Lipschitz. The map $c$ is smooth.
\end{proof}

\section{Degenerate surfaces}\label{m:sec:deg}

Let $\mu_\si$ be the bending lamination of $\bd_0E(\si)$, a measured geodesic lamination on $(S,w(\si))$. We use two theorems.

\emph{Thurston} (see \cite{KT92}). The grafting map $\mathrm{Gr}\colon\mathcal{ML}(S)\times\operatorname{Teich}(S)\to\mathcal C(S)$ is a homeomorphism. Its inverse is $\si\mapsto(\mu_\si,w(\si))$.

\emph{Dumas and Wolf} \cite[Theorem 1.1]{DW}. For each $w\in\operatorname{Teich}(S)$ the map $\mu\mapsto\mathrm{gr}_\mu(w)=c(\mathrm{Gr}(\mu,w))$ is a homeomorphism $\mathcal{ML}(S)\to\operatorname{Teich}(S)$.

For fixed $\mu$ the corresponding statement is the theorem of Scannell and Wolf \cite{SW02}.

The next lemma and its proof are contained in the proof of \cite[Corollary 3.5]{LL}.

\begin{lemma}\label{m:lem:G}
The map $G\colon\mathcal C(S)\to\operatorname{Teich}(S)\times\operatorname{Teich}(S)$, $\si\mapsto(c(\si),w(\si))$, is a homeomorphism.
\end{lemma}
\begin{proof}
The map $(\mu,w)\mapsto(\mathrm{gr}_\mu(w),w)$ is continuous, and it is bijective by the theorem of Dumas and Wolf for each fixed $w$. Both sides are homeomorphic to $\R^{12g-12}$. By invariance of domain it is a homeomorphism. Compose it with $\mathrm{Gr}^{-1}$.
\end{proof}

\begin{lemma}\label{m:lem:thin}
If $(\si,V)\in\mathcal N$, there is a simple closed geodesic $\ga$ of $w(\si)$ with $i(\ga,\mu_\si)=0$.
\end{lemma}
\begin{proof}
For $y\in\tS$ let $D_0(y)=D_{(\si,V,0)}(y)$. If $\mu_\si=0$, then $D_0(y)=\tS$ for all $y$. This disk is not empty, so $(\si,V)\notin\mathcal N$ by Lemma~\ref{m:lem:proper}. Let $\mu_\si\ne0$, and suppose that there is no such $\ga$. Then the support $\lambda$ of $\mu_\si$ has no closed leaf, it is minimal, and it fills $S$: otherwise a closed leaf or a boundary curve of the subsurface filled by a minimal component would be such a $\ga$. So $\mu_\si$ has no atoms, and the complementary regions of $\lambda$ are ideal polygons. The support plane at every point of $\bd_0\tE$ is unique, and $\kappa_0=\kappa_{(\si,V,0)}\colon S\to\bd_0E$ is a homeomorphism.

Let $A\subset S$ be the set of points whose lifts $y$ have an empty disk $D_0(y)$. It is closed by Lemma~\ref{m:lem:contD}, since limits of empty disks are empty. It is nonempty by Lemma~\ref{m:lem:proper}. The disk $D_0(y)$ is the same for all points of a leaf of the lift of $\lambda$ and for all points of a closed complementary polygon. So $\kappa_0(A)$ contains a leaf of $\lambda$. Leaves of $\lambda$ are dense in $\lambda$, so $\lambda\subset\kappa_0(A)$. The support plane at a boundary leaf of a complementary polygon is the plane of the polygon. Hence $\kappa_0(A)$ contains all polygons, and $A=S$. But $D_0(y)$ is not empty for $y\in X$, a contradiction.
\end{proof}

\begin{proposition}\label{m:prop:N}
$\mathcal N$ is closed in $\mathcal X$. The sets $\mathcal N\subset\mathcal X$ and $\Psi(\mathcal N)\subset\operatorname{Teich}(S)\times\operatorname{Teich}(S,V_0)$ have measure zero.
\end{proposition}
\begin{proof}
Let $x_j\to x$ with $x_j\in\mathcal N$, and let $y_j$ be points with $D_{(x_j,\infty)}(y_j)=D_{(x_j,0)}(y_j)$. After applying elements of $\Ga$ we may assume $y_j\to y\in\tS$. If $y\in X$, then $D_{(x_j,0)}(y_j)$ converges to a disk that contains $y$, and so it contains a point of $X$ for large $j$. This is impossible for an empty disk. So $y\notin X$, and $D_{(x,\infty)}(y)=D_{(x,0)}(y)$ by Lemma~\ref{m:lem:contD}. Hence $x\in\mathcal N$.

Let $x=(\si,V)\in\mathcal N$ and $\ga$ as in Lemma~\ref{m:lem:thin}. A lift of $\ga$ is a leaf of the bending lamination or is contained in the closure of a flat piece. In both cases $\hol(\ga)$ preserves a line in $\HH^3$, a support plane containing it, which is the extreme one if the leaf is an atom, and the two sides of this plane and of the line in the plane. So $\hol(\ga)$ is a translation along the line without rotation, and $\operatorname{tr}^2\hol(\ga)$ is real. The function $f_\ga(\si)=\operatorname{tr}^2\hol_\si(\ga)$ is holomorphic on the connected complex manifold $\mathcal C(S)$. It is not constant, because it is equal to $4\cosh^2(\ell_\ga/2)$ on the Fuchsian structures. Hence $\{\Im f_\ga=0\}$ is a proper real analytic subset, and has measure zero. Its preimage in $\mathcal X$ has measure zero since $\mathcal X\to\mathcal C(S)$ is a submersion. There are countably many classes $\ga$, so $\mathcal N$ has measure zero. By Proposition~\ref{m:prop:lip}, $\Psi$ is locally Lipschitz between manifolds of the same dimension. Hence $\Psi(\mathcal N)$ has measure zero.
\end{proof}

\begin{proposition}\label{m:prop:example}
$\mathcal N\ne\emptyset$ for all $g\ge2$ and $n\ge1$.
\end{proposition}
\begin{proof}
Let $\ga$ be a simple closed geodesic for some $w\in\operatorname{Teich}(S)$, let $t>\pi$, and $\si=\mathrm{Gr}(t\ga,w)$. By the definition of grafting along a closed geodesic, $S$ contains an annulus $A$ whose lift to $\tS$ is developed by $\exp$ from the strip $\{s=x+iy:0<y<t\}$, with $\ga$ acting by $s\mapsto s+\ell_\ga(w)$. The set $D=\{|y-t/2|<\pi/2\}$ is contained in the strip. The map $\exp$ is injective on it, and its image is a half-plane. So $D$ is a round disk in $\tS$. It is invariant under a translation, hence not relatively compact. Choose $n$ distinct points $V$ in the nonempty open set $S\sm\overline A$, and any marking relative to $V_0$. Then $D$ is empty, $V$ is not Delaunay, and $(\si,V)\in\mathcal N$ by Lemma~\ref{m:lem:proper}.
\end{proof}

\begin{remark}
For weights $t<\pi$ close to $\pi$ the support disks of the grafted leaf leave the annulus $A$ only in a thin collar. If $V$ avoids this collar, the pair is again in $\mathcal N$, also after adding to $t\ga$ a lamination disjoint from $\ga$ and the collar. This suggests that $\mathcal N$ has parts of codimension one. By Corollary~\ref{m:cor:cell} the set $\cM$ is connected, so $\mathcal N$ does not separate $\mathcal X$.
\end{remark}

\section{Properness and degree}\label{m:sec:degree}

For $0<t\le\infty$ let $\Psi_t(x)=(c(x),h_t(x))$, so that $\Psi_\infty=\Psi$. By Proposition~\ref{m:prop:conf} the map $(x,t)\mapsto\Psi_t(x)$ is continuous on $\mathcal X\times(0,\infty]$.

For a fixed metric $h$ and proper surfaces, relative compactness in the space of pleated surfaces is \cite[Corollary 3.5]{LL}. Step 1 of the next proof follows the same route.

\begin{proposition}\label{m:prop:compact}
Let $x_j=(\si_j,V_j)\in\mathcal X$ and $t_j\in(0,\infty]$, $t_j\to t\in[0,\infty]$, and suppose that $\Psi_{t_j}(x_j)$ converges in $\operatorname{Teich}(S)\times\operatorname{Teich}(S,V_0)$. Then a subsequence of $x_j$ converges in $\mathcal X$ to some $x=(\si,V)$. If $t=0$, the points $r_\si(v_i)$ are distinct.
\end{proposition}
\begin{proof}
Let $\hat h_j$ be the complete hyperbolic metric on $S\sm V_0$ in the class $h_{t_j}(x_j)$, and $\hat h_j\to\hat h$.

\emph{Step 1: the structures $\si_j$.} If $t_j<\infty$, the metric of $\Sigma_{\xi_j}$ is $e^{2u}\hat h_j$ with $\Delta u=e^{2u}-1$ away from the marked points, and $u\to-\infty$ at the marked points, which are cusps for $\hat h_j$. At a maximum of $u$ we have $e^{2u}-1\le0$. Hence $u\le0$. With Lemma~\ref{m:lem:retract} we get, for all $j$, $\ell_\ga(w(\si_j))\le\ell_{\hat\ga}(\hat h_j)$ for every closed curve $\hat\ga$ in $S\sm V_0$ with image $\ga$. So the lengths of a filling system of curves for $w(\si_j)$ are bounded, and $w(\si_j)$ stays in a compact set. The bound does not depend on $t_j$. As $c(\si_j)$ converges, $\si_j\to\si$ for a subsequence by Lemma~\ref{m:lem:G}. After passing to a further subsequence $V_j\to V$ in $S^n$.

\emph{Step 2: collisions, $t<\infty$.} Suppose that the points $v_i(t)$, $i\in I$, coincide in $E\cup\bd_0E$ for a maximal set $I$ with at least two elements, for suitable lifts. For $t>0$ this means that the points $v_i\in V$, $i\in I$, coincide. For $t=0$ it means $r_\si(v_i)=r_\si(v_k)$ for $i,k\in I$. We apply Proposition~\ref{m:prop:dist} to the limit configuration $\xi$, whose points need not be distinct. It shows that the distances on $\Sigma_{\xi_j}$ converge uniformly on $S$. So there are $\eps_j\to0$ such that the marked points with index in $I$ have distance at most $\eps_j$ from one of them, $a_j$. For a fixed small $\rho$ the $\rho$-ball about $a_j$ contains no other marked point and is contained in an embedded disk $\Delta$ in $S$, up to the map $\kappa_{\xi_j}$. Let $f$ be the distance from $a_j$. The curvature of $\Sigma_{\xi_j}$ is at least $-1$ in the sense of Alexandrov, since the cone angles are at most $2\pi$. Hence the ball $\{f<s\}$ has area at most $Cs^2$ for $s\le\rho$. The connected set $\{f\le\eps_j\}$, with the disks it bounds in $\Delta$ added, and the component of $\{f\ge\rho\}$ that contains $\bd\Delta$, with the exterior of $\Delta$ added, are the two sides of an annulus $A_j$. On $A_j$ use the metric $|df|/f$ where $\eps_j<f<\rho$, and the metric $0$ at the points of $A_j$ with $f\ge\rho$ or $f\le\eps_j$. Curves that join the two sides have length at least $\log(\rho/\eps_j)$, and the area is at most $C\log(\rho/\eps_j)$ by summation over dyadic rings. Therefore the modulus of $A_j$ is at least $C^{-1}\log(\rho/\eps_j)$ and tends to $\infty$.

\emph{Step 3: collisions, $t=\infty$.} Suppose that $v_i\to v$ exactly for $i\in I$, $|I|\ge2$. Take projective charts for $\si_j$, converging to one for $\si$, in which $v=0$ and $B=\{|z|<\rho\}$ embeds in $S$ and contains no $v_k$ with $k\notin I$. Then $H_B$ embeds in $E(\si_j)$. In upper half-space coordinates $q=(z,\eta)$ all points $v_i(t_j)$, $i\in I$, satisfy $|q|\le\eps_j$, with $\eps_j\to0$, and for large $j$ the other points $v_k(t_j)$ are not in $H_B$. Let $q\in H_B$ with $|q|=s$ and $|z|=s\sin\varphi$. The disk $D$ with diameter $[2\eps_j,\rho]$ on the ray through $z$ is admissible, and a computation shows that $q\in H_D$ if $\sin\varphi>s/\rho+2\eps_j/s$. So for $C\eps_j\le s\le\rho/C$ the hull meets the hemisphere $\{|q|=s\}$ only at small angle from the vertical axis. The hull in $H_B$ is convex. Its intersection with the plane $\{|q|=s\}$ is a compact convex set. It has at least two points. Indeed, let $i\in I$, $D_0=D_{(\si_j,V_j,0)}(v_i)$, and let $I_0$ be a segment in $\bd_0\tE\cap P_{D_0}$ that contains $v_i(0)$ in its interior, as in Lemma~\ref{m:lem:fibres}. By (F2), and by a limit if $t_j=\infty$, the segments from $v_i(t_j)$ to the points of $I_0$ are in the hull. They start in $\{|q|<s\}$ and end outside $H_B$, so they cross $\{|q|=s\}$, in different points. Hence $\Sigma_{\xi_j}$ meets this plane in one closed curve, which is run twice if the convex set is a segment. The part of $\Sigma_{\xi_j}$ with $C\eps_j<|q|<\rho/C$ is an annulus $A_j$. The function $\log|q|$ is $1$-Lipschitz for the hyperbolic metric. The part of $\Sigma_{\xi_j}$ between $|q|=s$ and $|q|=es$ is contained in the boundary of a convex set of bounded diameter, so it has bounded area. Curves joining the ends of $A_j$ have length at least $\log(\rho/\eps_j)-C$. Hence the modulus of $A_j$ is at least $C^{-1}\log(\rho/\eps_j)-C$, and tends to $\infty$.

\emph{Step 4: no collision.} In Steps 2 and 3 the core of $A_j$ bounds a disk in $S$ that contains exactly the marked points with index in $I$, at least two of them. The other side has genus $g\ge2$. So the core is neither trivial nor peripheral in $S\sm V_0$. Its geodesic has length at most $\pi$ divided by the modulus for $\hat h_j$. This tends to $0$, although $\hat h_j$ converges, and the shortest length of a closed geodesic is a continuous positive function on $\operatorname{Teich}(S,V_0)$. This is a contradiction. Hence $V$ consists of distinct points, for $t=0$ even with distinct images under $r_\si$.

\emph{Step 5: the marking.} There are $b_j\in\mathcal{PB}$ and $x'_j\in\mathcal X$ with $x_j=b_jx'_j$ and $x'_j\to x'\in\mathcal X$ over $(\si,V)$. By Proposition~\ref{m:prop:conf} the sequence $h_{t_j}(x'_j)$ converges, to $h_t(x')$, and $b_jh_{t_j}(x'_j)$ converges by assumption. The group $\mathcal{PB}$ acts properly discontinuously on $\operatorname{Teich}(S,V_0)$. So $b_j$ takes finitely many values, and a subsequence of $x_j$ converges.
\end{proof}

\begin{corollary}\label{m:cor:proper}
$\Psi$ is proper, and $\Psi_t$, $t\in[t_0,\infty]$, is a proper homotopy for each $t_0>0$. In particular $\Psi(\mathcal N)$ is closed, and $\deg\Psi=\deg\Psi_t$ for all $t>0$.
\end{corollary}

\begin{proposition}\label{m:prop:degree}
$\deg\Psi=\pm1$.
\end{proposition}
\begin{proof}
Let $m\in\operatorname{Teich}(S,V_0)$, $c_0=p(m)$ and $y_0=(c_0,m)$. Let $x_0=(\si_0,V)\in\mathcal X$, where $\si_0$ is the Fuchsian structure of $c_0$ and $V$ is given by $m$. Let $\mathcal X_0\subset\mathcal X$ be the set of pairs for which the points $r_\si(v_i)$ are distinct. It is open by Lemma~\ref{m:lem:contD}. On $\mathcal X_0$ the map $\Psi_0(x)=(c(x),h_0(x))$ is defined, and by Proposition~\ref{m:prop:conf}, $\Psi_t\to\Psi_0$ uniformly on compact subsets of $\mathcal X_0$; the continuity of $\Psi_0$ follows from this.

(1) \emph{$x_0$ is the only solution of $\Psi_0(x)=y_0$.} If $\Psi_0(\si,V)=y_0$, then $w(\si)=p(m)=c_0=c(\si)$. By Lemma~\ref{m:lem:G}, $\si=\si_0$. Then $r_\si$ is the identity and $V$ is given by $m$.

(2) \emph{If $\Psi_{t_j}(x_j)=y_0$ and $t_j\to0$, then $x_j\to x_0$.} By Proposition~\ref{m:prop:compact} every subsequence has a further subsequence with a limit $x\in\mathcal X_0$, and $\Psi_0(x)=y_0$.

Let $O$ be an open ball about $x_0$ with $\overline O\subset\mathcal X_0$. By (2) there is $t_1>0$ such that all solutions of $\Psi_t(x)=y_0$ with $0<t\le t_1$ are in $O$. By (1), $\Psi_t(x)\ne y_0$ for $x\in\bd O$, $0\le t\le t_1$. Hence $\deg\Psi$ is the local degree of $\Psi_0$ at $x_0$.

Near $m$ we use coordinates $(w,u_1,\dots,u_n)$ on $\operatorname{Teich}(S,V_0)$, where $w\in\operatorname{Teich}(S)$ is near $c_0$ and $u_i\in S$ is near $v_i$. They are obtained from a smooth local family of complex structures on $S$. In the same way $x\in\mathcal X$ near $x_0$ has coordinates $(\si,v_1,\dots,v_n)$. In these coordinates $\Psi_0(\si,v)=(c(\si),w(\si),r_\si(v_1),\dots,r_\si(v_n))$, where $r_\si$ is regarded as a map $S\to S$ and is uniformly close to the identity for $\si$ near $\si_0$, by Lemma~\ref{m:lem:contD}. We replace $r_\si(v_i)$ by $(1-s)r_\si(v_i)+sv_i$ in the charts, $0\le s\le1$. If the value is $y_0$ for some $s$, then $\si=\si_0$, $r_\si=\mathrm{id}$, and $x=x_0$. So the local degree does not change. For $s=1$ the map is $(\si,v)\mapsto(G(\si),v)$, a homeomorphism by Lemma~\ref{m:lem:G}. Its local degree is $\pm1$.
\end{proof}

\section{Proof of Theorem~\ref{i:thm:B}}\label{m:sec:end}

\begin{theorem}\label{m:thm:fibres}
The map $\Psi$ is continuous, proper and surjective. All its fibres are compact and connected. A fibre that meets $\cM$ is a single point.
\end{theorem}
\begin{proof}
A proper map of nonzero degree is surjective. Fibres of proper maps are compact. Suppose that $\Psi^{-1}(y)=F_1\sqcup F_2$ with $F_1,F_2$ compact and nonempty. Choose disjoint open neighbourhoods $U_1,U_2$. Since $\Psi$ is proper, there is an open ball $B$ about $y$ with $\Psi^{-1}(B)\subset U_1\cup U_2$. The restrictions $\Psi\colon U_i\cap\Psi^{-1}(B)\to B$ are proper. Let $d_i$ be their degrees, so $d_1+d_2=\pm1$. By Proposition~\ref{m:prop:N} the open set $U_i\cap\Psi^{-1}(B)$ contains a point of $\cM$. Near this point $\Psi$ is an open map by Proposition~\ref{m:prop:C1}. As $\Psi(\mathcal N)$ has measure zero, there is a value $y'\in B\sm\Psi(\mathcal N)$ with a preimage in $U_i$. All preimages of $y'$ are in $\cM$, they are regular points, and by Proposition~\ref{m:prop:sign} they contribute to $d_i$ with the same sign $\eps$, which does not depend on $i$. So $\eps d_i\ge1$ for $i=1,2$, and $|d_1+d_2|\ge2$, a contradiction. Hence the fibres are connected. A point of $\cM$ is isolated in its fibre by Proposition~\ref{m:prop:C1}, so it is the whole fibre.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{i:thm:B}]
Parts (i) and (ii) are contained in Theorem~\ref{m:thm:fibres}. Let $\mathcal D=\Psi(\cM)$. By (i) and (ii), $\mathcal D$ is the complement of $\Psi(\mathcal N)$. This set is closed by Corollary~\ref{m:cor:proper} and has measure zero by Proposition~\ref{m:prop:N}. So $\mathcal D$ is open and dense. By (ii) and Proposition~\ref{m:prop:C1} the map $\Psi\colon\cM\to\mathcal D$ is bijective and $C^1$ with invertible differential, hence a $C^1$ diffeomorphism. This is (iii). By Proposition~\ref{m:prop:example}, $\Psi(\mathcal N)\ne\emptyset$, which is (iv).
\end{proof}

For $y\notin\mathcal D$ the fibre $\Psi^{-1}(y)$ is a compact connected subset of $\mathcal N$.

\subsection{The topology of the space of proper pairs}
The following corollary combines the two main theorems. Its proof is the only place in Part~\ref{p:two} where Theorem~\ref{i:thm:A} is used, in the form of Theorem~\ref{g:thm:all}.

\begin{corollary}\label{m:cor:cell}
The space $\cM$ of proper pairs and the set $\mathcal D$ are homeomorphic to $\R^{12g-12+2n}$; in particular they are connected.
\end{corollary}
\begin{proof}
We use the spaces $\mathcal F_n\subset\cM_n\subset\mathcal B_n$ of Section~\ref{g:sec:statement}, where the points are not ordered. Let $i\colon\mathcal F_n\to\cM_n$ and $k\colon\cM_n\to\mathcal B_n$ be the inclusions, and let $q\colon\cM_n\to\mathcal F_n$ be the second component of the homeomorphism $\cM_n\to\operatorname{Teich}(S)\times\mathcal F_n$ of Theorem~\ref{g:thm:all}. For a Fuchsian pair $(h,V)$ the data are $\beta(h,V)$, so $q\circ i=\mathrm{id}$. The map $q$ is a homotopy equivalence, because $\operatorname{Teich}(S)$ is contractible. Hence $i$ is a homotopy equivalence. The spaces $\mathcal F_n$ and $\mathcal B_n$ are bundles over the contractible spaces $\operatorname{Teich}(S)$ and $\mathcal C(S)$, and $k\circ i$ is the inclusion over the Fuchsian section, which is a homeomorphism on fibres. By the exact homotopy sequences $k\circ i$ is a weak homotopy equivalence of manifolds, hence a homotopy equivalence. So $k$ is a homotopy equivalence.

By Remark~\ref{m:rem:braid} the space $\mathcal X$ is a covering of the space of pairs with ordered points, and this space is a covering of $\mathcal B_n$ whose group is the symmetric group. The composition $\mathcal X\to\mathcal B_n$ is a covering, since the second covering is finite, and $\mathcal X$ is a cell. So it is the universal covering of $\mathcal B_n$. By Lemma~\ref{m:lem:proper} being proper means that $V$ is Delaunay, which depends neither on the order nor on the relative marking. Hence $\cM$ is the full preimage of $\cM_n$. The space $\cM_n$ is connected, since $\mathcal F_n$ is, and $k$ induces an isomorphism of fundamental groups. Therefore the preimage $\cM$ is connected and simply connected, and it is the universal covering of $\cM_n$, which is homeomorphic to $\operatorname{Teich}(S)\times\mathcal F_n$. The part of $\mathcal X$ over $\mathcal F_n$ is $\operatorname{Teich}(S,V_0)$, which is a cell and hence the universal covering of $\mathcal F_n$. By the uniqueness of the universal covering, $\cM$ is homeomorphic to $\operatorname{Teich}(S)\times\operatorname{Teich}(S,V_0)\cong\R^{12g-12+2n}$. By Theorem~\ref{i:thm:B}(iii), $\mathcal D$ is homeomorphic to $\cM$.
\end{proof}

\subsection{The problems of Lam and Lutz}
Let $h\in\operatorname{Teich}(S,V_0)$. Lam and Lutz \cite[Definition 1.1]{LL} consider the space $P(h)$ of locally convex ideal polyhedral surfaces with metric $h$. These are triples $(\rho,f,\Delta)$ of a representation of $\pi_1(S\sm V_0)$, an equivariant map $f$ into $\HH^3$, and a tessellation $\Delta$ by ideal polygons that $f$ maps isometrically to totally geodesic polygons. The dihedral angles are in $(0,\pi)$, and the holonomy around each cusp is trivial, with angle sum $2\pi$. Triples are considered up to isometries of $\HH^3$.

\begin{lemma}\label{m:lem:LL}
$P(h)$ is naturally identified with $\{x\in\cM:h(x)=h\}$.
\end{lemma}
\begin{proof}
A pair $x\in\cM$ with $h(x)=h$ gives such a triple by Section~\ref{sec:decomp}. Conversely let a triple be given. The disks of the faces and the strips of the edges are glued to a projective structure on $S\sm V_0$, which extends over $V_0$ by the condition at the cusps \cite[Section 1.2]{LL}. Let $\widetilde\Sigma$ be the lift of the surface to the covering $\tS\sm X$. For $y\in\tS\sm X$ let $\kappa(y)\in\widetilde\Sigma$ be the foot and $n(y)$ the outward normal at it, and let $Z=(\tS\sm X)\times[0,\infty)$, with the points of $\tS\sm X$ that have the same foot identified at $s=0$. The map $(y,s)\mapsto\exp_{\kappa(y)}(s\,n(y))$ is a local isometry of the interior of $Z$ to $\HH^3$ for the induced metric. Since the angles are in $(0,\pi)$, $Z$ is near $\widetilde\Sigma$ the outer side of a face or of a convex wedge. The space $Z$ is complete, since $h$ is complete.

\emph{Geodesics do not return.} Let $\gamma(r)$ be a geodesic in the interior of $Z$ and $u(r)=\sinh s(\gamma(r))$. For given $r_0$ let $P$ be the plane orthogonal to the normal through $\gamma(r_0)$ at its foot. Near $r_0$ the feet of the points $\gamma(r)$ lie behind $P$ by local convexity. So $u(r)\ge\sinh\dist(\gamma(r),P)$, with equality at $r_0$, and the right side $F$ satisfies $F''=F$. As in the proof of Proposition~\ref{prop:hull}, $u$ is convex, and $u''\ge u$ in the sense of smooth functions touching from below. Let $\gamma$ start at $q=\kappa(y)$ into the open outer side of the support plane with normal $n(y)$. Then $u(0)=0$ and $u(r)\ge cr$ for small $r$. By convexity $u$ is increasing as long as $\gamma$ is defined. By completeness $\gamma$ is defined for all $r>0$, and it stays in the interior of $Z$. Therefore the exponential map at $q$ sends the open outer half-space $H$ into the interior of $Z$ by a local isometry. Composed with the developing map $Z\to\HH^3$ it is the inclusion of $H$, so it is injective. Moreover $s(\gamma(r))\ge r-C$ with $C$ depending on $\gamma$.

\emph{The disks.} Let $D_0\subset\CP$ be the open disk at infinity of $H$, and let $\widetilde D$ be the set of all $y'\in\tS\sm X$ with $\dev(y')\in D_0$ whose rays $s\mapsto(y',s)$ are finally in $H$. It is open and contains $y$. We show that $\dev$ maps $\widetilde D$ bijectively onto $D_0$. By the computation in Lemma~\ref{m:lem:AB}, a curve at levels at least $s$ whose length is $\delta$ projects to a curve in $\tS\sm X$ of length at most $\delta/\sinh s$ for the metric $\tau$ of that section, which is complete because $\tau$-lengths are not smaller than lengths on $\widetilde\Sigma$ and $\kappa$ is proper. If $y',y''\in\widetilde D$ have the same image, their rays are asymptotic in $H$, and we get $\tau(y',y'')=0$. If $\zeta\in D_0$, let $\gamma$ be the ray in $H$ from $q$ to $\zeta$. The projection of $\gamma$ to $\tS\sm X$ has finite length near infinity, since $\int^\infty dr/\sinh(r-C)<\infty$. So it converges to a point $y_\infty$ with $\dev(y_\infty)=\zeta$ and $y_\infty\in\widetilde D$. Hence $\widetilde D$ is an empty round disk in $\tS$.

The point $y$ lies in the convex hull in $\widetilde D$ of points of $X$ on its boundary, the ideal vertices of the face or edge of $q$. By the uniqueness part of the proof of Lemma~\ref{lem:thurston}, which uses only that the disk is empty, that its point lies in this convex hull, and that the inverse branch extends at the points of $X$ on its boundary (Lemma~\ref{lem:closure}(a)), $\widetilde D=D_\xi(y)$, $\xi=(\si,V,\infty)$. Therefore $f$ is the pleated surface $\Sigma(\si,V)$.

Suppose that $\Sigma(\si,V)$ meets $\bd_0\tE$ in $\kappa_\xi(y)$. Let $D=D_\xi(y)$ and $z=p^1_\xi(y)$. Then $D$ is minimal among all round disks at $y$. So $\kappa_\xi(y)$ is in the convex hull of the points $\zeta\in\bd\dev(D)$ at which the inverse branch on $D$ does not extend; otherwise the first part of the proof of Lemma~\ref{lem:thurston} would give a round disk with smaller density at $y$. Such a point $\zeta$ belongs to $C_z$. Hence the convex set $K_z\cap P_D$ has $\zeta$ as an ideal point, and by (F1) it is in the image of $\kappa_\xi$ on $D$. But this image is the ideal polygon or edge of $\Delta$ that belongs to $D$. Its ideal points are points of $X$ on $\bd D$, where the branch extends. This is a contradiction.
\end{proof}

\begin{corollary}\label{m:cor:LL}
Let $g\ge2$, $n\ge1$ and $h\in\operatorname{Teich}(S,V_0)$. Then $P(h)$ is a nonempty $C^1$ manifold of dimension $6g-6$, and the map $P(h)\to\operatorname{Teich}(S)$ to the conformal structure is a $C^1$ embedding onto the open set $\mathcal D_h=\{c:(c,h)\in\mathcal D\}$. The forgetful map from $P(h)$ to the space of projective structures is a $C^1$ embedding. Each $c\in\operatorname{Teich}(S)$ is the conformal structure of at least one pair $(\si,V)\in\mathcal X$ with $h(\si,V)=h$, possibly degenerate. For almost every $h$ the set $\mathcal D_h$ is dense and has full measure.
\end{corollary}
\begin{proof}
By Lemma~\ref{m:lem:LL} and Theorem~\ref{i:thm:B}(iii), $P(h)$ is the preimage of $\mathcal D_h\times\{h\}$ under the diffeomorphism $\Psi|_{\cM}$. It is nonempty, since there is a locally convex ideal polyhedral surface with metric $h$ and Fuchsian holonomy \cite[Section 1.2]{LL}. The forgetful map is an embedding, because its composition with the projection to $\operatorname{Teich}(S)$ is one. The other statements follow from Theorem~\ref{i:thm:B}(i), (iii) and Fubini's theorem.
\end{proof}

For the manifold structure and the immersion compare \cite[Theorem 1.15]{Sch}.

\begin{remark}\label{m:rem:open}
Problem 1 of \cite{LL} asks whether $P(h)$ is homeomorphic to $\R^{6g-6}$ and embeds in the space of projective structures. Corollary~\ref{m:cor:LL} answers the second question. The first one is open; we do not know whether $P(h)$ is connected. Problem 2 asks whether the map to $\operatorname{Teich}(S)$ has the same properties as for tori, that is, whether it is a $C^1$ embedding and extends to a bijection from the closure of $P(h)$ onto $\operatorname{Teich}(S)$. In \cite{LL} the closure is taken in the space of pleated surfaces. Here we work in $\mathcal X$, that is, we keep the projective structure. The first property holds. For the second one, all of $\operatorname{Teich}(S)$ is attained if all degenerate surfaces with metric $h$ are admitted. Two questions remain. Is a degenerate surface determined by $(c,h)$? By Theorem~\ref{m:thm:fibres} the set of solutions is compact and connected. Is every degenerate surface with metric $h$ a limit of proper surfaces with the \emph{same} metric $h$? Theorem~\ref{i:thm:B} gives such limits when $h$ is allowed to vary. If each fibre of $\Psi$ is a point, then $\Psi$ is a homeomorphism.
\end{remark}

\section*{Acknowledgement}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\end{document}